\documentclass[11pt,letterpaper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper, hmargin = 1.12in, vmargin = 1.04in,
            headheight = 14pt, headsep = 17pt]{geometry}
\usepackage[expansion = false]{microtype}
\usepackage{xcolor,tikz}

\definecolor{ink}{RGB}{19,61,93}
\usepackage[unicode, colorlinks = true, allcolors = ink,
            bookmarksnumbered = true]{hyperref}
\usepackage{bookmark}
\usepackage{cleveref}

\hypersetup{
    pdftitle    = {Mori dream spaces and moduli spaces of curves},
    pdfauthor   = {Dawei Chen and Scott Mullane},
    pdfsubject  = {Classification of permutation quotients, January 2, 2027},
    pdfkeywords = {Moduli of stable curves, Mori dream spaces, Cox rings,
                   finite quotients, Torelli map, isoresidual curves}
}

\ifdefined\pdfglyphtounicode
    \pdfglyphtounicode{parenleftbig}{0028}
    \pdfglyphtounicode{parenrightbig}{0029}
    \pdfglyphtounicode{parenlefttp}{239B}
    \pdfglyphtounicode{parenleftbt}{239D}
    \pdfglyphtounicode{parenrighttp}{239E}
    \pdfglyphtounicode{parenrightbt}{23A0}
\fi

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\crefname{mainthm}{Theorem}{Theorems}
\Crefname{mainthm}{Theorem}{Theorems}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefformat{equation}{\textup{#2(#1)#3}}
\Crefformat{equation}{\textup{#2(#1)#3}}

\newcommand{\M}{\overline{M}}
\newcommand{\cM}{\overline{\mathcal M}}
\newcommand{\LL}{\mathbb L}
\newcommand{\irr}{\mathrm{irr}}
\newcommand{\Sat}{\mathrm{Sat}}

\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cX}{\mathcal X}
\newcommand{\MC}{\mathcal C}
\newcommand{\Res}{\mathcal P}

\newcommand{\wh}{\widehat}
\newcommand{\one}{\mathbf 1}
\newcommand{\bb}{\mathbf b}
\newcommand{\cc}{\mathbf c}
\newcommand{\uu}{\mathbf u}
\newcommand{\SL}{\mathrm{SL}}

\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Supp}{Supp}

\newcommand{\stacks}[2]{\href{https://stacks.math.columbia.edu/tag/#1}{\textup{#2}}}
\newcommand{\arx}[2]{\href{https://arxiv.org/pdf/#1}{\emph{#2}}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}

\makeatletter
\renewcommand{\@settitle}{%
    \begin{center}
        \large\bfseries\@title
    \end{center}}
\makeatother

\AddToHook{env/mainthm/begin}{\interlinepenalty = 10000 \postdisplaypenalty = 10000}
\AddToHook{env/theorem/begin}{\interlinepenalty = 10000 \postdisplaypenalty = 10000}
\AddToHook{env/proposition/begin}{\interlinepenalty = 10000 \postdisplaypenalty = 10000}
\AddToHook{env/lemma/begin}{\interlinepenalty = 10000 \postdisplaypenalty = 10000}

\AddToHook{env/theorem/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{5\baselineskip}}

\newcommand{\tocgroup}[1]{%
    \par\addvspace{8pt}\noindent\textsc{#1}\par\nobreak\smallskip}
\newcommand{\partguide}[1]{\addtocontents{toc}{\protect\tocgroup{#1}}}

\title{Mori dream spaces and moduli spaces of curves}

\author{Dawei Chen}
\address{Department of Mathematics, Boston College, Chestnut Hill, MA 02467, USA}
\email{\href{mailto:dawei.chen@bc.edu}{dawei.chen@bc.edu}}

\author{Scott Mullane}
\address{School of Mathematics and Statistics, University of Melbourne,
         VIC 3010, Australia}
\email{\href{mailto:mullanes@unimelb.edu.au}{mullanes@unimelb.edu.au}}

\date{January 2, 2027}

\subjclass[2020]{Primary 14H10, Secondary 14C20, 14E30, 14L24}
\keywords{Stable curves, Mori dream spaces, Cox rings, Torelli map,
          symmetric quotients, isoresidual curves}

\begin{document}

\begin{abstract}
We prove that $\M_g$ is a Mori dream space if and only if $g = 2$ or $3$,
and that $\M_{0,n}/S_n$ is a Mori dream space if and only if $3 \leq n \leq 10$.
For $g \geq 1$, we classify the subgroups $G \subseteq S_n$ for which
$\M_{g,n}/G$ is a Mori dream space. For $\M_{0,n}$ we classify all such
quotients when $3 \leq n \leq 6$ or $n \geq 10$. At ten points the only
such groups are $A_{10}$ and $S_{10}$. For $g = 0$ and $n = 7, 8, 9$,
we give a partial classification and list the undecided cases up to
conjugacy.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The birational models of a Mori dream space are governed by a finite
chamber decomposition of its effective cone \cite[Prop.~1.11]{HK}.
For a moduli space of curves, studying these models can lead to
alternate modular compactifications of its interior.

Let $\M_{g,n}$ be the coarse moduli space of stable curves of genus $g$
with $n$ ordered marked points over $\C$, where $2g - 2 + n > 0$, and write
$\M_g = \M_{g,0}$. For $g \geq 3$, Keel \cite[Cor.~3.1]{Kee} proved that
the cotangent class $\psi_1$ on $\M_{g,1}$ is nef and not semiample.
In particular, $\M_{g,1}$ is not a Mori dream space. By Okawa's theorem
\cite[Thm.~1.1]{Oka}, the Mori dream space property descends under
surjective morphisms of normal projective $\Q$-factorial varieties.
The forgetful map to $\M_{g,1}$ therefore gives the same conclusion
for $g \geq 3$ and $n \geq 1$.

What happens when there are no markings? Fedorchuk and Smyth
\cite[Table~3 and \S3.2.3]{FS} listed the question
of whether $\M_g$ is a Mori dream space as open for every $g \geq 3$.

\begin{mainthm}\label{thm:main}
The space $\M_g$ is a Mori dream space if and only if $g = 2$ or $3$.
\end{mainthm}

For $\M_{0,n}$, Hu and Keel \cite[Question~3.2]{HK} asked whether
the space is a Mori dream space. The answer is now known to be
affirmative if and only if $3 \leq n \leq 6$. How much does the answer
depend on the ordering of the markings? Keel and McKernan
\cite[Thm.~1.3(1)]{KM96} proved that the effective cone of $\M_{0,n}/S_n$
is simplicial for every $n \geq 3$, and Moon \cite[Cor.~1.2]{Moon}
proved that $\M_{0,7}/S_7$ is a Mori dream space.

\begin{mainthm}\label{thm:unordered}
The space $\M_{0,n}/S_n$ is a Mori dream space if and only if $3 \leq n \leq 10$.
\end{mainthm}

\subsection{Permutation quotients}

For any subgroup $G \subseteq S_n$ we have finite surjective morphisms
$$ \M_{g,n} \longrightarrow \M_{g,n}/G \longrightarrow \M_{g,n}/S_n. $$
Thus whenever the ordered space and the symmetric quotient give the
same answer, Okawa's theorem gives that answer for every $G$.
We determine the intermediate quotients as follows.

\Needspace{9\baselineskip}
\begin{mainthm}\label{thm:positive}
Let $g \geq 1$ and $G \subseteq S_n$. The space $\M_{g,n}/G$ is a Mori
dream space if and only if one of the following holds.
\begin{enumerate}
    \item $g + n \leq 3$.
    \item $g = 1$, $n = 3$ and $G$ is nontrivial.
    \item $g = 1$, $n = 4$ and $G$ acts transitively on the markings.
\end{enumerate}
\end{mainthm}

In particular, for $g \geq 1$, the space $\M_{g,n}$ is a Mori dream space
if and only if $g + n \leq 3$. For $g \geq 2$ the same criterion holds for
$\M_{g,n}/S_n$, while $\M_{1,n}/S_n$ is a Mori dream space if and only if
$1 \leq n \leq 4$.

For $\M_{0,n}$, every quotient is a Mori dream space when
$3 \leq n \leq 6$, and none is when $n \geq 11$ by \Cref{thm:unordered}.
For $g = 0$ and $n = 10$, exactly one proper subgroup gives a Mori
dream space.

\begin{mainthm}\label{thm:tenpoints}
Let $G \subseteq S_{10}$. The space $\M_{0,10}/G$ is a Mori dream space
if and only if $G = A_{10}$ or $G = S_{10}$.
\end{mainthm}

Distinguishing one marking or an unordered pair of markings lowers
the bound in \Cref{thm:unordered} by one or two, respectively.

\begin{corollary}\label{cor:cutoff}
The space $\M_{0,n}/S_{n - 1}$ is a Mori dream space if and only if
$3 \leq n \leq 9$. The space $\M_{0,n}/(S_2 \times S_{n - 2})$ is a Mori
dream space if and only if $3 \leq n \leq 8$.
\end{corollary}

For $g = 0$ and $n = 7, 8, 9$, \Cref{sec:catalogue} records the results
for $\M_{0,n}/G$ up to conjugacy of $G$ in $S_n$. Of the $946$ classes,
$23$ give Mori dream spaces, $558$ do not, and $365$ remain undecided.
The accompanying catalogue gives generators and a reference for each
entry, including all subgroups at ten points.

\subsection{Previous work}

On $\M_{0,6}$ the boundary and Keel--Vermeire divisors \cite{Ver}
generate the effective cone \cite[Thm.~5.1]{HT}, and their defining
sections generate the Cox ring \cite[Thm.~1.4]{Cas}. It follows by
forgetting markings that $\M_{0,n}$ is a Mori dream space for $3 \leq n \leq 5$.
Castravet and Tevelev \cite[Cor.~1.4]{CT} proved that $\M_{0,n}$ is
not a Mori dream space for $n \geq 134$. Gonz\'alez and Karu
\cite[Thm.~1.1]{GK} lowered the bound to $13$ and Hausen, Keicher and
Laface \cite[Addendum~1.4]{HKL} to $10$.

The stronger conclusion that the pseudoeffective cone of $\M_{0,n}$ is
not polyhedral was established for $n \geq 10$ by Castravet, Laface,
Tevelev and Ugaglia \cite[Thm.~1.2]{CLTU}, for $n \geq 8$ by the
second author \cite[Thm.~1.4]{Mul25}, and for $n = 7$ by Braun
\cite[Thm.~1]{Br}.

The spaces $\M_{1,1} \cong \PP^1$ and $\M_{1,2}$ are toric
\cite[Thm.~2.3]{Mas}. Admissible double covers give
$\M_2 \cong \M_{0,6}/S_6$ \cite[\S9.1]{Rul06}, proving \Cref{thm:main}
for $g = 2$. The first author and Coskun \cite[Thms.~1.1 and 5.1]{CC}
showed that the effective cone of $\M_{1,n}$ has infinitely many
extremal rays for $n \geq 3$, whereas that of $\M_{1,n}/S_n$ is simplicial.
For $g \geq 2$, the second author constructed infinitely many extremal
rays of the effective cone of $\M_{g,n}$ for $n \geq g + 1$
\cite[Thm.~1.2]{Mul17} and subsequently proved that the pseudoeffective cone
of $\M_{g,n}$ is not polyhedral for $n \geq 2$
\cite[Thms.~1.1--1.2 and Cor.~1.3]{Mul21}.
See also Choi \cite[Thm.~1.1]{Cho} for nef divisors on $\M_{g,n}$
that are not semiample.

\Needspace{18\baselineskip}
\subsection{Ideas of the proofs}

Two arguments recur. For finite generation we restrict sections
to a divisor and show that the resulting algebra is integral over
a finitely generated subalgebra (\Cref{lem:restriction}). To disprove
finite generation we often exhibit a line bundle that is nef on
a fiber and has degree zero and infinite order on a curve in that
fiber (\Cref{lem:local}).

\smallskip
\noindent\emph{Unpointed curves.}
Attaching an elliptic tail at a Weierstrass point of a genus two curve
gives a hyperelliptic curve of genus three. This allows us to treat
$\M_3$ and $\M_{2,1}$ together. We restrict to the hyperelliptic and
Weierstrass divisors, respectively, and remove fixed components on
the corresponding spaces of branch points (\Cref{sec:positive}).

For $g \geq 5$ take a smooth trigonal curve $C$ of genus $g - 1$.
Identifying pairs of points gives a finite map from $C^{(2)}$ onto
the reduced Torelli fiber over $J(C)$. The pairs in the trigonal
pencil form the curve on which we detect failure of semiampleness
(\Cref{sec:fiber}).

For $g = 5$ and $C$ general, this degree-zero class is a multiple
of the difference of the two trigonal pencils on $C$. To study
$\M_4$ itself we let the genus four curve vary. The two pencils and
the theta divisor give sections on $\M_4$. We specialize to three lines
in each ruling of a quadric. Smoothing the nine nodes at two different
rates gives orders of vanishing incompatible with finite generation
(\Cref{sec:bicubic,sec:initial,sec:rates}).

\smallskip
\noindent\emph{Unordered markings on rational curves.}
For $n \geq 11$ we work on the complement of an effective divisor of
symmetric class on $\M_{0,n}$. The divisor itself need not be symmetric.
On $\M_{0,9}$ we let three of the seven residues of a differential
tend to zero. On a component of the special fiber we find a line
bundle of degree zero and infinite order. The same argument as for
the Torelli fiber gives a section ring which is not finitely generated.
We recover it from regular functions after adding markings
(\Cref{sec:four,sec:moments,sec:seven,sec:lift,sec:graphsnegative}).

For $\M_{0,n}/S_n$ with $8 \leq n \leq 10$ we prove finite generation by restricting
sections to a boundary divisor with a two-pointed tail. We test
integrality over an algebra of products of differences by computing
orders along divisors on its normalization. At ten points the key
inequalities come from a four-pointed component
(\Cref{sec:restricted,sec:height,sec:projection,sec:geometric}).

\smallskip
\noindent\emph{Other permutation quotients.}
For $\M_{1,n}/G$ and $\M_{2,2}/S_2$ we use the group law on an elliptic
curve to test restrictions of sections (\Cref{sec:one,sec:elliptic,sec:two}).
For $\M_{0,n}/G$ we use six simple poles to distinguish the actions on
subsets of the markings (\Cref{sec:eight,sec:sixlift}). An unordered pair
at nine or ten points requires a separate degeneration of surfaces
(\Crefrange{tb:sec:twopair}{tb:sec:lift}). We finish with the proof of
\Cref{thm:tenpoints} and a diagonal action on Braun's K3 surface
(\Cref{sec:tenfinish,sec:diagonal}).

\subsection*{Provenance, methodology, and use of AI}
Both authors came to this problem through the study of effective cones.
The first author and Coskun constructed extremal divisors using the group
law on elliptic curves \cite{CC}, while the second author used strata of
differentials and moving curves \cite{Mul17,Mul21,Mul25}.
In his survey \cite[Question~3.3]{Che}, the first author asked whether the
effective cones of $\M_{0,n}$ for $n \geq 7$ and $\M_{g,n}$ for $n \leq g$
are finitely generated.

We used Codex and Claude in preparing this manuscript. We plan to give
a shorter account of the main results separately.

\subsection*{Acknowledgements}
D.C. was supported in part by Simons Travel Support for Mathematicians and S.M.
by Australian Research Council DECRA Grant DE220100918.

\clearpage
\tableofcontents
\clearpage

\partguide{Positive genus}
\section{Finite generation in genera two and three}\label{sec:positive}

Fedorchuk and Smyth \cite[\S4.1.2]{FS} singled out the case of $\M_3$.
The relation between the hyperelliptic divisor on $\M_3$ and the
Weierstrass divisor on $\M_{2,1}$ leads to a common proof.

\begin{proposition}\label{prop:three}
Both $\M_3$ and $\M_{2,1}$ are Mori dream spaces.
\end{proposition}

\subsection{Divisors and sections}

We write $\lambda$ for the Hodge class and $\psi_i$ for the cotangent
class at the $i$th marking. We normalize $\delta_{\irr}$ and $\delta_{i:I}$
to pull back to the reduced boundary divisors on the stack $\cM_{g,n}$.
Here $i$ and $I$ specify the genus and markings on one side of a
separating node. We count each split once. A persistent node contributes
the negative of the sum of its two cotangent classes to the pullback of
its boundary divisor \cite[Prop.~2.16]{SvZ}.

Let $X$ denote $\M_3$ or $\M_{2,1}$ and $W$ the reduced hyperelliptic or
Weierstrass divisor, respectively. Write $U$ and $V$ for the reduced boundary divisors
of nonseparating and separating nodes on $X$, respectively. In both
cases $[U] = \delta_{\irr}$ and $[V] = 2 \delta_1$,
the factor of two coming from the elliptic tail involution
\cite[Cor.~3.3.4 and Prop.~3.3.5]{Rul}.

Both spaces are unirational. A general curve of genus three is a plane quartic,
and a general pointed curve of genus two is determined by six branch points on
$\PP^1$ and the image of the marking. Thus $\Pic(X)_\Q = N^1(X)_\Q$.
By Rulla, the classes of $U,V,W$ form a basis and generate the effective cone
\cite[Prop.~2.2.1 and Cor.~3.3.2]{Rul}, \cite[Cor.~10.1]{Rul06}.

On $\M_3$ a second basis is
$$
    \lambda, \qquad L = 12 \lambda - \delta_{\irr}, \qquad
    M = 10 \lambda - \delta_{\irr} - 2 \delta_1.
$$
These classes generate the nef cone by Faber \cite[Thm.~3.4]{Fab} and are semiample
by Rulla \cite[Prop.~2.3.6]{Rul}. See also \cite[Cor.~4.3]{Gib} for $L$ and
\cite[proof of Prop.~4.8, (4.10)]{FS} for the ray spanned by $M$.
We use the same notation for their pullbacks under the map
$\iota\colon \M_{2,1} \to \M_3$ that attaches a fixed elliptic tail
at the marking.
The clutching formula \cite[Prop.~2.16]{SvZ} gives
$$
    \iota^*\lambda = \lambda, \qquad \iota^*\delta_{\irr} = \delta_{\irr},
        \qquad \iota^*\delta_1 = \delta_1 - \psi_1.
$$
Since $10 \lambda = \delta_{\irr} + 2 \delta_1$ on $\M_{2,1}$
\cite[Thm.~B]{FV}, these pullbacks
form a basis of $\Pic(\M_{2,1})_\Q$, with $M = 2 \psi_1$.

To handle negative coefficients of $L$ we use
$$ U = 12 \lambda - L, \qquad Q = 4M - L. $$
On $\M_3$ the closure of the locus of smooth L\"uroth quartics has class
$$ 18Q = 18(28 \lambda - 3 \delta_{\irr} - 8 \delta_1) $$
by \cite[Prop.~4.1]{OS}.
It does not contain the hyperelliptic divisor.
For $r$ sufficiently divisible, choose a section $q$ of $rQ$ defining a multiple
of this closure.
On $\M_{2,1}$ we use the pullback $\iota^*q$.
We will see below that it is nonzero at the generic point of the Weierstrass divisor.

\subsection{Fixed components on the space of branch points}

Let $f\colon Y \to X$ be the map obtained by taking the admissible double cover
branched at the ordered markings and stabilizing. For $X = \M_3$ we take
$Y = \M_{0,8}$. For $X = \M_{2,1}$ we take $Y = \M_{0,6}$ and mark the ramification
point over a distinguished branch point $*$. In both cases $f(Y) = W$.
The cover is ramified at the nodes of odd splits and unramified at
the others. Since the dual graph downstairs is a tree, the covers of
the components glue uniquely up to isomorphism. At a ramified node a
choice of square root of the smoothing parameter is required. Changing
its sign amounts to a deck transformation on one side, so the map to
the coarse space descends.

On $\M_{0,8}$ write $B_i$ for the sum of the boundary divisors of type $i + (8 - i)$,
counting each partition once. On $\M_{0,6}$ let $B_2$ and $B_4$ be the sums of the
boundary divisors of type $2 + 4$ for which the pair omits or contains $*$, respectively.
In both cases
\begin{equation}\label{eq:hyp}
    f^*U = 2B_2 + 2B_4, \qquad f^*Q \sim_\Q 2B_4.
\end{equation}
The first equality holds as divisors. To see this on $\M_{0,8}$, note that
over a general point of $B_2$ we contract a rational bridge, so the two
smoothing parameters multiply. Over a general point of $B_4$ there
are two nonseparating nodes. At an odd split the smoothing parameter
upstairs squares to the one downstairs. The second assertion follows from
$$ 14 f^*\lambda = 3B_2 + 2B_3 + 4B_4, \qquad f^*\delta_1 = \tfrac{1}{2} B_3 $$
from \cite[(2.3) and Lem.~3.1]{CvG}.

For $X = \M_{2,1}$, consider the map $\M_{0,6} \to \M_{0,8}$ that replaces
the distinguished branch point $*$ by a fixed rational tail carrying
three new branch points.
Choose the tail so that its double cover branched at these points and the node is
the elliptic tail used in $\iota$.
The resulting map to $\M_3$ is $\iota \circ f$.
A pair omitting $*$ gives a partition of type $2 + 6$, and a pair containing $*$
gives one of type $4 + 4$.
Each of these boundary divisors on $\M_{0,8}$ pulls back with multiplicity one,
since its smoothing parameter is independent of the node attaching the fixed tail.
This gives \Cref{eq:hyp} on $\M_{0,6}$.

\begin{lemma}\label{lem:forced}
Let $D = a \lambda + bL + cM$ be Cartier. If a section $s$ of $D$ is nonzero at the
generic point of $W$, then, componentwise,
$$ \ord_{B_2} f^*s \geq -2b - c/2, \qquad \ord_{B_4} f^*s \geq -2b. $$
For the section $q$ of $rQ$ chosen above we have
$\operatorname{div}(f^*q) = 2rB_4$.
\end{lemma}

\begin{proof}
By \Cref{eq:hyp},
$$ f^*D = (a + 12b + 3c) f^*\lambda - (2b + c/2)B_2 - 2bB_4. $$
Following Cl\'ery and van der Geer \cite[Lem.~3.2 and Cor.~3.3]{CvG}, we cover
each component $B$ of $B_2$ or $B_4$ by curves $T$ obtained by fixing the two
marked curves and moving the attaching point on the side with more markings.
For a $4 + 4$ partition we may use either side.
The node is unramified in the double cover, so the normalized components stay fixed
and $f^*\lambda \cdot T = 0$. The self-intersection formula gives $B \cdot T < 0$.
A collision with a marking gives an odd partition, so $T$ misses the other
components of $B_2 + B_4$. If $m$ is the multiplicity of $f^*s$ along $B$, then
$(f^*D - mB) \cdot T \geq 0$ for general $T$, giving the two bounds.

On $\M_{0,8}$ the second bound applied to $q$ accounts for the entire
class $2rB_4$. The residual effective divisor is numerically trivial,
hence zero. The image of $\M_{0,6}$ obtained by attaching the fixed
tail is not contained in $B_4$. Restricting $f^*q$ to this image
gives the assertion on $\M_{0,6}$.
\end{proof}

\subsection{Finite generation by restriction}

Following Castravet \cite[\S2]{Cas}, we recover finite generation
from restrictions to a divisor. The following form of the argument
also applies to the reducible divisor used in \Cref{sec:restricted}.

For a lattice $\Lambda$ of Weil divisors on a normal projective
variety $X$ put
$$ R(X,\Lambda) = \bigoplus_{D \in \Lambda} H^0(X,\cO_X(D)). $$
Suppose $X$ is $\Q$-factorial and $\Pic(X)_\Q = N^1(X)_\Q$.
For a lattice of Cartier divisors with $\Lambda_\Q \cong \Pic(X)_\Q$
via the class map, the criterion of Hu and Keel \cite[Prop.~2.9]{HK}
says that $X$ is a Mori dream space if and only if $R(X,\Lambda)$
is finitely generated.

We allow Weil divisors so that we can remove fixed prime divisors
one at a time. Restriction to a prime divisor means evaluation at its generic
point in local frames for a basis of $\Lambda$, retaining the grading.
This is defined even for Weil divisors since $X$ is regular in
codimension one.

We will use the following finiteness fact. If $S$ is a finitely generated
$\C$-domain and $K$ is a finitely generated field extension of $\C$
containing $S$, any subalgebra of $K$ integral over $S$ is finite over $S$.
Indeed the relative algebraic closure of $\Frac(S)$ in $K$ is a finite
extension, and normalization in this extension is finite
\cite[\stacks{0335}{Tags 0335} and \stacks{03GH}{03GH}]{SP}.

\begin{lemma}\label{lem:restriction}
Let $W \in \Lambda$ be a nonzero reduced effective divisor with canonical
section $w$. Let $S \subseteq R(X,\Lambda)$ be a finitely generated graded
subalgebra containing $w$. If on every component of $W$ the restriction
of $R(X,\Lambda)$ is integral over the restriction of $S$, then
$R(X,\Lambda)$ is finite over $S$.
\end{lemma}

\begin{proof}
Write $R = R(X,\Lambda)$. The image on a component $W_i$ embeds in
$\C(W_i)(t_1,\ldots,t_{\rank\Lambda})$, with the variables recording
degrees. Hence each image is a finite $S$-module. Simultaneous restriction
has kernel $wR$ because $W$ is reduced. Thus $R/wR$ is finite over $S$
as a submodule of the direct sum of these images.

Lift homogeneous module generators to $R$. From any homogeneous section
subtract an $S$-linear combination of the lifts with the same restriction.
The difference is divisible by $w$. Division strictly decreases the degree
of the zero divisor against a fixed very ample class, a nonnegative
integer. Induction proves that the lifts generate $R$ over $S$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:three}]
Take $\Lambda = \Z U + \Z V + \Z W$ and write $R = R(X,\Lambda)$.
Let $u,v,w$ be the canonical sections of $U,V,W$.

Identify $\Lambda_\Q$ with $\Pic(X)_\Q$. Choose $r$ sufficiently divisible that
$r \lambda,rL,rM,rQ,rU$ are Cartier divisors in $\Lambda$ and the first three are
basepoint-free. Replacing $r$ by a multiple and $q$ by the corresponding power
clears any torsion, so $q \in R_{rQ}$. Let $S \subseteq R$ be generated by $u,v,w,q$
and all sections of $r \lambda,rL,rM$.

By \Cref{lem:restriction} it suffices to prove integrality after restriction
to $W$. Take a homogeneous section nonzero at the generic point of $W$.
Since $v \in S$, we can divide out all factors of $v$ and prove integrality
for the resulting section $s$. It vanishes along neither $V$ nor $W$.

Write $D = a \lambda + bL + cM$ for the degree of $s$. We have $a,c \geq 0$.
Indeed, varying an unmarked elliptic tail in a general pencil of plane cubics gives
degrees $(1,12,-1)$ for $(\lambda,\delta_{\irr},\delta_1)$, hence $(1,0,0)$ for
$(\lambda,L,M)$. These pencils cover $V$.
To see that $c \geq 0$, fix a smooth curve of genus two. For $\M_3$,
move the attaching point of a fixed elliptic tail along this curve.
For $\M_{2,1}$, simply move the marking. Both families have degrees
$(0,0,4)$ for $(\lambda,L,M)$. Varying the fixed curves gives covering
families of $V$ on $\M_3$ and of $\M_{2,1}$ itself, respectively.

Since it suffices to prove integrality for a positive power of $s$, we may assume
that $a,b,c/4$ are integral multiples of $r$. In particular $D$ is Cartier.
We will factor
\begin{equation}\label{eq:factor}
    f^*s = f^*z \cdot t, \qquad t \in H^0(Y, f^*P),
\end{equation}
where $z$ is a monomial in $q,u$ and $P$ is a nonnegative integral combination of
$r \lambda,rL,rM$. For $b \geq 0$ take $z = 1$ and $P = D$.

For $b < 0$ we subtract multiples of $Q = 4M - L$ until the coefficient
of $L$ or of $M$ is zero. If the coefficient of $L$ is still negative,
we subtract a multiple of $U = 12 \lambda - L$. Put $i = \min\{-b,c/4\}$ and $j = -b - i$. Thus
$$ D = iQ + jU + P, \qquad P = (a - 12j)\lambda + (c - 4i)M. $$
For $z = q^{i/r}u^j$ we have
$$ \operatorname{div}(f^*z) = 2jB_2 + 2(i + j)B_4. $$
The two multiplicities are precisely the positive parts of the bounds in
\Cref{lem:forced}, so division gives \Cref{eq:factor}.
If $j = 0$, both coefficients of $P$ are nonnegative.
If $j > 0$, then $c = 4i$ and $t$ is a nonzero section of $(a - 12j)f^*\lambda$.
The Jacobian varies in both families, so $f^*\lambda$ is nef and numerically
nontrivial by the ampleness of the Hodge class on the Satake compactification
\cite[\S4]{Gib}. Thus $a - 12j \geq 0$.

Choose products $\sigma_0, \ldots, \sigma_N$ of sections of $r \lambda,rL,rM$
that generate $\cO_X(P)$, taking just $1$ if $P = 0$. The image of the morphism
$$ [f^*\sigma_0 : \cdots : f^*\sigma_N : t]\colon Y \longrightarrow \PP^{N + 1} $$
is closed and misses $[0 : \cdots : 0 : 1]$. Hence some homogeneous polynomial $F$
vanishing on the image is nonzero at this point. After scaling, $F$ is monic in
its last variable. Multiplying the relation by $(f^*z)^{\deg F}$ gives
$$ f^*F(z \sigma_0, \ldots, z \sigma_N,s) = 0. $$
The terms have the same Cartier degree $(\deg F)D$. Since $f$ dominates
$W$, the relation holds upon restriction to $W$. The sections $z \sigma_i$
belong to $S$, so this proves the required integrality.

It follows that $R$ is finitely generated. Since $X$ has finite quotient
singularities, $m\Lambda$ consists of Cartier divisors for $m$ sufficiently
divisible. The corresponding subring is finitely generated by taking
invariants under the character group of $\Lambda/m\Lambda$. The classes
of $U,V,W$ form a basis of $\Pic(X)_\Q$, so the Cox ring criterion
proves the proposition.
\end{proof}

\section{A Torelli fiber in genus at least five}\label{sec:fiber}

For $g \geq 5$ we will find a divisor on $\M_g$ which is nef on an
entire Torelli fiber and has degree zero and infinite order on a curve
in that fiber. We give the argument for a projective family over a
local base, since we will use it again in \Cref{sec:seven}.

For a Cartier divisor $D$ on a variety or an open set $X$, write
$$ R(X,D) = \bigoplus_{m \geq 0} H^0(X,\cO_X(mD)). $$

\begin{lemma}\label{lem:local}
Let $X$ be integral and projective over the local ring $R$ of a
variety, and suppose $X \to \Spec R$ is dominant. Let $L$ be a line
bundle on $X$, big on the generic fiber and nef on the reduced closed
fiber $F$. If $R(X,L)$ is finitely generated over $R$, then $L|_F$
is semiample.
\end{lemma}

\begin{proof}
Suppose there is a closed point $x \in F$ at which all sections of
positive multiples of $L$ vanish. Choose a divisorial valuation $v$
centered at $x$, for instance from the normalized blowup at $x$.
Compute orders in a local frame at $x$. Finite generation gives a
constant $\epsilon > 0$ such that
$$ v(s) \geq \epsilon m \qquad
   \text{for all } 0 \neq s \in H^0(X,mL),\quad m > 0. $$
Indeed, take the minimum of the ratios of order to degree on the
positive-degree homogeneous generators. Degree-zero elements have
nonnegative order.

Let $H$ be relatively very ample. Bigness on the generic fiber gives
a nonzero section $e$ of $aL - H$ for some $a > 0$, after clearing
denominators on the base. For every $k > 0$ the bundle $kL + H$ is
ample on $F$ and hence relatively ample over the local base
\cite[\stacks{0D2R}{Tags 0D2R} and \stacks{0D2S}{0D2S}]{SP}.
Choose $N > 0$ and a section of $N(kL + H)$ nonzero at $x$.
Multiplying by $e^N$ gives a section with ratio $v(e)/(k + a)$,
a contradiction for $k$ large. Thus the nonvanishing loci of
positive-degree sections cover $F$. Take a finite subcover and
raise the sections to powers so that all have the same degree.
\end{proof}

\begin{proposition}\label{prop:large}
For $g \geq 5$ the space $\M_g$ is not a Mori dream space.
\end{proposition}

\subsection{Identifying two points}

Set $h = g - 1 \geq 4$. The extended Torelli map
$$ \tau\colon \M_g \longrightarrow \overline A_g^{\Sat} $$
sends a stable curve to the product of the Jacobians of the components of its
normalization with the product principal polarization \cite[\S3]{CC15}.
For a smooth curve $C$ of genus $h$, identifying two points of $C$ defines a morphism
$$ j\colon C^{(2)} \longrightarrow \M_g. $$
The construction is symmetric in the two points. When they coincide,
we first separate the sections by inserting a three-pointed rational
component. Gluing gives a nodal rational tail attached to $C$.

The map $j$ is finite and surjective onto the reduced fiber of $\tau$ over
$[J(C)] \in A_h$. Indeed, since $J(C)$ is indecomposable, the normalization of any
curve in this fiber has just one component of positive genus, isomorphic to $C$
by the Torelli theorem. The dual graph has first Betti number one. If it has $r$
rational vertices, it has $r + 1$ edges, so $2(r + 1) \geq 3r + 1$ by stability.
Thus $r \leq 1$, leaving exactly the two possibilities above. The attaching points
are determined up to the finite automorphism group of $C$, so $j$ is quasi-finite.
It is proper and hence finite.

For a divisor $A = \sum a_i p_i$ on $C$ set $A^{(2)} = \sum a_i(p_i + C)$, and let
$\eta$ be half the diagonal class on $C^{(2)}$.
In particular $K_C^{(2)}$ denotes the divisor induced by $K_C$.
In $\Pic(C^{(2)})_\Q$ we have
\begin{equation}\label{eq:glue}
    j^*\delta_{\irr} = -K_C^{(2)} - 2\eta, \qquad j^*\delta_1 = \eta.
\end{equation}
Indeed, over $C \times C$ the blowup separating the two moving sections gives
$\psi_i = \operatorname{pr}_i^*K_C + \Delta$, where $\Delta$ is the diagonal.
The gluing node contributes $-\psi_1 - \psi_2$ to $\delta_{\irr}$, and the new
separating node contributes $\Delta$ to $\delta_1$ \cite[Prop.~2.16]{SvZ}.
Pullback by $C \times C \to C^{(2)}$ is injective on rational Picard groups
and sends $\eta$ to $\Delta$.

\subsection{The trace of a trigonal pencil}

Let $u\colon C \to \PP^1$ be a triple cover and put $L = u^*\cO_{\PP^1}(1)$.
The pairs in its fibers form the trace curve $\Gamma \subset C^{(2)}$.
The residual pair map
$$ r\colon C \longrightarrow C^{(2)}, \qquad z \longmapsto u^{-1}(u(z)) - z $$
identifies $C$ with $\Gamma$, since its composition with the Abel map is the embedding
$z \mapsto L - z$.

\begin{lemma}\label{lem:trace}
For $D = -(h + 2)\delta_{\irr} - 6h \delta_1$ on $\M_g$, the class $j^*D$ is nef and
$$ r^*j^*D = (h - 2)\big(3K_C - (2h - 2)L\big) \qquad\text{in } \Pic(C)_\Q. $$
\end{lemma}

\begin{proof}
For a point $p$ outside the branch fibers, $r^*(p + C)$ is the pair residual to $p$
in its fiber. Moving $A$ away from the branch fibers gives
$r^*A^{(2)} = (\deg A)L - A$.
On $C \times C$ the equation $u(x) = u(y)$ cuts out the diagonal plus the inverse
image of $\Gamma$. Thus $\Gamma = L^{(2)} - \eta$ \cite[Lem.~3.3]{vdGK}.
Since $K_{C^{(2)}} = K_C^{(2)} - \eta$, adjunction gives
$$ K_C = r^*(K_{C^{(2)}} + \Gamma) = 2hL - K_C - 2r^*\eta. $$
Hence $r^*\eta = hL - K_C$. Substituting in \Cref{eq:glue} gives
$$ r^*j^*\delta_{\irr} = 3K_C - (4h - 2)L, \qquad r^*j^*\delta_1 = hL - K_C. $$
Their degrees are $-6h$ and $h + 2$, which explains the choice of $D$.
Taking the indicated linear combination gives the asserted class of degree zero.

For nefness we use numerical equivalence. Since $(2h - 2)L \equiv 3K_C$,
$$
    j^*D = (h + 2)K_C^{(2)} - 4(h - 1)\eta
    \equiv 4(h - 1)\Gamma + (h - 4)K_C^{(2)}.
$$
The class $K_C^{(2)}$ is ample by pullback to $C \times C$.
Thus $j^*D$ has nonnegative intersection with every curve other than $\Gamma$,
and its degree on $\Gamma$ is zero. This includes $h = 4$, when
$j^*D \equiv 12\Gamma$ and $\Gamma^2 = 0$.
\end{proof}

For this nef ray on $C^{(2)}$ see Kouvidakis
\cite[proof of Thm.~2, p.~123]{Kou} and Chan
\cite[Prop.~2.6 and \S5, Example~\textup{(I)}]{Cha}.
The equality in $\Pic(C)_\Q$ in \Cref{lem:trace} allows us to test
semiampleness by restricting to $\Gamma$.

\subsection{Choosing the trigonal pencil}

We claim that for every $h \geq 4$ there is a smooth trigonal curve $C$
of genus $h$ with a pencil $L$ such that
\begin{equation}\label{eq:infinite}
    3K_C - (2h - 2)L \quad\text{has infinite order in } \Pic^0(C).
\end{equation}
We prove this by identifying two points on a trigonal curve of genus
$h - 1$. This time we identify points of the same fiber.

Take a connected simply branched triple cover $u\colon B \to \PP^1$
of genus $h - 1$ and put $T = u^*\cO_{\PP^1}(1)$. Such a cover exists
by taking $h + 1$ pairs of equal transpositions generating $S_3$.
In an unramified fiber $p + q + z$ identify $p$ and $q$. Denote the
resulting curve by $C_0$ and its normalization by $\nu\colon B \to C_0$.

To smooth this pencil, attach a rational tail to the target at $u(z)$.
Over the tail take a double cover branched at two new points and a
copy of the tail. Attach the double cover at $p,q$ and the remaining
sheet at $z$. With branch points labeled, the admissible cover has no
automorphisms. Indeed the main cover has monodromy $S_3$ and the
involution on the double cover would exchange $p,q$.
The three nodes over the target node are unramified and smooth simultaneously
\cite[\S4.2.2]{CMR}. Stabilizing the source contracts the rational bridge
and the last sheet, leaving $C_0$. The inverse image of another unramified
value on the original target component extends over the smoothing,
after base change if necessary. It misses the contracted components,
so it defines a line bundle on the stabilized family. Its restriction
$L_0$ to $C_0$ satisfies $\nu^*L_0 = T$.

Now
$$
\begin{aligned}
    \nu^*\big(3\omega_{C_0} - (2h - 2)L_0\big)
        &= 3K_B + 3p + 3q - (2h - 2)T \\
        &= 3K_B - (2h - 5)T - 3z.
\end{aligned}
$$
As $z$ varies on $B$, this class traces a translate of the Abel curve
multiplied by $-3$. It has infinite order for very general $z$.
The class on $C_0$ therefore has infinite order. Since $C_0$ is integral,
no positive multiple of this degree-zero class has a nonzero section.
Semicontinuity applied to each multiple gives \Cref{eq:infinite} on
a very general smooth fiber.

\begin{proof}[Proof of \Cref{prop:large}]
Choose $C,L$ as in \Cref{eq:infinite}. Let $Y$ be the image of $\tau$
and localize at $y = [J(C)]$. Write $X$ for the resulting family over
$R = \cO_{Y,y}$. The generic fiber is zero-dimensional by Torelli,
so the bigness hypothesis of \Cref{lem:local} is automatic. The divisor
$D$ of \Cref{lem:trace} is nef on the reduced closed fiber since $j$ is
finite and surjective onto it.

If $\M_g$ were a Mori dream space, $R(X,dD)$ would be finitely
generated over $R$ for $d$ sufficiently divisible. Indeed, take a very
ample divisor $H$ on $Y$ missing $y$. After replacing $H$ by a multiple,
the classes of $dD$ and $\tau^*H$ lie in the Cox grading lattice.
The multisection ring in these two nonnegative degrees is finitely
generated by Gordan's lemma applied to the exponents in homogeneous
Cox generators. Invert the defining section of $\tau^*H$ and take
degree zero in this variable. The resulting ring is finitely generated
by the same lemma. Clearing poles identifies it with the section
ring of $dD$ on $\tau^{-1}(Y \setminus H)$. Localizing at $y$ gives
the assertion.

By \Cref{lem:local} the restriction of $dD$ to the fiber is semiample.
Its pullback to $\Gamma$ has degree zero, hence is torsion. This
contradicts \Cref{eq:infinite} by \Cref{lem:trace}.
\end{proof}

\section{Theta determinants in genus four}\label{sec:bicubic}

A general canonical curve $C$ of genus four is a smooth bicubic on
$Q = \PP^1 \times \PP^1$. Its two trigonal pencils are
$A = \cO_C(1,0)$ and $B = \cO_C(0,1)$. With $h = 4$ and $L = B$,
the formula in \Cref{lem:trace} gives $6(A - B)$ since $K_C = A + B$.

To treat $\M_4$ itself we let $C$ vary. The difference $A - B$ and
the theta divisor of $C$ give sections of multiples of
\begin{equation}\label{eq:divisor}
    E = 30 \lambda - \tfrac{7}{2} \delta_{\irr} - 12 \delta_1 - 16 \delta_2
        \qquad \text{on } \M_4.
\end{equation}
In \Cref{sec:rates} we show that for every positive Cartier multiple $rE$ the ring
$$ R(\M_4,rE) = \bigoplus_{m \geq 0} H^0(\M_4, mrE) $$
is not finitely generated.

\subsection{Bicubic invariants}

Put $V = H^0(Q, \cO_Q(3,3))$ and let $G$ be the group generated by
$\SL_2 \times \SL_2$ and the involution exchanging the factors.
Consider Fedorchuk's birational contraction \cite[Prop.~3.1]{Fed}
$$ \rho\colon \M_4 \dashrightarrow \PP(V) /\!/ G. $$
Write $H$ for the pullback of the GIT polarization, normalized by polynomial degree.
By \cite[Cor.~3.3, Prop.~3.5 and proof of Cor.~3.7]{Fed},
$$
    2H = 60 \lambda - 7 \delta_{\irr} - 24 \delta_1 - 30 \delta_2,
        \qquad E = H - \delta_2.
$$
For $d$ sufficiently divisible, a homogeneous invariant $I$ of degree $d$
gives a section $\sigma_I$ of $dH$. Indeed $\rho$ is defined in
codimension one by properness of the target, so the pullback extends
by normality. If $\sigma_I$ vanishes to order at least $d$ along
$\delta_2$, removing $d \delta_2$ gives a section of $dE$.

\subsection{The theta condition}

For a smooth bicubic $C$ and an integer $n \geq 3$, we ask whether
$$ B + n(A - B) \in \Theta_C \subset \Pic^3(C). $$
If $F$ is the equation of $C$, we have an exact sequence
\begin{equation}\label{eq:theta}
    0 \longrightarrow \cO_Q(n - 3,-n - 2)
    \xrightarrow{\,F\,} \cO_Q(n,1 - n)
    \longrightarrow \cO_C\big(nA - (n - 1)B\big) \longrightarrow 0.
\end{equation}
Both line bundles on $Q$ have cohomology only in degree one, of dimension
$$ d_n = (n - 2)(n + 1). $$
Let $R_n(F)$ be the determinant of multiplication by $F$ on $H^1$.
By \Cref{eq:theta}, $B + n(A - B)$ lies on $\Theta_C$ if and only if
$R_n(F) = 0$.

In affine coordinates write $F(x,z) = \sum_{i,j = 0}^3 c_{ij}x^i z^j$.
Using the monomials $x^i z^{-j - 1}$ in the source and $x^k z^{-\ell - 1}$ in the
target as \v{C}ech representatives, we obtain the matrix
\begin{equation}\label{eq:matrix}
    M_n[(k,\ell),(j,i)] = c_{k - i,j - \ell}, \qquad
    0 \leq k,j \leq n, \quad 0 \leq i,\ell \leq n - 3,
\end{equation}
with coefficients outside the range of $F$ taken to be zero.
The determinant is $\SL_2 \times \SL_2$-invariant by equivariance.
With the rows and columns ordered lexicographically, exchanging the rulings
transposes the matrix. Hence $R_n$ is a $G$-invariant of degree $d_n$.

\begin{proposition}\label{prop:det}
For every $n \geq 3$ and sufficiently divisible $m$, the section
$\sigma_{R_n^m}$ of $md_nH$
vanishes to order at least $md_n$ along $\delta_2$.
It therefore gives a section of $md_nE$.
\end{proposition}

\begin{proof}
The assertion is immediate if $R_n = 0$. We will prove nonvanishing for the
determinants used in \Cref{sec:rates}. To measure the order along $\delta_2$, we construct
a family of bicubics whose stable model meets this divisor transversely at
a general point. For general constants $c_{ij}$ put
\begin{equation}\label{eq:family}
    F_t(x,z) = \sum_{i,j = 0}^3 t^{(6 - 3i - j)_+}c_{ij}x^i z^j,
        \qquad b_+ = \max\{b,0\}.
\end{equation}
At $t = 1$ we obtain a general bicubic, so the generic fiber is smooth.
The central fiber consists of the line $x = 0$ and a smooth curve of
bidegree $(2,3)$. They have contact of order three at the origin,
giving an $A_5$ singularity.

The residual curve marked at the point of contact is a general member
of $\M_{2,1}$. Indeed, for a general $(C,p) \in \M_{2,1}$ the pencils $|3p|$ and
$|K_C|$ give the required model. The only possible base point of $|3p|$ is
$p$, and $h^0(2p) = 1 < h^0(3p) = 2$ since $p$ is not a Weierstrass point.
Since the degrees are coprime, the product map is birational onto
its image. The image has arithmetic genus two, so it is smooth.
With the image of $p$ at the origin, the residual equation restricts
on $x = 0$ to a nonzero multiple of $z^3$, the only condition imposed by
\Cref{eq:family}.

Blow up the origin in $(x,z,t)$ with weights $(3,1,1)$. In the chart
$x = t^3X$, $z = tZ$, dividing by $t^6$ and setting $t = 0$ gives the
exceptional curve
$$
    c_{20}X^2 + p(Z)X + b(Z) = 0, \qquad
    p(Z) = \sum_{j = 0}^3 c_{1j}Z^j, \qquad b(Z) = \sum_{j = 0}^3 c_{0j}Z^j.
$$
Even after we fix the residual curve, the discriminant $p^2 - 4c_{20}b$ is
a general sextic with leading coefficient $c_{13}^2$. We may prescribe the next
two coefficients successively by $c_{12},c_{11}$ and the remaining four by $b$.
We may thus choose the exceptional curve to be a general curve of genus two
independently of the residual curve. Either point over infinity gives a
general marking, since we may place a general fiber of the double cover
over infinity and the two points are hyperelliptic conjugates.

In the chart $x = z^3U$, $t = zT$, the equation at $z = T = 0$ is
$U(c_{20}U + c_{13}) = 0$. At each root $z$ and $T$ are local coordinates on
the surface, so both nodes have smoothing parameter $t = zT$.
The exceptional curve misses the remaining coordinate point since $c_{20} \neq 0$.
The proper transform of the line is a rational leaf. Its contraction does
not affect the other node, which joins the two curves of genus two and has
smoothing parameter $t$ up to a unit.
The two general pointed curves are nonisomorphic and have trivial automorphism
groups. Thus the resulting map $\zeta\colon \Spec \C[[t]] \to \M_4$
also meets $\delta_2$ transversely on the coarse space.

Pairing binary cubics in each factor gives the quadratic invariant
$$
    I_2(F) = \sum_{i,j = 0}^3
    \frac{(-1)^{i + j}c_{ij}c_{3 - i,3 - j}}{\binom{3}{i} \binom{3}{j}}.
$$
For the central bicubic of \Cref{eq:family} we have
$I_2(F_0) = \tfrac{2}{3} c_{20}c_{13} \neq 0$.
Put $d = md_n$. On the generic fiber, the definition of $\sigma_I$ gives
$$
    \frac{\zeta^*\sigma_{R_n^m}}{\zeta^*\sigma_{I_2^{d/2}}}
    = \frac{R_n(F_t)^m}{I_2(F_t)^{d/2}}.
$$
The denominator on the right is a unit, and the section in the denominator
on the left has nonnegative order over $\C[[t]]$. Since the central point is
general in $\delta_2$, transversality gives
$$
    \ord_{\delta_2}\sigma_{R_n^m}
    = \ord_t\zeta^*\sigma_{R_n^m}
    \geq m\ord_t R_n(F_t).
$$

It remains to bound the order of each determinant term.
Assign weight $s = 3k - \ell - 6$ to row $(k,\ell)$ and $r = 3i - j$ to
column $(j,i)$ of \Cref{eq:matrix}. By \Cref{eq:family}, whenever the entry is nonzero
its order is $(r - s)_+$. For $u = n - 4$,
$$ (r - s)_+ \geq (u - s)_+ - (u - r)_+. $$
Summing the right side over a determinant term gives the same bound for every
permutation. For $j \leq n - 3$ the contribution of column $(j,i)$ cancels that
of row $(i + 2,j)$. Of the remaining rows with $k = 0,1,n$, only the first two
values of $k$ contribute. The remaining columns have $j = n - 2,n - 1,n$.
Their weights are the consecutive integers $-n, \ldots, 2n - 7$. Thus
\begin{equation*}
    \ord_t R_n(F_t) \geq
    \sum_{\ell = 0}^{n - 3} (2n + 1 + 2 \ell) - \sum_{a = 1}^{2n - 4} a
    = (n - 2)(n + 1) = d_n. \qedhere
\end{equation*}
\end{proof}

\subsection{Evaluation on nodal bicubics}\label{sec:evaluation}

For the smoothing in \Cref{sec:rates} we will need the exact order of a section.
Let $U \subset \PP(V)$ be the open set of bicubics with at worst nodes, including
reducible curves. Since $\omega_C \cong \cO_C(1,1)$ is ample, we have a moduli map
$\varphi\colon U \to \M_4$. The incidence of a bicubic and a singular point
on it is a projective bundle over $Q$. A general bicubic singular at a
fixed point is integral with a single node, by Bertini and separation of
second jets. Thus the discriminant is irreducible and the complement of
$U$ has codimension at least two.
On a general pencil the degrees of $\lambda,\delta_{\irr},\delta_1,\delta_2$ are
$4,34,0,0$ \cite[Props.~3.1--3.2]{Fed}. Thus $\varphi^*H$ has degree one on a
general line. For $d$ sufficiently divisible we may identify
$\varphi^*\cO_{\M_4}(dH)$ with $\cO_U(d)$, and each $\varphi^*\sigma_I$
extends to a form of degree $d$ on $\PP(V)$.

Under this identification $\varphi^*\sigma_I$ is $I$ up to a nonzero scalar
independent of $I$. Indeed, the two systems give the same projective map on
general bicubics, so the corresponding forms differ by a common rational factor.
The degree $d$ invariants have no common divisor for $d$ sufficiently divisible.
They include powers of $I_2$ and of the irreducible discriminant of degree $34$,
whose square is invariant since $\SL_2 \times \SL_2$ has no nontrivial characters
and the involution acts by a sign. Hence the common rational factor has no
divisorial poles on $\PP(V)$ and is constant.

In particular, for a family in $U$ given by an equation $F_t$ with $F_0 \neq 0$,
the order of $\sigma_I$ along the family equals $\ord_t I(F_t)$.
If $\sigma_I$ vanishes along $d \delta_2$ and the central curve lies off
$\delta_2$, the corresponding section of $dE$ has the same order.

\section{Vanishing at the grid}\label{sec:initial}

Let $C_0 \subset Q$ be the union of three distinct lines in each ruling.
We call $C_0$ the \emph{grid}. Its dual graph is the complete bipartite graph
$K_{3,3}$. Write $t_{ij}$ for a smoothing parameter at the intersection of the
$i$th vertical and $j$th horizontal lines. Since all six components are rigid as
pointed curves, the nine $t_{ij}$ form a regular system of parameters on an
\'etale chart of $\cM_4$ at $C_0$. In this section we pull back divisors
and sections from $\M_4$ to the stack.

\begin{proposition}\label{prop:initial}
Let $s$ be a nonzero section of a positive Cartier multiple $dE$ on $\M_4$.
On $\cM_4$ we have $\ord_{C_0} s \geq d/2$.
If equality holds, then $18 \mid d$ and the initial form of $s$ is proportional to
$$ \left(\prod_{i,j = 1}^3 t_{ij}\right)^{d/18}. $$
\end{proposition}

We keep six of the nine nodes and study the first nonzero term in their
smoothing parameters. Several branches of the same boundary stratum pass
through the grid. Comparing these terms on different branches will also
determine the initial form in the case of equality.

\subsection{Keeping six nodes}

Label the six markings $p_1,p_2,p_3,q_1,q_2,q_3$.
The clutching morphism
$$ \gamma\colon \M_{0,6} \longrightarrow \cM_4 $$
attaches two fixed three-pointed rational curves $R_p$ and $R_q$ to a
six-pointed rational curve $R$ at the $p_i$ and the $q_j$, respectively.
Let $\mu$ be the order of vanishing of $s$ at the generic point of
$\gamma(\M_{0,6})$.

We work locally on the stack and keep track of the six labeled nodes.
Write $X_i$ and $Y_j$ for the smoothing parameters at $p_i$ and $q_j$,
respectively. In an \'etale deformation chart they cut out the branch of
the image of $\gamma$ on which the six nodes persist.
Normalizing at these nodes recovers $R_p,R_q$ and the six-pointed curve
$R$, even when $R$ is reducible. Each parameter cuts out the boundary branch
for one labeled node and hence is determined up to a unit
\cite[Fact~6.30 and Thm.~7.6]{Sch}.

Let $\mathcal I$ be the ideal of this branch. Each quotient
$\mathcal I^a/\mathcal I^{a + 1}$ is locally free on it, since the six
parameters form part of a regular system of parameters. In a local
frame $s$ lies in $\mathcal I^\mu$ at the generic point. Its successive
classes in these quotients for $a < \mu$ vanish by density, so
$s \in \mathcal I^\mu$ along the whole branch. This argument applies
separately to every choice of the six labeled nodes.

At the grid any two lines in the same ruling can serve as $R_p,R_q$,
with the other four forming a six-pointed rational tree. Thus every
monomial in the expansion of $s$ in the $t_{ij}$ has degree at least
$\mu$ in the parameters of any two rows, and likewise for any two columns.
Summing over the three pairs of rows counts each parameter twice, so
\begin{equation}\label{eq:row}
    \ord_{C_0} s \geq 3 \mu/2.
\end{equation}
It remains to prove that $\mu \geq d/3$ and to analyze equality.

The terms of degree $\mu$ in the six parameters give a section on $\M_{0,6}$
of the $\mu$th symmetric power of the conormal bundle of $\gamma$, twisted by
$\gamma^*\cO_{\cM_4}(dE)$. The conormal bundle splits as a sum over the six
labeled nodes. The summand for each node is the tensor product of the
cotangent lines on its two branches \cite[p.~17, before Prop.~2.16]{SvZ}.
Fixing nonzero tangent vectors at the markings on $R_p$ and $R_q$, we can
write this section as
$$
    \sum_{|\alpha| + |\beta| = \mu} s_{\alpha,\beta} X^\alpha Y^\beta, \qquad
    s_{\alpha,\beta} \in H^0\left(\M_{0,6},
        \gamma^*(dE) + \sum_i \alpha_i \psi_{p_i} + \sum_j \beta_j \psi_{q_j}\right).
$$
At least one coefficient is nonzero by the definition of $\mu$.
The set of pairs $(\alpha,\beta)$ with $s_{\alpha,\beta} \neq 0$ is invariant
under independent permutations of the two triples. Indeed, each relabeling
extends to an isomorphism of the corresponding three-pointed curve.

\subsection{Two triples on a rational curve}

Fix three distinct points $p_i$ of $\PP^1$ and put $q_j = gp_j$ for an
invertible $2 \times 2$ matrix $g$ up to scale. This gives a birational map
$$ \PP^3 \dashrightarrow \M_{0,6}. $$
It is regular for all invertible $g$. Only points in different triples
can collide. Blowing up the intersection of the corresponding
sections inserts a three-pointed rational component. Conversely, forgetting all but
the three $p_i$ and a single $q_j$ recovers $gp_j$ even at a collision.
As the three images $gp_j$ determine $g$ uniquely and vary independently,
they give local coordinates on $\M_{0,6}$ near these configurations.
Choose lifts of the $p_i$ to $\C^2$ and define nine planes
$$ \Pi_{ij} = \{L_{ij} = 0\}, \qquad L_{ij}(g) = \det(p_i,gp_j). $$
Near an invertible matrix each $L_{ij}$ is a local equation for the boundary
where $p_i$ and $q_j$ collide.

Each nonzero coefficient $s_{\alpha,\beta}$ pulls back to a homogeneous
polynomial $f_{\alpha,\beta}$ on the space of matrices. Indeed, the rational
map to $\M_{0,6}$ is defined in codimension one by properness, and both the
line bundle and its section extend across the remaining locus in $\PP^3$.

To compute the degree, restrict to a general line in $\PP^3$. In the resulting
ruled surface $\PP^1 \times \PP^1$ the $p_i$ give constant sections and the
$q_j$ have degree one. There are nine simple collisions $p_i = q_j$.
At each of the two intersections with $\det g = 0$ the three sections $q_j$
meet with distinct tangent directions, since
$\det(gp_j,gp_{j'}) = \det(g)\det(p_j,p_{j'})$.
Blowing up the eleven points gives self-intersection $0 - 3 = -3$ for
each $p_i$ and $2 - 3 - 2 = -3$ for each $q_j$. Thus every cotangent
class has degree three.

After gluing, all components are rational, so the Torelli map is constant
and the Hodge class has degree zero. The six persistent nodes contribute
$-18$ to $\delta_{\irr}$, and the nine pairwise collisions each create one
nonseparating node. At each triple collision the new node separates two
subcurves of genus two. There are no elliptic tails.
Thus $(\lambda,\delta_{\irr},\delta_1,\delta_2)$ have degrees $(0,-9,0,2)$.
By \Cref{eq:divisor} the degree of $dE$ is $-d/2$, whence
\begin{equation}\label{eq:polydegree}
    \deg f_{\alpha,\beta} = 3 \mu - d/2.
\end{equation}

\subsection{Matching two pairs}

Two simultaneous matches $q_j = p_i$ and $q_{j'} = p_{i'}$ define a line.
We obtain eighteen such lines
$$ \mathcal L = \{\Pi_{ij} \cap \Pi_{i'j'} \mid i \neq i',\ j \neq j'\}. $$
A general point of each line represents an invertible matrix with just
the two prescribed matches.

\begin{lemma}\label{lem:lines}
For a nonzero homogeneous polynomial $f$ on the space of matrices,
$$ \sum_{\ell \in \mathcal L} \ord_\ell f \leq 4\deg f. $$
Equality holds if and only if $f$ is a scalar multiple of a monomial
in the nine forms $L_{ij}$.
\end{lemma}

\begin{proof}
Each plane $\Pi_{ij}$ contains four lines of $\mathcal L$, and each line lies
in just its two defining planes. Removing a factor $L_{ij}$ therefore decreases
both sides by four. It suffices to prove strict inequality when $f$ has positive degree $h$
and no such factor.

Let $P_{ij}$ be the rank-one matrix up to scale with image $\langle p_i\rangle$
and kernel $\langle p_j\rangle$. It lies on $\Pi_{ij}$ but on none of the
four lines in that plane. Indeed, for $j' \neq j$ it sends $p_{j'}$ to a
nonzero multiple of $p_i$, so it lies on no $\Pi_{i'j'}$ with $i' \neq i$.
Write
$$
    n_{ij} = \operatorname{mult}_{P_{ij}} f, \qquad
    a = \sum_{\ell \in \mathcal L} \ord_\ell f.
$$
Restrict $f$ to $\Pi_{ij}$ and remove each of its four lines $\ell$ with
multiplicity $\ord_\ell f$. The remaining plane curve still has multiplicity
at least $n_{ij}$ at $P_{ij}$. Summing the resulting degree inequalities
over the nine planes gives
$$ 9h \geq \sum_{i,j} n_{ij} + 2a. $$
On the other hand, four lines of $\mathcal L$ pass through $P_{ij}$, namely
$\Pi_{ij'} \cap \Pi_{i'j}$ with $i' \neq i$, $j' \neq j$.
For each such line $\ord_\ell f \leq n_{ij}$, and each line passes through
two such points. Hence $4 \sum_{i,j} n_{ij} \geq 2a$, giving $a \leq 18h/5 < 4h$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:initial}]
Fix $f = f_{\alpha,\beta} \neq 0$ and let $\ell = \Pi_{ij} \cap \Pi_{i'j'}$
be one of the eighteen lines. We claim that
\begin{equation}\label{eq:line}
    \ord_\ell f \geq \mu - \alpha_i - \beta_j - \alpha_{i'} - \beta_{j'}.
\end{equation}
At a general point of $\ell$ the two collisions insert components $T,T'$.
As the middle graph in \Cref{fig:matches} shows, we can use $T,T'$ in place
of $R_p,R_q$ in the definition of $\gamma$. Removing them leaves a connected
tree of three rational curves with six markings.

Let $Z,Z'$ be the smoothing parameters at the nodes joining $T,T'$ to the
central component. The eight nodes give part of a single regular system of
parameters. Applying the order bound $\mu$ on each of the two branches gives,
in a local trivialization,
$$
    s \in (X_1,X_2,X_3,Y_1,Y_2,Y_3)^\mu
        \cap (X_i,Y_j,X_{i'},Y_{j'},Z,Z')^\mu.
$$
In the completed local ring each monomial of $s$ belongs to both ideals.
The coefficient of $X^\alpha Y^\beta$ therefore has order at least
$\mu - \alpha_i - \beta_j - \alpha_{i'} - \beta_{j'}$ in $Z,Z'$.
On the first branch these parameters pull back to $L_{ij},L_{i'j'}$ up to
units, proving \Cref{eq:line}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    x=1cm, y=1cm, line width=.46pt, font=\small,
    component/.style={circle,draw,fill=white,inner sep=1.75pt},
    fixed/.style={component,fill=black},
    crossing/.style={preaction={draw=white,line width=2.5pt}}
  ]
  \begin{scope}
    \coordinate (P) at (0,0);
    \coordinate (R) at (1.4,0);
    \coordinate (Q) at (2.8,0);
    \draw (P) -- (R) -- (Q);
    \foreach \a/\b in {P/R,R/Q} {
      \draw (\a) to[bend left=66] (\b) to[bend left=66] (\a);
    }
    \node[fixed,label=left:$R_p$] at (P) {};
    \node[component,label={[label distance=3pt]below:$R$}] at (R) {};
    \node[fixed,label=right:$R_q$] at (Q) {};
  \end{scope}
  \node at (4.05,0) {$\rightsquigarrow$};
  \begin{scope}[xshift=5.3cm]
    \coordinate (P) at (0,0);
    \coordinate (R) at (1.65,0);
    \coordinate (Q) at (3.3,0);
    \coordinate (T) at (1.65,1.15);
    \coordinate (T') at (1.65,-1.15);
    \draw (P) -- (R) -- (Q);
    \draw (P) -- node[above left=-1pt] {$X_i$} (T)
              -- node[above right=-1pt] {$Y_j$} (Q);
    \draw (P) -- node[below left=-1pt] {$X_{i'}$} (T')
              -- node[below right=-1pt] {$Y_{j'}$} (Q);
    \draw (T) -- node[right] {$Z$} (R) -- node[right] {$Z'$} (T');
    \node[component,label=left:$R_p$] at (P) {};
    \node[component,label=below left:$R$] at (R) {};
    \node[component,label=right:$R_q$] at (Q) {};
    \node[fixed,label=above:$T$] at (T) {};
    \node[fixed,label=below:$T'$] at (T') {};
  \end{scope}
  \node at (9.85,0) {$\rightsquigarrow$};
  \begin{scope}[xshift=11.1cm]
    \foreach \i/\y in {1/1.07,2/.18,3/-1.07} {
      \coordinate (L\i) at (0,\y);
      \coordinate (N\i) at (2.18,\y);
    }
    \foreach \i in {1,2,3} {
      \draw (L\i) -- (N\i);
    }
    \draw (L1) -- (N2) (L2) -- (N3);
    \draw[crossing] (L2) -- (N1) (L3) -- (N2);
    \draw[crossing] (L1) -- (N3);
    \draw[crossing] (L3) -- (N1);
    \node[fixed,label=left:$R_p$] at (L1) {};
    \node[fixed,label=left:$R_q$] at (L2) {};
    \node[component,label=left:$R$] at (L3) {};
    \node[component,label=right:$T$] at (N1) {};
    \node[component,label=right:$T'$] at (N2) {};
    \node[component,label=right:$T''$] at (N3) {};
  \end{scope}
\end{tikzpicture}
\caption{Black vertices indicate the chosen pair of fixed components.
After two collisions, $T,T'$ can replace $R_p,R_q$.
A third collision gives the grid.}
\label{fig:matches}
\end{figure}

Each index in either triple occurs twelve times among the eighteen pairs
of matches. Summing \Cref{eq:line} and using \Cref{lem:lines} and
\Cref{eq:polydegree} gives
$$
    6 \mu = 18 \mu - 12(|\alpha| + |\beta|) \leq \sum_{\ell \in \mathcal L} \ord_\ell f
    \leq 4(3 \mu - d/2).
$$
Thus $\mu \geq d/3$, proving the order bound by \Cref{eq:row}.

\smallskip
\noindent\emph{The case of equality.}
Suppose $\ord_{C_0} s = d/2$ and put $k = d/6$. Then $\mu = 2k$.
Write the exponents of each initial monomial as a $3 \times 3$ matrix.
The entries sum to $3k$, while any two rows or any two columns have sum at
least $2k$. Hence each row and each column has sum $k$.

For every nonzero coefficient $s_{\alpha,\beta}$ both inequalities in the
preceding display are now equalities. In particular \Cref{lem:lines} gives
$f_{\alpha,\beta} = c \prod_{i,j} L_{ij}^{m_{ij}}$ with $c \in \C^*$.
For each line, equality in \Cref{eq:line} means that the exponents satisfy
$$ m_{ij} + m_{i'j'} = (k - \alpha_i - \beta_j) + (k - \alpha_{i'} - \beta_{j'}). $$
Each pair of matches extends uniquely to a bijection of the two triples.
The three pairwise sums determine the three exponents, so
$$ m_{ij} = k - \alpha_i - \beta_j \qquad\text{for all }i,j. $$

At the identity matrix the three simultaneous collisions give the grid,
as in the last graph of \Cref{fig:matches}. Label its rows by $R_p,R_q,R$
and its columns by the three inserted components in order of the matches
$p_i = q_i$. Only $L_{11},L_{22},L_{33}$ vanish at the identity. They form
a regular system of parameters there and agree up to units with the three
smoothing parameters of the last row on the branch specified by $R_p,R_q$.
The sum of their exponents is
$$ \sum_i m_{ii} = 3k - |\alpha| - |\beta| = k. $$
Thus each nonzero coefficient $s_{\alpha,\beta}$ contributes a monomial of
total degree $\mu + k = 3k$ with exponent matrix
$$
    \begin{pmatrix}
        \alpha_1 & \alpha_2 & \alpha_3 \\
        \beta_1 & \beta_2 & \beta_3 \\
        k - \alpha_1 - \beta_1 & k - \alpha_2 - \beta_2 & k - \alpha_3 - \beta_3
    \end{pmatrix}.
$$
Changing the smoothing parameters by units only rescales this monomial in
the initial form. Distinct pairs $(\alpha,\beta)$ give different first two
rows, so their contributions cannot cancel. Conversely, every initial monomial
arises in this way since its degree in the first two rows is $\mu$.

Relabeling the $q_j$ on $\M_{0,6}$ permutes $\beta$ while keeping $\alpha$
fixed. The resulting coefficient is again nonzero as a section on $\M_{0,6}$.
Applying the same calculation at the identity to this coefficient gives
another initial monomial, with the third row determined by the column sums.
Since any two rows may play the roles of $R_p,R_q$, we can fix one row,
permute a second row arbitrarily and recover the third in this way.

Subtract $k/3$ from every entry of every initial exponent matrix, so that
all row and column sums become zero. If a nonzero entry occurs, choose one
of largest absolute value among all entries of all these matrices.
Since its column sums to zero, some other row is nonzero. That row has
entries of both signs. Keeping the chosen entry fixed, permute the other
row to put an entry of the same sign in the same column. In the resulting
matrix the third entry of that column has strictly larger absolute value,
a contradiction. Thus all the original exponents equal $k/3 = d/18$,
as claimed.
\end{proof}

\section{Smoothing the grid at two rates}\label{sec:rates}

In the equality case of \Cref{prop:initial} all nine smoothing
parameters occur with the same exponent. We exploit this by smoothing
three nodes to order $q$ and the other six to order $q + 1$.
For an integer $q \geq 2$ consider a smoothing of $C_0$ over $\C[[t]]$ with
\begin{equation}\label{eq:rates}
    e_{ij} = \ord_t t_{ij} =
    \begin{cases}
        q & \text{if } i = j, \\
        q + 1 & \text{if } i \neq j.
    \end{cases}
\end{equation}
We write $\ord_t s$ for the order of the pullback of a section $s$ along this family.

Such a smoothing exists among bicubics. If $F_0$ defines the grid, take
$$ F_t = F_0 + t^q F_1 + t^{q + 1} F_2, $$
where $F_1$ is nonzero at the three diagonal nodes and vanishes at the
other six, and $F_2$ is nonzero at those six nodes. We can prescribe these
values by interpolation in the two rulings. Up to a nonzero scalar, the
linear term of each smoothing parameter is the value of the perturbation
at the corresponding node. The higher terms have order at least $2q > q + 1$,
giving \Cref{eq:rates}. In particular the generic fiber is smooth.

\begin{lemma}\label{lem:uniform}
Suppose the section ring of a positive Cartier multiple $rE$ is finitely
generated. Then for all sufficiently large $q$, every section $s$ of $dE$
with $d \in r\Z_{> 0}$ satisfies
\begin{equation}\label{eq:uniform}
    \ord_t s \geq \frac{3q + 2}{6}\,d
\end{equation}
along any smoothing satisfying \Cref{eq:rates}.
\end{lemma}

\begin{proof}
Fix a nonzero section $s$ of $dE$ and expand it in the smoothing
parameters at the grid.
Every term of degree greater than $d/2$ has order at least
$q(\lfloor d/2\rfloor + 1)$, which exceeds the required bound for $q$
sufficiently large compared with $d$. By \Cref{prop:initial} the only other
possible term is a scalar multiple of $(\prod t_{ij})^{d/18}$, of order
$$ \frac{d}{18} \big(3q + 6(q + 1)\big) = \frac{3q + 2}{6}\,d. $$
We may choose $q$ large enough for this argument to apply to a finite set
of homogeneous generators simultaneously. Orders add under multiplication
and the order of a sum is at least the minimum of the orders of its terms.
Thus \Cref{eq:uniform} holds in all degrees of the ring.
\end{proof}

\subsection{The order of a theta determinant}

We now let the determinant vary with $q$. For the family $F_t$ above
and $n = 3q + 3$, we claim
\begin{equation}\label{eq:violation}
    \ord_t R_n(F_t) = \frac{3(n + 1)}{2}\,q(q + 1)
    = \frac{3q + 2}{6}\,d_n - \frac{n + 1}{3}.
\end{equation}
The last term gives the strict inequality we need to contradict
\Cref{eq:uniform}. To compute the order we twist the line bundle
in \Cref{eq:theta} by a divisor supported on the special fiber so
that the resulting line bundle has no cohomology.

Write $\mathcal C$ for the family, $V_i,H_j$ for the vertical and
horizontal lines of the grid and $P_{ij} = V_i \cap H_j$. We compute
on $\mathcal C$ itself. Put
$$
    c = q(q + 1), \qquad a_{ij} = c/e_{ij}, \qquad
    T = c \sum_i V_i.
$$
At $P_{ij}$ the completed local equation is $xy = t^{e_{ij}}$, with
$V_i$ defined by $(x,t)$. Thus $T$ is Cartier, with local equation
$x^{a_{ij}}$. Each row and column of $(a_{ij})$ sums to
$3q + 1 = n - 2$. It follows that
$$ T \cdot H_j = n - 2, \qquad T \cdot V_i = 2 - n, $$
where the second equality uses the principal divisor of $t$.

The line bundle $\cL = \cO_{\mathcal C}(n,1 - n)$ has degrees
$1 - n$ and $n$ on $V_i$ and $H_j$, respectively. Thus $\cL(-T)$
has degrees $-1$ and $2$. A section on the grid vanishes on the
vertical lines, hence at three points of each horizontal line, so
it vanishes everywhere. Since the Euler characteristic is zero,
$\cL(-T)$ is acyclic by cohomology and base change.

In particular $\cL$ is acyclic on the generic fiber and
$H^0(\mathcal C,\cL) = 0$ by flatness. By \Cref{eq:theta} the
cohomology of $\cL$ is computed by the square matrix $M_n(F_t)$ over
$\C[[t]]$. Thus $R_n(F_t) \neq 0$ and
$$
    \ord_t R_n(F_t)
    = \operatorname{length}_{\C[[t]]} H^1(\mathcal C,\cL)
    = -\chi(\cL|_T),
$$
where $\chi$ is over $\C$. The last equality follows from the
restriction sequence for $T$.

The vertical lines are disjoint. Filter $\cO_{cV_i}$ by order along
$V_i$. For $0 \leq k < c$, dividing by $t^k$ and restricting to $V_i$
identifies the $k$th quotient with
$$
    \cO_{V_i}\Big(\sum_j \lfloor k/e_{ij}\rfloor P_{ij}\Big).
$$
Indeed at $P_{ij}$ substitute $x = t^{e_{ij}}/y$. The coefficient
of $t^k$ then has a pole of order at most $\lfloor k/e_{ij}\rfloor$
in $y$, and the monomial
$x^{\lfloor k/e_{ij}\rfloor} t^{k \bmod e_{ij}}$ attains this order.
Away from the nodes $t$ is a local equation of $V_i$. The filtration
ends at $k = c$ since $\mathcal C$ is normal and $cV_i$ is Cartier.

As $e_{ij}$ divides $c$, summing the degrees gives
$$
\begin{aligned}
    \chi(\cL|_{cV_i})
        &= c(2 - n) + \sum_j \sum_{k = 0}^{c - 1} \lfloor k/e_{ij}\rfloor \\
        &= c(2 - n) + \frac{c}{2}\sum_j (a_{ij} - 1)
         = -\frac{c(n + 1)}{2}.
\end{aligned}
$$
Summing over the three vertical lines proves \Cref{eq:violation}.

\begin{proof}[Proof of \Cref{thm:main} in genus four]
Suppose the section ring of a positive Cartier multiple $rE$ is finitely
generated. Choose $q$ as in \Cref{lem:uniform}, set $n = 3q + 3$ and take $m$
sufficiently divisible with $r \mid md_n$. By \Cref{prop:det} the invariant
$R_n^m$ gives a section $s$ of $md_nE$. Our family consists of bicubics
with at worst nodes, and the grid has no separating node. The evaluation
formula in \Cref{sec:evaluation} and the computation in \Cref{eq:violation}
therefore give
$$
    \ord_t s = m\ord_t R_n(F_t)
    = \frac{3q + 2}{6}\,md_n - \frac{m(n + 1)}{3},
$$
contradicting \Cref{eq:uniform}. Thus $R(\M_4,rE)$ is not finitely generated for
any such $r$.

Taking $q = 2$ in \Cref{eq:violation} gives $R_9 \neq 0$, so \Cref{prop:det}
provides a nonzero section of a positive Cartier multiple of $E$.
This multiple is linearly equivalent to an effective Cartier divisor.
By Hu and Keel \cite[Prop.~1.11(4)]{HK} its section ring would be finitely
generated if $\M_4$ were a Mori dream space.
This completes the proof of \Cref{thm:main}.
\end{proof}

\section{Finite quotients}\label{sec:one}

We will use all sections of line bundles of invariant class on the
ordered space. This allows us to replace each block of a partition
by a single marking even when we cannot choose a marking in each
block equivariantly.

Let $q\colon Y \to X = Y/G$ be a finite quotient of a normal
projective variety, with $X$ $\Q$-factorial. Then
$$ q^*\Pic(X)_\Q = \Pic(Y)_\Q^G. $$
Indeed pullback is injective by the norm. For surjectivity, average a
representative of an invariant class over $G$ and divide its coefficients
by the ramification indices to descend it. Our moduli spaces and their
finite quotients have finite quotient singularities. A line bundle on the
stack descends to its coarse space after taking a power killing the
stabilizer actions on the fibers. Sections of a pulled-back line bundle
agree on the stack and on the coarse space.

\begin{lemma}\label{lem:finite}
Suppose $\Pic(Y)_\Q = N^1(Y)_\Q$. Let $\Lambda$ be a lattice of Cartier
divisors on $Y$ with $\Lambda_\Q \cong \Pic(Y)_\Q^G$ via the class map.
Then $X$ is a Mori dream space if and only if the ring
$$ R(Y,\Lambda) = \bigoplus_{D \in \Lambda} H^0(Y, \cO(D)) $$
is finitely generated.
\end{lemma}

\begin{proof}
Finite generation passes to a sublattice of finite index by taking
invariants under the character group of the lattice quotient.
Conversely, each homogeneous element has a power in the smaller ring.
Apply the finiteness argument of \Cref{sec:positive} in the field
$\C(Y)$ with grading variables adjoined.

We may therefore pass to a sublattice of finite index and identify the
basis bundles with pullbacks from $X$. Extending the identifications
multiplicatively gives compatible linearizations. By the projection
formula the invariant sections form the multisection ring on $X$.
Finite generation passes to this ring by finite group invariants, and in
the opposite direction by integrality using the orbit polynomial.
Since $\Pic(X)_\Q = N^1(X)_\Q$ by pullback, the Cox ring criterion
\cite[Prop.~2.9]{HK} gives the result. See also
\cite[Thms.~2.19 and 3.1]{Oka}.
\end{proof}

For $\M_{g,n}$ the equality $\Pic(\M_{g,n})_\Q = N^1(\M_{g,n})_\Q$
follows from \cite{Keel} for $g = 0$ and
\cite[Thm.~B and Prop.~7.3]{FV} for $g \geq 1$.
In applying \Cref{lem:finite} we allow arbitrary sections in invariant
degrees. In \Cref{sec:two} we will need sections pulled back from
the quotient itself.

\begin{corollary}\label{cor:formal}
Under the hypotheses of \Cref{lem:finite}, let $D_1,\ldots,D_r$ be
Cartier divisors on $Y$ of $G$-invariant class. If $X$ is a Mori dream
space, their multisection ring is finitely generated. We may keep a
separate formal degree for each divisor and restrict the degrees to
any rational polyhedral cone. The same conclusion holds on the
complement of any effective $\Q$-Cartier divisor of $G$-invariant class.

Conversely, finite generation on $Y$ in all degrees suffices if the
classes span $\Pic(Y)_\Q^G$.
\end{corollary}

\begin{proof}
After passing to a sublattice of finite index, choose a basis of the
formal degrees mapping to independent classes and principal divisors.
Complete the independent classes to a rational basis of $\Pic(Y)_\Q^G$
and use \Cref{lem:finite}. Principal divisors contribute Laurent variables.
Restriction to a sublattice or a rational polyhedral cone preserves
finite generation by Gordan's lemma applied to the exponents in
homogeneous generators.

To pass to $Y \setminus \Supp L$, include a positive Cartier multiple
of the effective divisor $L$ as a further formal degree. Invert its defining section and take
degree zero in this variable. Clearing poles along $L$ identifies
the resulting ring with the multisection ring on the complement.
Finite generation again follows from Gordan's lemma. In particular,
taking no other divisors gives finite generation of the ring of
regular functions on the complement.

For the converse restrict to a set of independent degrees spanning
the invariant space.
\end{proof}

\begin{proposition}\label{prop:blocks}
Let $G \subseteq S_n$ act on $\M_{g,n}$ by permuting the markings.
\begin{enumerate}
    \item If $H \subseteq S_n$ and $\Pic(\M_{g,n})_\Q^G = \Pic(\M_{g,n})_\Q^H$,
          then $\M_{g,n}/G$ is a Mori dream space if and only if $\M_{g,n}/H$ is.
          This holds in particular if the groups have the same orbits on subsets
          of the labels.
    \item Suppose $G$ preserves a partition into $k$ blocks, with induced
          group $H \subseteq S_k$ on the blocks and $2g - 2 + k > 0$.
          If $\M_{g,n}/G$ is a Mori dream space, so is $\M_{g,k}/H$.
\end{enumerate}
\end{proposition}

\begin{proof}
For the first assertion, use the same lattice in \Cref{lem:finite}
for both groups. To see why equality of the orbits suffices, consider
the tautological generators \cite[Thm.~B]{FV}. The
$\psi$-classes are indexed by singletons, and the separating boundaries
by a genus and a subset, up to taking the other side. Averaging these
generators suffices.

For the second assertion, let $r\colon \M_{g,n} \to \M_{g,k}$ retain one
marking per block. Let $j\colon \M_{g,k} \to \M_{g,n}$ attach a fixed smooth
rational tail at each marking corresponding to a block of size at least
two. For $\sigma \in G$ write $\bar \sigma$ for its action on the blocks.
The maps
$$ r_\sigma = \bar \sigma^{-1} \circ r \circ \sigma $$
are all left inverses to $j$, since retaining just one marking on
each attached tail contracts that tail.

Choose a lattice $\Lambda$ of line bundles on $\M_{g,k}$ spanning
$\Pic(\M_{g,k})_\Q^H$ as in \Cref{lem:finite}. For $L \in \Lambda$ put
$$ N(L) = \bigotimes_{\sigma \in G} r_\sigma^* L. $$
The class of $N(L)$ is $G$-invariant since
$r_\sigma \circ \tau = \bar \tau \circ r_{\sigma \tau}$ for $\tau \in G$.
Moreover $j^*N(L) \cong L^{\otimes |G|}$. If $\M_{g,n}/G$ is a Mori
dream space, the ring in degrees $N(L)$ is finitely generated by
\Cref{cor:formal}.

Restricting along $j$ gives a finitely generated subalgebra of
$R(\M_{g,k},\Lambda)$. For every section $s$ of $L$ the product
$\prod_{\sigma \in G} r_\sigma^*s$ restricts to $s^{|G|}$.
Thus $R(\M_{g,k},\Lambda)$ is integral over this subalgebra, and the
argument in \Cref{lem:finite} proves the assertion.
\end{proof}

For $n \geq 3$ the stabilizer in $S_n$ of any subset of the labels
contains a transposition. Hence $A_n$ and $S_n$ have the same orbits
on subsets. By \Cref{prop:blocks}, $\M_{g,n}/A_n$ is a Mori dream space
if and only if $\M_{g,n}/S_n$ is.
Forgetting a $G$-invariant set of markings also gives a surjective
morphism of quotients whenever the target is stable.

\subsection{Genus at least two}

To show that $\M_{g,n}/G$ is not a Mori dream space, it suffices to
find a $G$-invariant nef class on $\M_{g,n}$ that is not semiample.
Indeed, the class descends to a nef class under the finite quotient
map, and every nef divisor on a Mori dream space is semiample
\cite[Def.~1.10]{HK}.

For $g \geq 3$ and $n \geq 1$, we can use \Cref{prop:blocks}
directly. The partition with one block reduces the assertion to
$\M_{g,1}$, where $\psi_1$ is nef and not semiample
\cite[Cor.~3.1]{Kee}.

For $g = 2$ and $n \geq 3$ use the symmetric nef class $\sum_i \psi_i$.
Attach a fixed tail carrying the last $n - 1$ markings at the second marking of
$\M_{2,2}$. The pullback is $\psi_1$, which is not semiample
\cite[Cor.~4.2]{Cho}.

In view of \Cref{thm:main,sec:positive}, the only remaining case
of \Cref{thm:positive} with $g \geq 2$ is $g = n = 2$.
By finite descent it suffices to prove that $\M_{2,2}/S_2$ is not
a Mori dream space. We do this in \Cref{sec:two}.

\section{Permutation quotients in genus one}\label{sec:elliptic}

For $g = 1$ and $n = 1, 2$, the space $\M_{1,n}$ is a Mori dream space,
so the same holds for $\M_{1,n}/G$ for every $G \subseteq S_n$.
If $G$ has at least three orbits, group the orbits into three nonempty
blocks. The induced action on the blocks is trivial. By \Cref{prop:blocks}
it suffices to use the infinitely many extremal rays on $\M_{1,3}$
\cite[Thm.~1.1]{CC}. See also \cite[Thm.~5.2]{CC}. It remains to treat
$n \geq 3$ and groups with one or two orbits.

We write $\delta_I = \delta_{0:I}$ and
$B_k = \sum_{|I| = k} \delta_I$ on $\cM_{1,n}$.
For a primitive vector $\mathbf a$ of nonzero integers summing to
zero, let $D_{\mathbf a}$ be the closure of the locus $\sum_i a_i p_i = 0$ on smooth elliptic curves.
We use the formula of the first author and Coskun \cite[Prop.~3.1]{CC}
\begin{equation}\label{eq:cc}
    [D_{\mathbf a}] =
    \left(\tfrac{1}{2} \sum_i a_i^2 - 1\right)\lambda
        - \sum_{|I| \geq 2} \left(\sum_{\{i,j\} \subseteq I}a_i a_j\right)\delta_{0:I}
        - \delta_{0:[n]}.
\end{equation}

\subsection{Three and four markings}

\begin{proposition}\label{prop:fanotype}
The quotients of $\M_{1,3}$ by $\langle (12) \rangle$ and of $\M_{1,4}$
by the Klein four group of double transpositions are of Fano type.
\end{proposition}

\begin{proof}
Write $G$ for the indicated group in either case.

Let $R_4$ be the sum
of the three divisors obtained by permuting $(1,1,-1,-1)$ up to sign.
By \Cref{eq:cc} its class is $3 \lambda + B_2 + 3B_3 + 3B_4$. Put
\begin{align*}
    \Gamma_3 & = -\tfrac{1}{2} D_{1,1,-2} - \delta_{\{1,2\}}
        + \tfrac{1}{2} (\delta_{\{1,3\}} + \delta_{\{2,3\}}) - B_3, \\
    \Gamma_4 & = \tfrac{1}{3} B_2 + \tfrac{2}{3} B_3 - B_4 - R_4.
\end{align*}

Every component of $\Gamma_n$ with negative coefficient occurs
in the ramification divisor $R$ of
$q\colon \cM_{1,n} \to \M_{1,n}/G$, computed on smooth local charts
finite over the quotient. On a smooth elliptic curve the involution
$z \mapsto p_i + p_j - z$ exchanges $p_i$ and $p_j$. It fixes the
third marking on $D_{1,1,-2}$ for $i = 1$, $j = 2$, and exchanges
the other pair on the corresponding summand of $R_4$. These three
summands are distinct since the primitive relations define different
connected kernels on a fixed elliptic curve.
The remaining involutions come from the two-pointed rational tail
along $\delta_{\{1,2\}}$ for $n = 3$ and the unmarked elliptic tail
along $B_n$ in both cases.

Thus $R + \Gamma_n$ descends to an effective $\Q$-divisor $\Delta$.
At a prime of ramification index $e$ and coefficient $b$ in $\Gamma_n$,
the coefficient downstairs is $(e - 1 + b)/e$. We have
$$ K_{\cM_{1,n}} + \Gamma_n = q^*(K_{\M_{1,n}/G} + \Delta). $$
The positive part of $\Gamma_n$ has normal crossings and coefficients
less than one. Decreasing coefficients preserves the klt discrepancy
inequalities. The ramification formula for discrepancies
\cite[Prop.~5.20]{KM} implies that $(\M_{1,n}/G,\Delta)$ is klt.

The formulas for the canonical and log kappa classes
\cite[\S2]{CC}, \cite[\S7]{Cho} give
\begin{align*}
    K_{\cM_{1,n}} & = (n - 11)\lambda + \sum_{k = 2}^n (k - 2)B_k, &
    \kappa & = n \lambda + \sum_{k = 2}^n (k - 1)B_k.
\end{align*}
Substituting \Cref{eq:cc} we obtain
$$
    -(K_{\cM_{1,3}} + \Gamma_3) = \tfrac{1}{2} \kappa + \tfrac{15}{2} \lambda,
        \qquad
    -(K_{\cM_{1,4}} + \Gamma_4) = \tfrac{2}{3} \kappa + \tfrac{22}{3} \lambda.
$$
Since $\kappa$ is ample \cite[\S7]{Cho} and $\lambda$ is nef, the two
classes are ample. Ampleness descends under the finite quotient map.
\end{proof}

Both quotients are therefore Mori dream spaces \cite[Cor.~1.3.2]{BCHM}.
By finite descent, $\M_{1,3}/G$ is a Mori dream space whenever $G$
contains a transposition. This also holds for $G = A_3$ by comparison
with $S_3$ in \Cref{prop:blocks}. Every transitive subgroup of $S_4$
contains the Klein four group of double transpositions unless it is
generated by a four-cycle. In the latter case the group has the same
orbits on subsets as its dihedral normalizer, which contains the
Klein four group. Thus $\M_{1,4}/G$ is a Mori dream space for every
transitive $G \subseteq S_4$.

\subsection{A test on the three-pointed space}\label{sec:forms}

On a smooth elliptic curve $E$ vary three markings $A,B,C$ as
$$ (0,uz + c,vz + d), \qquad z \in E, $$
for integers $u,v$ and general $c,d \in E$. Stabilize pair collisions by
inserting a rational tail. The boundary divisors
$\delta_{\{A,B\}},\delta_{\{A,C\}},\delta_{\{B,C\}}$ have degrees
$u^2,v^2,(u - v)^2$, respectively, while $\lambda$ and the triple
boundary have degree zero. Thus each line bundle on $\cM_{1,3}$ gives a binary
quadratic form. These forms are positive semidefinite for effective
classes, since for each direction the curves cover the open part as
$E,c,d$ vary. In particular,
$$
    \psi_B \longmapsto P = u^2 + (u - v)^2, \qquad
    D_{-m - 1,m,1} \longmapsto (mu + v)^2.
$$
The second equality follows from \Cref{eq:cc}.

\begin{lemma}\label{lem:rank-one}
Suppose that $\M_{1,n}/G$ is a Mori dream space. Fix a morphism
$j\colon \cM_{1,3} \to \cM_{1,n}$. Among the nonzero restrictions
along $j$ of sections of $G$-invariant class, the forms of rank one
span only finitely many rays.
\end{lemma}

\begin{proof}
After taking powers we may work in the ring of \Cref{lem:finite}.
In a homogeneous expression in the generators some monomial restricts
nontrivially. The form of its restriction is a sum of positive
semidefinite forms. If the sum has rank one, each nonzero summand
spans the same ray, as one sees by considering the kernel.
\end{proof}

\subsection{Two pairs of markings}

For $n = 4$, suppose $G$ has two orbits of size two. By finite
descent it suffices to treat $G = \langle (12),(34)\rangle$.
For each $m \geq 2$ consider
$$ D_{-m,m,1,-1} + 2m(\delta_{\{1,4\}} + \delta_{\{2,3\}}). $$
The two boundary terms make its class $G$-invariant. Indeed, by
\Cref{eq:cc} the four mixed pairs now have the same coefficient $m$.
A triple has coefficient $m^2$ if it contains $\{1,2\}$ and $1$ otherwise.

Attach the tail carrying $1,3$ at $A$ and label $B,C$ by $2,4$.
The divisor does not contain $\delta_{\{1,3\}}$, so its section
restricts nontrivially. The two triple boundaries meeting this tail
contribute $m^2u^2$ and $v^2$. The pair $\{2,4\}$ contributes
$m(u - v)^2$, and the self-intersection of $\delta_{\{1,3\}}$
contributes $-m \psi_A$, of degree $-m(u^2 + v^2)$. Thus the form is
$$ m^2u^2 + v^2 + m\big((u - v)^2 - u^2 - v^2\big) = (mu - v)^2. $$
As $m$ varies we obtain infinitely many rank-one rays, contrary to
\Cref{lem:rank-one}.

\subsection{Three blocks of markings}

For the remaining cases we partition the labels into three blocks
$A,B,C$ and attach a fixed smooth rational tail for each block of
size at least two. We call the resulting copy of $\cM_{1,3}$ the spine.
For $i,j$ in the same block let $\pi_{ij}$ retain these two labels and put
$$ T_{ij} = \pi_{ij}^*(\lambda + \delta_{0:12}) = \pi_{ij}^*\psi_1. $$
This class is semiample since $\psi_1$ is nef on the toric surface
$\M_{1,2}$. It restricts trivially to the spine since the two retained
markings lie on a rigid three-pointed tail. We may therefore choose an effective
rational representative disjoint from the spine.

For $m \geq 2$ let $D_0$ be the average of the pullbacks of
$D_{-m - 1,m,1}$ as we retain one label per block. Each choice gives
a left inverse to attachment, so $D_0$ restricts to $D_{-m - 1,m,1}$.
Since the attached tails are smooth, a boundary $\delta_I$ can meet
the spine only if $I$ is a union of blocks. We will make the class
invariant by adding boundary divisors disjoint from the spine.

For $n = 4$ and orbits of sizes one and three, it suffices to consider
$\M_{1,4}/S_3$. Let $A$ consist of the fixed marking and partition the
other orbit into a singleton $B$ and a pair $C$. Write $T_C$ for the
class of the pair and take $U = m(m + 1)$. By \Cref{eq:cc}, the
coefficient of $\delta_I$ in $D_0 + (U + 1)T_C$ for a subset
meeting the three blocks in $i,j,k$ labels is
$$
    (U + 1) \binom{k}{2} + Uij + \tfrac{m + 1}{2} ik
        - \tfrac{m}{2} jk - \tfrac{1}{2} ijk.
$$
For fixed $i$ and $j + k = 1$ the maximum occurs at $j = 1$.
For $j + k = 2$ it occurs at $j = 0$. Thus every union of blocks
attains the maximum in its orbit. Adding boundaries disjoint from
the spine makes the class invariant. Its restriction gives
the ray of $(mu + v)^2$ for every $m$, which rules out finite generation.

\subsection{Five or more markings}\label{sec:five}

\begin{proposition}\label{prop:five}
For $n \geq 5$ the space $\M_{1,n}/S_n$ is not a Mori dream space.
\end{proposition}

\begin{proof}
Take the blocks $A,B,C$ of sizes $1,2,c$, where $c = n - 3$.
Write $S$ for the spine. We will use the same divisors for all $c$.
When $c = 2$ we must distinguish the two blocks of size two before
restricting to $S$.

For $c \geq 3$ let $Q(s)$ be the form of a nonzero restriction
$s|_S$. For $c = 2$ first restrict to $W = \delta_C$. Both tails are
rigid, so $S = W \cap \delta_B \cong \cM_{1,3}$. For a section $s$
of $L$ nonzero on $W$ put $t(s) = \ord_S(s|_W)$. Let $Q(s)$ be the
form of its first nonzero term along $S$. This is a section of
$L|_S \otimes \LL_B^{t(s)}$ since $\cO_W(-S)|_S \cong \LL_B$.

Suppose that $\M_{1,n}/S_n$ is a Mori dream space. For $c \geq 3$,
\Cref{lem:rank-one} allows only finitely many rank-one rays for $Q(s)$
among sections of symmetric class. The same holds for $c = 2$. Indeed,
after taking a power we may express $s$ in the homogeneous generators
of \Cref{lem:finite}. Some monomial survives on $W$ with order
$t' \leq t(s)$. Writing $s_j$ for its factors, counted with multiplicity,
we have
$$ Q(s) = \sum_j Q(s_j) + (t(s) - t')P, \qquad P = u^2 + (u - v)^2. $$
Since $P$ is positive definite, rank one forces $t' = t(s)$ and some
generator gives the same ray.

For each $m \geq 3$ we now construct a section giving the ray of
$(mu + v)^2$. Set $a = m(m + 1)/2$. Using the divisors $D_0,T_{pq}$
above, consider
$$
    a^{-1}D_0 + 4T_B + h \sum_{\{p,q\} \subseteq C} T_{pq} + t\delta_B,
    \qquad (h,t) =
    \begin{cases}
        (6 - 2/m,\,2 - 2/m) & c = 2, \\
        (2,0) & c \geq 3.
    \end{cases}
$$
If $I$ contains $i,j,k$ labels of $A,B,C$, respectively, the coefficient
of $\delta_I$ in this class is
\begin{equation}\label{eq:three-blocks}
    4\binom{j}{2} + h\binom{k}{2} + ij + \frac{2ik}{cm}
        - \frac{jk}{c(m + 1)} - \frac{ijk}{cm(m + 1)}
        + t\mathbf 1_{I = B}.
\end{equation}
For instance, the three retained labels all belong to $I$ in a
proportion $ijk/(2c)$ of the choices defining $D_0$. The last term
of \Cref{eq:cc} therefore contributes $-ijk/(cm(m + 1))$ after
division by $a$.

We claim that every union of blocks maximizes \Cref{eq:three-blocks}
among subsets of its size. For $c = 2$ direct substitution gives
$$
    \begin{array}{c|ccc}
        |I| & 2 & 3 & 4 \\ \hline
        \text{union of blocks} & h & 6 & 4 + h - 2/(m + 1) \\
        \text{maximum among the others} & 1 & h - 1/(m + 1) & 7 - 1/m .
    \end{array}
$$
The two pairs tie since $4 + t = h$, and the two triples tie since
$6 = h + 2/m$.

For $c \geq 3$ fix $\ell = |I|$. The maximum for fixed $r = i + j$ is
$$
    (\ell - r)(\ell - r - 1) + b_r + e_r(\ell - r),
$$
where
$$
    (b_0,b_1,b_2,b_3) = (0,0,4,6), \qquad
    (e_0,e_1,e_2,e_3) = \left(0,\frac{2}{cm},-\frac{2}{c(m + 1)},0\right).
$$
Indeed one takes $i = 1$ for $r = 1$ and $i = 0$ for $r = 2$.
This sequence is convex on the feasible interval
$[\max(0,\ell - c),\min(3,\ell)]$. The integral part has second
differences $6,0$. The corrections have absolute value less than one,
and their second difference at $r = 2$ is
$$ \frac{2(\ell - 1)}{cm} + \frac{4(\ell - 2)}{c(m + 1)} \geq 0. $$
For $\ell = 2,3,c,c + 1,c + 2$ the unions occur at the respective
endpoints $r = 2,3,0,1,2$. The values of the integral part there
exceed those at the opposite endpoints by
$2,0,6(c - 3),4(c - 3),2(c - 2)$.
For $\ell = 3$ both endpoint corrections vanish. For $c = 3$ and
$\ell = 4$ the correction favors $r = 1$. This proves the claim.

We can therefore make the class symmetric by adding only boundary
divisors disjoint from $S$. After clearing denominators, the section
restricts to one cutting out a positive multiple of $D_{-m - 1,m,1}$
when $c \geq 3$. For $c = 2$ the same holds for the first nonzero
term, since $\delta_B$ meets $W$ transversely and all other additions
miss $S$. In both cases we obtain infinitely many rank-one rays,
a contradiction.
\end{proof}

By finite descent this proves \Cref{thm:positive} for $g = 1$.

\section{Two unordered points in genus two}\label{sec:two}

\begin{proposition}\label{prop:twogenus}
The space $\M_{2,2}/S_2$ is not a Mori dream space.
\end{proposition}

We again use the quadratic forms of \Cref{sec:forms}. Glue the markings $x,y$
and then forget the ordering of $p,q$. Denote the maps by
$$
    \cM_{1,\{p,q,x,y\}} \xrightarrow{\ \xi\ } \cM_{2,2}
    \longrightarrow \M_{2,2}/S_2
$$
and their composition by $h$. Put $T = \delta_{\{p,x\}}$ and
$T' = \delta_{\{q,y\}}$. The simultaneous transposition of $p,q$ and
$x,y$ preserves $h$ and exchanges $T,T'$. Let $L$ be a line bundle
on $\M_{2,2}/S_2$ and $s$ a section of $L$ with $h^*s \neq 0$. Then
$h^*s$ has the same order $t(s)$ along both divisors. Here it matters
that $s$ is a section on the quotient itself.

\subsection{A necessary inequality}

Put $t = t(s)$. Divide $h^*s$ by the canonical section of $t(T + T')$
and restrict the result to $T \cong \cM_{1,\{A,q,y\}}$, where $A$ is
the attaching point. Use $(A,q,y) = (uz + c,0,vz + d)$ as in
\Cref{sec:forms}. Since $-(T + T')|_T = \psi_A - \delta_{\{q,y\}}$,
the resulting nonzero section gives a positive semidefinite form
$$
    Q(s) = \alpha u^2 + 2 \beta uv + \gamma v^2
    = \deg((h^*L)|_T) + t(2u^2 - 2uv).
$$

If $\M_{2,2}/S_2$ were a Mori dream space, there would be a constant $C$
such that $\beta \leq C \gamma$ for every such section.
Indeed $\gamma = 0$ implies $\beta = 0$, so the bound holds on any
finite set of generators that survive pullback. It is preserved under
products. Some monomial in an expression for $s$ has nonzero pullback
and order at most $t$. Passing from that monomial to $s$ only decreases
$\beta$ and leaves $\gamma$ unchanged. As before, we may take powers
to pass to the chosen lattice.

\subsection{A pair of determinants}

On the universal curve $\pi$ over $\cM_{2,2}$ put
$$
    L_b = \omega_\pi(bp - (b + 1)q), \qquad
    \mathcal D_b = (\det R\pi_*L_b)^{-1}.
$$
For each integer $a \geq 2$ we use the two values $b = a$ and $b = -a - 1$.
Since $\chi(L_b) = 0$, the perfect complex $(R\pi_*L_b)[1]$
has rank zero and amplitude $[-1,0]$.
Its determinant line is $\mathcal D_b$, with canonical section
$d_b$ \cite[\stacks{0FJW}{Tag 0FJW}]{SP}.
On a one-parameter family over a discrete valuation ring with acyclic
generic fiber, the order of $d_b$ is the length of $R^1\pi_*L_b$.
Indeed a local two-term presentation is a square matrix invertible
over the fraction field, and we can take elementary divisors.

Adding the $k$th copy of $p$ to $\omega_\pi$ gives the quotient
$\LL_p^{1 - k}$. Applying the recursion in both directions gives
$$
    [\mathcal D_b] = -\lambda + \binom{b}{2} \psi_p
        + \binom{-b - 1}{2} \psi_q.
$$

Let $D = \delta_{1:\{p\}}$, counted once. Each determinant has order
$\binom{a + 1}{2}$ along $D$. To see this for $b = a$, take a transverse
one-parameter family with general special fiber $E_p \cup_o E_q$.
The multidegree of $L_a$ is $(a + 1,-a)$. Twisting $a$ times by $E_p$
gives multidegree $(1,0)$. The restrictions are
$\cO_{E_p}(ap + (1 - a)o)$ and $\cO_{E_q}((a + 1)(o - q))$.
For general data the first has a unique section up to scale,
nonzero at $o$, and the second has no sections. The final bundle
is therefore acyclic. All these twists agree on the generic fiber,
so their direct images vanish by torsion-freeness. At the $i$th twist
the quotient on $E_p$ has Euler characteristic $a + 1 - i$.
The long exact sequence shows that this
is the decrease in the length of $R^1\pi_*$, hence in the determinant
order. Summing gives the assertion. Exchange $p,q$ for the other factor.

Removing $a(a + 1)D$ from the product gives an effective divisor of class
\begin{equation}\label{eq:two-class}
    D_a = -2 \lambda + (a^2 + a + 1)(\psi_p + \psi_q) - a(a + 1)D.
\end{equation}
The divisor itself is invariant under interchanging $p,q$, so a multiple
descends to an effective Cartier divisor on $\M_{2,2}/S_2$ with
section $s_a$. We divide the orders and degrees below by this multiple.

\subsection{The order along the second node}

We claim that
$$
    \ord_T(\xi^*d_a) = \binom{a}{2}, \qquad
    \ord_T(\xi^*d_{-a - 1}) = \binom{a + 1}{2}.
$$
By relative duality for the first factor and the marking exact sequence
for both, the two determinants are the determinants of evaluation on
jets of length $r$ at $p$ for
$$ (N,r) = (\cO((a + 1)q),a), \qquad (\omega_\pi(aq),a + 1), $$
respectively. In fact the two degree-one bundles used for evaluation are
$N(-rp)$, the first being dual to $L_a$ with respect to $\omega_\pi$.

Fix general $E,x,y,q$ and glue $x,y$ to obtain an irreducible nodal
curve. On it $h^1(N) = 0$ and $h^0(N) = r$. In a local coordinate
$z$ at $x$ take $z(p) = \tau$. Blow up the collision before gluing.
This gives a family transverse to $T$. After forgetting $p$, contracting
the rational bridge recovers the fixed nodal curve, and both bundles
$N$ are pullbacks since insertion of the two-pointed bridge preserves
the dualizing bundle. The sections on the bridge are constant in a
trivialization, so a basis on the fixed curve remains a basis by base
change. In the coordinate $z/\tau$ the jet rows acquire factors
$1,\tau, \ldots, \tau^{r - 1}$. For the dualizing sheaf the frame
$dz/z = d(z/\tau)/(z/\tau)$ on the fibers gives no further factor.

After dividing the jet rows by these powers of $\tau$, the limiting
map evaluates the jets at the branch $x$.
A section in the kernel vanishes there to order at least $r$. It also
vanishes at $y$ by equality of values or the opposite-residue condition.
On the normalization the second bundle is $\omega_E(x + y + aq)$.
Comparison of degrees would therefore give
$ax + y \sim (a + 1)q$ or $ax \sim aq$, respectively, impossible for
general data. The orders are therefore $\binom{r}{2}$ as claimed.

Both gluing labels must lie on a rational tail with just one of $p,q$
to produce the separating node of $D$. Thus
$$ \xi^*D = \delta_{\{p,x,y\}} + \delta_{\{q,x,y\}}. $$
Neither component contains $T$. The first restricts to
$\delta_{\{A,y\}}$ and the second misses $T$. Consequently $t(s_a) = a^2$.

\begin{proof}[Proof of \Cref{prop:twogenus}]
On the test curves the Hodge class has degree zero, since gluing adds
a trivial Hodge quotient. The degrees of $\psi_p$ and $\psi_q$ are
$0$ and $u^2 + v^2$, respectively, as the tail carrying $p$ is rigid.
By \Cref{eq:two-class},
\begin{align*}
    Q(s_a) & = (a^2 + a + 1)(u^2 + v^2) - a(a + 1)(u - v)^2 + a^2(2u^2 - 2uv) \\
    & = (2a^2 + 1)u^2 + 2auv + v^2.
\end{align*}

Now $\beta/\gamma = a$ is unbounded, contradicting the necessary
inequality for finite generation.
\end{proof}

By finite descent this also excludes the ordered space $\M_{2,2}$.
This completes the proof of \Cref{thm:positive}.

\partguide{Unordered points on rational curves}
\section{An isoresidual curve with a pole of order four}\label{sec:four}

We turn to \Cref{thm:unordered} for $n \geq 11$. To prove that
$\M_{0,n}/S_n$ is not a Mori dream space, it suffices by
\Cref{cor:formal} to find an effective divisor on $\M_{0,n}$
whose class is symmetric and whose complement has a ring of regular
functions that is not finitely generated.

We begin with a line bundle of degree zero and infinite order on
an isoresidual curve. In \Cref{sec:seven} this curve will occur,
after a field extension, as the normalization of a component of a
special fiber.

A string of labels denotes their union. For a split $I \mid I^c$ of
the markings, write $\Delta_I = \Delta_{I^c}$ for the corresponding
boundary divisor.

On $M_{0,6}$ denote three markings by $f,a,b$ and index the other
three by $V = \{1,2,3\}$.
There is a unique differential up to scale with zeros of orders
$2$ and $3$ at $f$ and $a$, respectively, a pole of order four at
$b$ and simple poles at the three remaining markings. The residues
at the simple poles define a morphism
$$
    \rho\colon M_{0,6} \longrightarrow
    T_0 = \{[\lambda_1:\lambda_2:\lambda_3] \in \PP^2
        \mid \lambda_1 \lambda_2 \lambda_3 \neq 0\}.
$$
Let $K_0 = \C(T_0)$ and let $C_0$ be the smooth complete model
of the generic fiber of $\rho$. By properness the map to $\M_{0,6}$
extends to $C_0$.
Let $A_0$ and $G_0$ be the reduced divisors where this map meets
the open strata of $\Delta_{fa}$ and $\Delta_{fb}$, respectively.

\begin{proposition}\label{prop:four}
The degrees of $A_0$ and $G_0$ are $20$ and $6$.
Their classes are linearly independent in $\Pic(C_0)_\Q$.
In particular $3A_0 - 10G_0$ has degree zero and infinite order.
\end{proposition}

\subsection{The two degrees}

We give the degree calculation for an arbitrary number of simple poles,
as we will use it again in \Cref{sec:moments,sec:seven}.
Let $x_1, \ldots, x_d$ be distinct nonzero coordinates up to common
scaling and put $P(X) = \prod_i (X - x_i)$. For $p \geq 1$ the map
with projective coordinates
$$ \lambda_i = \frac{1}{x_i^p P'(x_i)} $$
has degree $p(p + 1)\cdots(p + d - 2)$. Indeed, by Lagrange
interpolation the fiber over $[\lambda_1:\cdots:\lambda_d]$ is given by
$$
    \sum_i \lambda_i x_i^{p + j} = 0, \qquad 0 \leq j \leq d - 2,
$$
where the $x_i$ are distinct and nonzero. If no nonempty subsum
of the $\lambda_i$ vanishes, every solution in $\PP^{d - 1}$ satisfies
these conditions. Indeed, a zero or a repeated coordinate would
leave at most $d - 1$ distinct nonzero values. Grouping the terms
by these values gives a Vandermonde system forcing each group sum
to vanish. The Jacobian has full rank at every solution, so the
degree follows from B\'ezout.

Returning to $M_{0,6}$, put $f = 0$ and $a = \infty$. With $x_i$
the positions of the simple poles, their residues are proportional to
\begin{equation}\label{eq:rho}
    \frac{x_i^2}{(x_i - b)^4P'(x_i)}.
\end{equation}
At $\Delta_{fb}$, letting $b$ tend to zero gives $p = 2$ and $d = 3$.
At $\Delta_{fa}$, put the node at infinity and $b$ at zero. The differential
on the component carrying the poles is proportional to
$dX/(X^4P(X))$, giving $p = 4$. The ratios are regular along
these open strata and both maps are generically \'etale.
Thus $\rho$ is dominant and the closure of its generic fiber meets
both open strata transversely. We obtain $\deg G_0 = 2 \cdot 3 = 6$ and
$\deg A_0 = 4 \cdot 5 = 20$.

\subsection{Units on the generic fiber}

Let $C_0^\circ$ denote the generic fiber of $\rho$ before completion.

\begin{lemma}\label{lem:units}
Every unit of $C_0^\circ$ is the product of an element of
$K_0^*$ and the restriction of a unit on $M_{0,6}$.
\end{lemma}

\begin{proof}
Put $f = 0$, $a = 1$, $b = \infty$ and write $u_i$ for the
coordinates of the simple poles. With $h(X) = X^2(X - 1)^3$ we may take
$$
    \lambda_i = \frac{h(u_i)}{\prod_{j \neq i} (u_i - u_j)}.
$$
The residue map is smooth. To check this directly, take the
vectors $\dot u_i = u_i(u_i - 1)u_i^j$ for $j = 0, 1$.
Put $s_j = \sum_i u_i^j$. The logarithmic derivatives
$$
    \frac{h'(u_i)}{h(u_i)} \dot u_i -
    \sum_{\ell \neq i} \frac{\dot u_i - \dot u_\ell}{u_i - u_\ell}
$$
are respectively the values at $u_i$ of
$4X - s_1$ and $5X^2 - (1 + s_1)X + s_1 - s_2$.
Together with the constant column these form an invertible matrix.

We call a residue vector nonresonant if no nonempty subsum of the
residues at the three simple poles vanishes. Since the fourth residue
is minus their sum, this is equivalent to the usual nonresonance
condition on all four residues.
For the signature $(2,3,-4,-1^3)$ the generic isoresidual fiber
is connected \cite[Prop.~8.2]{CGPT}. The number of components is
constant off the resonance arrangement \cite[proof of Thm.~1.2 in
\S4.8]{CGPT}. Fixing the scale of the differential identifies these
fibers with the fibers of $\rho$. Thus the nonresonant fibers are
smooth and connected, hence irreducible, and $C_0$ is geometrically
integral.

Let $D$ be a prime divisor on the nonresonant locus. The inverse
image of its smooth locus is itself smooth.
Two distinct components would be disjoint and their images would be
nonempty open subsets of $D$ meeting one another, contrary to the
connectedness of the fibers.

Each resonance line has irreducible inverse image
in $M_{0,6}$. For $\lambda_1 + \lambda_2 = 0$ the equation is
$$
    h(u_1)(u_2 - u_3) - h(u_2)(u_1 - u_3) = 0.
$$
This is a primitive linear polynomial in $u_3$ after inverting
$u_i$, $u_i - 1$ and $u_1 - u_2$ for $i = 1, 2$.
Indeed any common factor of its coefficients divides
$h(u_1)(u_2 - u_1)$, a unit. The same argument applies to the other
two pair sums. For $\sum \lambda_i = 0$ the equation has leading
form the complete homogeneous symmetric cubic $h_3(u_1,u_2,u_3)$
by interpolation. Here $h_j$ denotes the complete homogeneous
symmetric polynomial of degree $j$. The cubic is smooth in
$\PP^2$. Its partial derivatives are $h_2 + u_i h_1 + u_i^2$,
so at a singular point the coordinates would take at most two values.
They cannot all be equal.
For two values $x,y$ occurring $k,l$ times, the equations give
$(k + 1)x + (l + 1)y = 0$ and $xy = h_2$. After rescaling, $x,y$ are
real of opposite signs, whereas
$2h_2 = h_1^2 + kx^2 + ly^2 > 0$. Thus the leading form is irreducible,
as is the equation.

Now a unit on $C_0^\circ$ has only vertical zeros and poles on
$M_{0,6}$. By smoothness each such prime lies over a prime divisor
of $T_0$. By the preceding arguments it is the entire pullback of
that divisor, with multiplicity one. Since $T_0$ is a torus, we can
cancel all these primes with a rational function from the base.
\end{proof}

\subsection{A relation among orders of units}

\begin{proof}[Proof of \Cref{prop:four}]
Suppose a rational function on $C_0$ has divisor
$\alpha A_0 + \beta G_0$. Its restriction to $C_0^\circ$ is a unit.
By \Cref{lem:units}, after multiplying by a scalar in $K_0^*$, we may
assume it comes from a unit on $M_{0,6}$. We show that its orders
away from $A_0$ and $G_0$ force $\alpha = 0$.

Use $f = 0$, $a = \infty$ and $b = 1$. Write $v_A$ for the order
along $\Delta_{fa}$, which induces the order at $A_0$ by transversality.
Consider also the following one-parameter degenerations, with all
unspecified parameters general and independent.
\begin{itemize}
    \item For $v_H$ put $x_i = z c_i$ for all $i$ and let $z \to 0$.
          The limiting ratios in \Cref{eq:rho} are those of
          $c_i^2/P_c'(c_i)$, where $P_c(X) = \prod_i (X - c_i)$.
          After inverting the $c_i$ this is the degree calculation above
          with $p = 1$, so the limiting ratios vary dominantly in $T_0$.
    \item For $v_i$, temporarily put $b = z$ and $x_i = z^2 c$,
          keeping the other two coordinates $x_j,x_k$ fixed.
          The three residues in \Cref{eq:rho} tend to
          $$
        \frac{c^2}{x_jx_k}, \qquad
        \frac{1}{x_j^3(x_j - x_k)}, \qquad
        \frac{1}{x_k^3(x_k - x_j)}.
          $$
          Varying $x_j/x_k$ and $c$ again gives a dominant map to $T_0$.
\end{itemize}
Thus these orders are trivial on $K_0$ and have centers on $C_0$.
The first degeneration has split $f123$ and the second has splits
$fi,fbi$. Their centers are outside $A_0$ and $G_0$.

The units on $M_{0,6}$ are generated modulo constants by the
functions in the following table, where $l \neq m$.
The last row is computed after rescaling by $1/b$ to restore $b = 1$.
$$
    \begin{array}{c|rrr}
                           & x_l & x_l - 1 & x_l - x_{m} \\ \hline
        v_A                & 0   & 1       & 1 \\
        v_H                & 1   & 0       & 1 \\
        \sum_{i \in V} v_i & -1  & -2      & -3
    \end{array}
$$
Consequently $2v_A + v_H + \sum_i v_i = 0$ on every unit.
For our function this gives $2 \alpha = 0$, and then $\beta = 0$ by degree.
\end{proof}

\section{Residues and moment equations}\label{sec:moments}

On $M_{0,m + 2}$ place two markings at $0,\infty$ and denote the
remaining coordinates by $X_1, \ldots, X_m$. Consider the differential
with simple poles at the $X_i$ and orders $\ell - 1,m - \ell - 1$ at
$0,\infty$, respectively.
Its residues are proportional to
$$ \frac{X_i^{\ell - 1}}{\prod_{j \neq i} (X_i - X_j)}. $$
Fixing general residue ratios gives a curve. We compute its boundary
degrees and use them to bound the vanishing order of a Laurent
polynomial where all the poles come together.

We use these curves with $m = 7$ in \Cref{sec:seven} and with $m = 6$
in \Cref{sec:eight}. In \Cref{sec:degreecone} we use their boundary
degrees to test effective divisors, and in \Cref{sec:geometric} we
apply the bound on vanishing orders.

\begin{lemma}\label{lem:moment}
Let $1 \leq \ell \leq m - 1$, $m \geq 3$. Let $J$ be a nonzero homogeneous
Laurent polynomial of degree $M$ in $m$ variables, of order at least
$\rho$ at $\one = (1:\cdots:1)$. Suppose that in each monomial the
sum of any $\ell$ exponents is at least $V$. Then
\begin{equation}\label{eq:moment}
    (m - 1)M \geq (m - \ell)\rho + \frac{m(m - 1)}{\ell} V.
\end{equation}
The closures in $\M_{0,m + 2}$ of the fibers of the above residue map
over general residue ratios form a covering family of curves.
They meet the boundary transversely in its open strata, with
the following nonzero boundary degrees on their normalizations.
$$
    \deg \Delta_{\{0\} \cup I} = (\ell - 1)!(m - \ell - 1)!
        \quad (|I| = \ell), \qquad
    \deg \Delta_{\{0,\infty\}} = (m - 2)! .
$$
Here $I$ consists of ordinary markings and degrees are summed over
the components.
\end{lemma}

\begin{proof}
Take general $[\lambda_1:\cdots:\lambda_m]$ with $\sum_i \lambda_i = 0$,
so no nonempty proper subsum vanishes. In the projective torus use
the equations
$$
    \sum_i \lambda_i X_i^j = 0, \qquad
        1 - \ell \leq j \leq m - \ell - 1, \quad j \neq 0.
$$
If the coordinates take between two and $m - 1$ distinct values, grouping equal
coordinates in the consecutive moments, including the zeroth, gives a Vandermonde
system forcing a proper subsum to vanish.
Thus the coordinates are either pairwise distinct or all equal.
At distinct coordinates the logarithmic Jacobian
$(j \lambda_i X_i^j)_{j,i}$ has full row rank by the same Vandermonde
determinant, after adjoining the row $(\lambda_i)_i$.
Conversely, Lagrange interpolation gives the unique parameter
$$
    [\lambda_i]_i =
        \left[\frac{X_i^{\ell - 1}}{\prod_{h \neq i} (X_i - X_h)}\right]_i.
$$
No nonempty proper subsum vanishes identically, as one sees by
colliding a point in the subsum with a point outside it. The fibers on
the distinct-coordinate locus have dimension one, so the residue map
dominates the hyperplane $\sum_i \lambda_i = 0$. The zero locus of
$J$ has dimension at most $m - 2$, the dimension of the base. Thus it
meets a general fiber in at most finitely many points.

We count the branches of the closures of these curves.
Recall the degree calculation of \Cref{sec:four} with $p = 1$.
For $d$ coefficients $a_i$ with no nonempty vanishing subsum, the system
$$ \sum_{i = 1}^d a_iY_i^j = 0, \qquad 1 \leq j \leq d - 1, $$
has $(d - 1)!$ reduced solutions in $\PP^{d - 1}$, all with distinct nonzero coordinates.
For $d = 1$ this means the unique point of $\PP^0$.

Near $\one$ set $X_m = 1$, $X_i = 1 + \xi_i$. The matrix of binomial
coefficients $\binom{j}{r}$, $1 \leq r \leq m - 2$, for the nonzero exponents
$j$ in our equations is invertible, by interpolation at these exponents
and zero. After row operations the leading equations are
$\sum_{i < m} \lambda_i\xi_i^r = 0$ for $1 \leq r \leq m - 2$.
Blowing up the origin, the preceding reduced solutions give $(m - 2)!$
smooth branches transverse to the exceptional divisor. The tangent
directions of the marked points on each branch are distinct.

On a branch meeting a coordinate hyperplane, normalize the least
order of the $X_i$ to zero. By the same Vandermonde argument, the
leading terms of the negative moments force at least $\ell$
coordinates to have maximal order.
The positive moments force at least $m - \ell$ coordinates of order zero.
Thus exactly the coordinates in some $I$ of size $\ell$ vanish, all
to the same order. Write $X_i = tY_i$ on $I$ and $X_j = Z_j$ off $I$,
setting one $Y_i$ and one $Z_j$ equal to one. After multiplication of
the negative moments by $t^{-j}$ for moment $j$, the equations at
$t = 0$ are the two systems above in the $Y_i^{-1}$ and the $Z_j$.
Their solutions give $c = (\ell - 1)!(m - \ell - 1)!$ smooth branches with
parameter $t$. The residual positions on each component are distinct and
nonzero. Thus the branches meet the open stratum of
$\Delta_{\{0\} \cup I}$ transversely, while the branches at $\one$
meet the open stratum of $\Delta_{\{0,\infty\}}$. This proves the
boundary degree assertions.

On the projective closure of the moment curve a coordinate hyperplane
therefore has degree $\binom{m - 1}{\ell - 1} c = (m - 1)!/(m - \ell)$.
We count the zeros and poles of $J$ on the normalizations. Each branch
at $\one$ contributes at least $\rho$ and each coordinate branch at
least $V$, allowing negative orders. This gives
$$ \frac{(m - 1)!}{m - \ell} M \geq (m - 2)!\rho + \binom{m}{\ell} cV, $$
as required.
\end{proof}

\section{Seven simple poles}\label{sec:seven}

Replace the pole of order four in \Cref{sec:four} by four simple
poles indexed by a set $B$ of four new labels. Put $O = B \sqcup V$,
so the nine markings are $f,a$ and the seven poles indexed by $O$.
Let $U$ be the open subset of $\M_{0,9}$ obtained by deleting every
boundary divisor except
\begin{equation}\label{eq:kept}
    A = \Delta_{fa}, \qquad F = \Delta_{fB}, \qquad
    H_J = \Delta_{fJ}\quad(J \subset O,\ |J| = 3).
\end{equation}

\begin{proposition}\label{prop:open}
For every positive integer $d$, the ring $R(U,dA)$ is not finitely
generated.
\end{proposition}

\subsection{Letting three residues tend to zero}

Put $f = 0$, $a = \infty$ and write $x_i$ for the remaining
coordinates. The differential and its residues are
$$
    \omega = \frac{X^2\,dX}{P(X)}, \qquad
    P(X) = \prod_{i \in O} (X - x_i), \qquad r_i = \frac{x_i^2}{P'(x_i)}.
$$
Choose $b_* \in B$ and take the pole labeled $1$ in $V$.
We record the ratios within the two groups and their relative scale
$$
    \beta_i = r_i/r_{b_*}\quad(i \in B), \qquad
    \gamma_i = r_i/r_1\quad(i \in V), \qquad t = r_1/r_{b_*}.
$$
Let $T$ be the smooth affine variety given by
$$
    \beta_{b_*} = \gamma_1 = 1, \qquad
    \sum_{i \in B} \beta_i + t \sum_{i \in V} \gamma_i = 0,
$$
where all $\beta_i,\gamma_i$ are invertible and $t$ may vanish.
In particular $t = 0$ defines a prime divisor.

These functions define a morphism $\pi\colon U \to T$ with $\divi_U(t) = F$.
Indeed, represent a split by its side $I$ not containing $a$.
Letting the points of $I$ collide gives the orders of the $r_i$, up to a common shift,
$$ \mathbf 1_{i \in I}\bigl(1 + 2\mathbf 1_{f \in I}-|I \cap O|\bigr). $$
On the retained divisors of \Cref{eq:kept} the ratios $\beta_i,\gamma_i$ have order zero.
The function $t$ has order one along $F$ and zero along the other retained divisors.
Since $U$ is normal and $T$ is affine, this proves the assertion.
The same calculation extends $\pi$ to the open set $U^+$ obtained
by retaining $\Delta_B$ as well. On this larger open set,
\begin{equation}\label{eq:divt}
    \divi_{U^+}(t) = F + 3 \Delta_B.
\end{equation}

\begin{lemma}\label{lem:generic}
The map $\pi$ is dominant. Its generic fiber is a smooth, complete,
geometrically integral curve. The degree of $A$ on this curve is $120$.
\end{lemma}

\begin{proof}
The map
$$
    (\beta,\gamma,t) \longmapsto
    [(\beta_i)_{i \in B}:(t \gamma_i)_{i \in V}]
$$
identifies the locus $t \neq 0$ in $T$ with the open subset of the
residue hyperplane where all seven coordinates are nonzero.
Thus $\pi$ is dominant by \Cref{lem:moment} with $m = 7,\ \ell = 3$.
By the same lemma, the closure in $\M_{0,9}$ of the generic fiber
of $\pi|_{M_{0,9}}$ meets the boundary only in the open strata of
$A$ and the $H_J$, and has intersection number $5! = 120$ with $A$.
All these strata lie in $U$. Since the generic fiber of $\pi$ is
integral and its intersection with $M_{0,9}$ is dense, it is complete.
Generic smoothness and \cite[Prop.~8.2]{CGPT} for the signature
$(2,3,-1^7)$ give the remaining assertions.
\end{proof}

\subsection{The special fiber over a discrete valuation ring}

Let $R = \cO_{T,(t)}$ and let $\kappa$ be its residue field.
Resolve the closure of the graph of $\pi\colon U^+ \to T$ in
$\M_{0,9} \times T$ without changing $U^+$, and base change to
$\Spec R$. We obtain a regular integral surface $S$, projective over
the discrete valuation ring $R$.
The generic fiber is unchanged since it was already complete.
The special fiber is connected by \Cref{lem:generic} and Stein
factorization. We use the same letters for the closures of the
divisors under consideration and set $C = \Delta_B$ on $S$.
The only vertical prime meeting $U_R = U \times_T \Spec R$ is $F$.

\begin{lemma}\label{lem:vertical}
The special fiber contains the integral curves $F$ and $C$ with
multiplicities $1$ and $3$, respectively. Both $A$ and $F$ meet
$C$ transversely and are disjoint from one another and from all
remaining components of the special fiber.
Moreover,
$$
    A \cdot C = 40, \qquad F \cdot C = 12, \qquad
    (3A - 10F)|_C\ \text{has infinite order}.
$$
\end{lemma}

\begin{proof}
On the open stratum of $\Delta_B$ the two groups of residue ratios
separate. The tail carrying $B$ is a four-pole curve with a double
zero at the attaching point. Its map to the $\beta$-space has
degree two, by putting the node at infinity and one pole at zero
as in \Cref{sec:four} with $p = 1$. On the other component the attachment
$b$ is a pole of order four. Its $\gamma$-map is precisely $\rho$
of \Cref{sec:four}. These assertions also follow by writing the
four coordinates as $b + \epsilon y_i$ and taking leading terms
in the ratios.
Thus $\Delta_B$ dominates $t = 0$.
Let $\kappa'$ be the extension of $\kappa$ obtained by adjoining the
configuration on the four-pole tail. The parameters on the two
components vary independently, so $[\kappa':\kappa] = 2$ and the
normalization of $C$ is $C_0 \times_{K_0}\kappa'$. Thus degrees on
the normalization are twice as large over $\kappa$ as over $\kappa'$.

The open strata of $A \cap \Delta_B$ and $F \cap \Delta_B$ lie in $U^+$.
On the factor parametrizing the component with $f,a,V$, these
intersections give $A_0$ and $G_0$ of \Cref{prop:four}. Thus they
contribute $2 \cdot 20$ and $2 \cdot 6$ transverse intersections,
respectively. The multiplicities of $F$ and $C$ in the special fiber
follow from \Cref{eq:divt}.
The horizontal divisor $A$ is finite flat of degree $120$ over $R$
by \Cref{lem:generic}. Indeed its closure is proper and quasi-finite,
hence finite, and is torsion-free over $R$. The contribution
$3 \cdot 2 \cdot 20 = 120$ accounts for its entire special fiber.

It remains to determine which vertical components meet $F$.
On the open stratum of $F$ put the node at infinity on the
component carrying $f,B$ and at zero on the component carrying $a,V$.
On the first component the differential has four simple poles and
the double zero $f$.
The node is a regular point of the differential. Sending the zero
to infinity gives the same four-pole problem of degree two.
The $\beta$-ratios thus determine the component with $f,B$ up to
finitely many choices, leaving the attachment free. On the second component
the node is a double pole, and the $\gamma$-ratios give the
finite problem of \Cref{sec:four} with $d = 3$ and $p = 2$.
Consequently $F$ dominates $t = 0$. Both $F$ and $C$ are integral
$\kappa$-curves, being the generic fibers of dominant maps from
integral divisors.

The moving attachment on the first component can meet only $f$
or one of the four poles. Meeting $f$ gives $\Delta_B$.
Meeting $i \in B$ gives $H_{B \setminus \{i\}}$.
All these points lie in $U^+$, where \Cref{eq:divt} lists every
vertical component. More explicitly, after a finite extension the
complete family is obtained by moving the attachment on a fixed
projective line and inserting a three-pointed tail at each collision.
Its image is closed on $S$ by properness. This proves the assertions
about intersections.

The pullback of $(3A - 10F)|_C$ to the normalization is
$3A_0 - 10G_0$ after extension of scalars. This class has infinite
order by \Cref{prop:four} and flat base change for sections of
degree-zero line bundles.
\end{proof}

\subsection{Extending sections across the special fiber}

\begin{proof}[Proof of \Cref{prop:open}]
Write $Y = \divi_S(t) = F + 3C + \sum_i m_i Z_i$ for the special fiber.
We extend $3A$ from $U_R$ to $S$ by taking
$$ L = 3A + 10(Y - F) \sim 3A - 10F. $$
The coefficient $10$ is chosen to make the degree on $C$ zero.
Indeed $F^2 = -3C \cdot F = -36$, and \Cref{lem:vertical} gives
$$
    L \cdot F = 360, \qquad
    L \cdot C = 3 \cdot 40 - 10 \cdot 12 = 0, \qquad
    L \cdot Z_i = 0 .
$$
Thus $L$ is nef on the reduced special fiber. Its restriction to $C$
has infinite order, so no positive multiple is semiample there.
On the generic fiber $L$ has degree $360$. By \Cref{lem:local},
$R(S,dL)$ is not finitely generated over $R$ for any $d > 0$.

We claim that restriction gives an isomorphism
\begin{equation}\label{eq:extend-rings}
    R(S,L) \longrightarrow R(U_R,3A).
\end{equation}
The divisor $Y - F$ is supported outside $U_R$. Given a nonzero
section $s$ of $3mA$ on $U_R$, viewed as a rational function on $S$,
put $D = \divi_S(s) + mL$. Its negative part can only be supported on
$C$ and the $Z_i$, since $U_R$ contains the generic fiber and the
generic point of $F$.

The intersection matrix on these components is negative definite.
In fact, writing $Y = \sum b_i Y_i$ over \emph{all} components, we have
$$
    \Big(\sum a_i Y_i\Big)^2 =
    -\sum_{i < j} b_i b_j (Y_i \cdot Y_j)
        \Big(\frac{a_i}{b_i} - \frac{a_j}{b_j}\Big)^2 .
$$
Since $Y$ is connected, equality forces all ratios to agree. Omitting
$F$ gives the assertion. Write $D = D^+ - D^-$ with no common components.
If $D^- \neq 0$, the degree calculation gives
$$ 0 = D \cdot D^- \geq -(D^-)^2 > 0, $$
a contradiction. Thus $s$ extends, proving \Cref{eq:extend-rings}.

If $R(U,dA)$ were finitely generated, so would be its third Veronese.
Localizing the latter at the generic point of $t = 0$ gives
$R(U_R,3dA)$ by flat base change. This is $R(S,dL)$ by
\Cref{eq:extend-rings}, a contradiction.
\end{proof}

\section{Adding markings}\label{sec:lift}

Replace the markings $f,a$ by blocks $P,Q$ of sizes $p,s$, keeping $f \in P$ and $a \in Q$.
We take $p \geq 1$ and $s \geq 2$, so $n = p + s + 7 \geq 10$.
Let $U_n$ be the open subset of $\M_{0,n}$ obtained by deleting
all boundary divisors except the lifts of \Cref{eq:kept} that keep
both blocks intact. The retained splits have sides
\begin{equation}\label{eq:lifts}
    PQ, \qquad PB, \qquad PJ\quad(J \subset O,\ |J| = 3).
\end{equation}
Forgetting the new markings gives a morphism $r\colon U_n \to U$.
Each retained boundary divisor on $U$ pulls back to its indicated lift with
multiplicity one.

To recover a section ring on $U$ from regular functions on $U_n$
we use the following elementary observation.

\begin{lemma}\label{lem:constant}
Let $B$ be a $\Z^e$-graded domain over $\C$ and let $g \in B$ have
constant term one and all other degrees in
$\Z_{\geq 0}^e \setminus \{0\}$. If $B[g^{-1}]$ is finitely generated,
then so is $B$.
\end{lemma}

\begin{proof}
Write a finite set of generators of $B[g^{-1}]$ as fractions with
denominators powers of $g$. Let $B'$ be generated by the homogeneous
parts of their numerators and of $g$. If $b \in B$ is homogeneous, then $g^N b \in B'$
for $N$ sufficiently large. Its component of degree $\deg b$ is $b$
itself. Thus $B = B'$.
\end{proof}

\begin{proposition}\label{prop:functions}
The ring of regular functions on $U_n$ is not finitely generated.
\end{proposition}

\begin{proof}
Recall that $1 \in V = O \setminus B$.
Set
$$ D = \sum_{\substack{|J| = 3 \\ 1 \in J}} H_J. $$
In the coordinates $f = 0,\ a = \infty$ we have
$$
    \divi_U\left(\frac{x_1^6}{\prod_{i \in O \setminus \{1\}}(x_1 - x_i)}\right)
        = 4D - 6A.
$$
Indeed, when the three points in $J$ approach $f$ and $1 \in J$, the numerator has
order six and two factors in the denominator have order one.
At $A$ all seven poles coalesce, and at $F$ the four poles approaching $f$ do not
include $1$.
Thus the fourth Veronese subring of $R(U,D)$ is isomorphic to $R(U,6A)$.
Since a Veronese subring of a finitely generated graded algebra is
finitely generated, \Cref{prop:open} implies that $R(U,D)$ is not
finitely generated.

\smallskip
\noindent\emph{Coordinates.}
Normalize $x_1 = 1$.
Let $z_i$ be the coordinates of the new markings in $P$ and $w_j$ the reciprocals
of those in $Q$.
Here $i$ runs over $P \setminus \{f\}$ and $j$ over $Q \setminus \{a\}$.
When $p = 1$ there are no $z_i$ and the first degree below is always zero.
Over the coordinate ring of $M_{0,9}$ take Laurent polynomials
in $z_i,w_j$ and invert the differences within each group.
The resulting ring has a bidegree given by total degree in $z$
and in $w$. To obtain the coordinate ring of $M_{0,n}$ it remains
to invert
$$
    g = \prod_{i,\ell} (1 - z_i/x_\ell)
        \prod_{j,\ell} (1 - w_j x_\ell)
        \prod_{i,j} (1 - z_iw_j),
        \qquad \ell \in O.
$$
Its constant term is one and its other bidegrees lie in
$\Z_{\geq 0}^2 \setminus \{(0,0)\}$.

\smallskip
\noindent\emph{Orders along the retained divisors.}
Let $\nu$ denote the order along a retained divisor on $U$ and $\widetilde\nu$ the
order along its lift to $U_n$.
The table gives the orders $e_z,e_w$ of the new coordinates along
the lifts. Here $fI$ denotes either $fB$ or one of the $fJ$ in
\Cref{eq:kept}. Omit the $e_z$ column if $p = 1$.
$$
    \begin{array}{c|cc}
                        & e_z & e_w \\ \hline
        A               & 0   & 0 \\
        fI,\ 1 \notin I & 1   & 0 \\
        fI,\ 1 \in I    & 0   & 1
    \end{array}
$$
At $A$ the seven poles come together at $1$. At $fI$ with $1 \notin I$,
the $x_\ell$ for $\ell \in I$ have order one, and the others have
order zero. If $1 \in I$, the $x_\ell$ on $I$ have order zero and
those off $I$ have order $-1$. These descriptions give the table
by keeping the new labels on the components of $f$ and $a$.
After division by the indicated powers of a smoothing parameter
from $U$, the extra coordinates have algebraically independent
residues over the function field of the base boundary. Indeed they
are freely varying points on the two components, or on the common
component at $A$.

Consequently terms with distinct Laurent monomials cannot cancel
in lowest order. In particular $g$ has order zero and all its
terms are regular along every retained divisor. For a bihomogeneous
fraction of bidegree $(a,b)$ we have
\begin{equation}\label{eq:bideg}
    \widetilde\nu\left(\frac{\sum c_{uv}z^u w^v}{H}\right)
    = \min_{u,v}\nu(c_{uv}) + a e_z + b e_w,
\end{equation}
where the $c_{uv}$ are functions on the base and $H$ is a product
of differences within the groups. After clearing such denominators,
the same minimum rule shows that every bihomogeneous part of a
regular function without $g$ in the denominator is regular on $U_n$.
The table also shows that $e_w$ is the coefficient of $D$ at the
given divisor.

\smallskip
\noindent\emph{Recovering the section ring.}
Let $E$ consist of the regular functions on $U_n$ that can be
written without $g$ in the denominator. We have just seen that $E$
is bigraded. Since $g$ is a unit on $U_n$, we have
$$ \Gamma(U_n, \cO) = E[g^{-1}]. $$
If this algebra were finitely generated, so would be $E$ by
\Cref{lem:constant}, and hence $\bigoplus_{k \geq 0} E_{(0,k)}$
by Gordan's lemma.

Evaluate the new coordinates at fixed nonzero constants, distinct
within each group, and retain $k$ as the section degree. By
\Cref{eq:bideg} the resulting function has order at least $-k e_w$
along each retained divisor on $U$. This gives a homomorphism
$$ \bigoplus_{k \geq 0} E_{(0,k)} \longrightarrow R(U,D). $$
To see that it is surjective, choose any one of the new coordinates $w_*$ in $Q$.
For $h \in H^0(U, \cO_U(kD))$, the function $r^*h\,w_*^k$ is regular on $U_n$ by the table.
It belongs to $E_{(0,k)}$ and evaluates to a nonzero multiple of $h$.
Thus $R(U,D)$ would be finitely generated, a contradiction.
\end{proof}

\section{Boundary divisors of invariant class}\label{sec:graphsnegative}

For $n \geq 11$ we will choose $p,s$ so that $\M_{0,n} \setminus U_n$
is the support of an effective divisor of $S_n$-invariant class.
We give a criterion that also applies to subgroups of $S_n$.
Recall the identity
\begin{equation}\label{eq:pair}
    \psi_i + \psi_j = \sum_{i \mid j} \Delta_I,
\end{equation}
where the sum runs over the splits separating $i$ and $j$ \cite[(2.2)]{FM}.

Give the edges of the complete graph on the labels rational weights
whose sum at each vertex is zero. The sum $w(I)$ of weights internal
to $I$ equals $w(I^c)$. Adding $w(I)$ to the coefficient of each
$\Delta_I$ does not change the rational divisor class. Indeed,
$w(I)$ is minus half the sum of the weights across the split.
Summing \Cref{eq:pair} with the given weights proves the assertion.

For each $G$-orbit $\mathcal B$ of boundary splits choose a rational number
$b_{\mathcal B}$.
Then the divisor with coefficients
$$ b_{\mathcal B} + w(I)\qquad (I \mid I^c \in \mathcal B) $$
has $G$-invariant class.
Suppose that in each orbit meeting \Cref{eq:lifts}, the minimum of
$w(I)$ is attained precisely on the retained splits in that orbit.
On each such orbit take $b_{\mathcal B}$ to be the negative of this
minimum. On every other orbit take $b_{\mathcal B}$ strictly larger
than the negative of the minimum there. The resulting divisor is
effective and the complement of its support is $U_n$.

\subsection{The symmetric group}

For $G = S_n$ the orbit of a split is determined by the sizes of its two sides.
Call a size $j$ distinguished if $j$ or $n - j$ belongs to
$\{p + 3,p + 4,7\}$. These are precisely the sizes in \Cref{eq:lifts}.

\begin{lemma}\label{lem:graph}
For every $n \geq 11$ there are block sizes $p,s \geq 2$ with
$p + s = n - 7$ and rational weights of valency zero such that,
for each distinguished size $j$,
the minimum of $w(I)$ over $|I| = j$ is attained precisely on
the sides of the retained splits.
\end{lemma}

\begin{proof}
We first treat the seven labels in $O$ alike, taking weights
constant within and between the blocks $P,Q,O$. Prescribe the total
weight $u$ inside $P$,
the total $y$ from each ordinary label to $P$, and the weight $v$
of each ordinary pair. The zero valencies determine all other
weights. For a set meeting $P,Q,O$ in $i,h,k$ labels, respectively,
its internal sum is
\begin{equation}\label{eq:threegroups}
    \begin{aligned}
        W(i,h,k) = {} & u \frac{\binom{i}{2}}{\binom{p}{2}}
                        + (u + 7y + 21v) \frac{\binom{h}{2}}{\binom{s}{2}}
                        + v \binom{k}{2} \\
                      & - (2u + 7y) \frac{ih}{ps}
                        + y \frac{ik}{p} - (6v + y) \frac{hk}{s}.
    \end{aligned}
\end{equation}
Set $v = -1$ and choose $p,s,u,y$ from the following table.
The last three columns give the minima at the indicated sizes.
$$
    \begin{array}{cc|rr|rrr}
        p & s        & u     & y   & p + 3 & p + 4 & 7 \\ \hline
        2 & 2        & -87/4 & 3   & -63/4 & -63/4 & -21 \\
        2 & 3        & -36   & 6   & -21   & -18   & -21 \\
        3 & 3        & -27   & 3   & -21   & -21   & -21 \\
        3 & 4,5,6    & -35   & 5   & -23   & -21   & -21 \\
        2 & s \geq 8 & -25/2 & 5/6 & -13   & -91/6 & -21
    \end{array}
$$
The minimizing sets are precisely $O$, $P$ with any three or four
ordinary labels, and their complements, whenever of the given size.
Indeed, edges within a group are negative and those between groups
are nonnegative. With the third count fixed and the sum
of the other two prescribed, $W$ is strictly concave in either
of the latter counts. Hence at most one group is partly
filled at a minimum. For a fixed total it suffices to fill the groups
in the six possible orders and substitute in \Cref{eq:threegroups}.
For instance, if $p = s = 2$ and $|I| = 5$, the possible minimizing
triples are $(2,0,3),(0,2,3),(2,2,1),(0,0,5)$, with respective
values $-63/4,-63/4,-15,-10$. In the last row of the table these
candidate triples are independent of $s$ for each indicated size.
For each triple, $W$ is concave in $1/s$ since $u + 7y + 21v < 0$
and $1/(s(s - 1))$ is convex in $1/s$.
Checking $s = 8$ and the limit at infinity suffices, as the
displayed minima are constant.

Among the sets $PI$ with $I \subset O$ and $|I| = 4$, we wish to
retain only $PB$. Add a small positive rational multiple of the
following weights on individual edges. For each vertex outside $Q$,
give its edges to $Q$ equal weights chosen to cancel its valency.
A constant weight inside $Q$ then cancels the common valency there.
$$
    \begin{array}{rrrrrr}
        PP               & PB   & PV  & BB & BV & VV \\ \hline
        -36/\binom{p}{2} & 18/p & 4/p & -6 & 1  & 8
    \end{array}
$$
The change on $O$ is zero. On $PI$ with $I \subset O$ and $|I| = k$
the increment before scaling is
$$
    -36 + 18k - 6 \binom{k}{2} + 7(k - 3)|I \cap V|.
$$
For $k = 3$ this vanishes, and for $k = 4$ it is $7|I \cap V|$.
Thus all $PJ$ with $|J| = 3$ remain minimizers, and among the sets
$PI$ with $|I| = 4$ only $PB$ does. All strict inequalities persist.
\end{proof}

\begin{proof}[Proof of \Cref{thm:unordered} for $n \geq 11$]
By \Cref{lem:graph}, $U_n$ is the complement of the support of an
effective divisor of $S_n$-invariant class on $\M_{0,n}$. If
$\M_{0,n}/S_n$ were a Mori dream space, \Cref{cor:formal}
would imply finite generation of $\Gamma(U_n, \cO)$, contrary to
\Cref{prop:functions}.
\end{proof}

\subsection{Two subgroups at ten points}\label{sec:tenspecial}

\begin{proposition}\label{prop:young}
Neither $\M_{0,10}/S_9$ nor $\M_{0,10}/(S_3 \times S_7)$ is a
Mori dream space.
\end{proposition}

\begin{proof}
Take $P = \{f\}$ and $Q = \{a,a'\}$.
By \Cref{prop:functions,cor:formal} it suffices to choose
weights whose minima in the relevant orbits occur exactly on the
splits in \Cref{eq:lifts}.

Use the four sets $P,Q,B,V$ of sizes $1,2,4,3$. For $S_9$ the fixed
marking is $f$. For $S_3 \times S_7$ the block of three markings is
$PQ$. The table gives the weights of individual edges.
$$
    \begin{array}{c|rrrrrrrrr}
        \toprule
              & PQ & PB & PV  & QQ  & QB & QV & BB & BV & VV \\
        \midrule
        (1,9) & 27 & -6 & -10 & -81 & 9  & 6  & -3 & -1 & 1 \\
        (3,7) & 6  & 0  & -4  & -18 & 3  & 0  & -2 & 0  & 2 \\
        \bottomrule
    \end{array}
$$
All valencies are zero. To check the minima for a set meeting
$P,Q,B,V$ in $i,j,k,l$ labels, respectively, sum the cross terms
$ijw_{PQ} + \cdots + klw_{BV}$ and the three terms
$\binom{j}{2} w_{QQ} + \binom{k}{2} w_{BB} + \binom{l}{2} w_{VV}$.
For a fixed size, an orbit is determined by $i$ for $S_9$ and by
$i + j$ for $S_3 \times S_7$, up to taking complements. At sizes
$3,4,5$ the minimizing splits in the relevant orbits are $PQ,PJ,PB$,
respectively, and every other value exceeds the minimum by at least two.
Thus the preceding construction gives an effective divisor of invariant class with
complement $U_{10}$ in each case.
\end{proof}

\partguide{Finite generation for pointed rational curves}
\section{Restriction to a two-pointed tail}\label{sec:restricted}

We next prove finite generation for the following quotients of
$\M_{0,n}$. We work on the ordered space, where the zero divisor of
a section need not have the symmetries of its class.

\begin{theorem}\label{thm:smallpositive}
The quotient $\M_{0,n}/G$ is a Mori dream space in the following cases.
$$
    \begin{array}{cll}
        \toprule
                     & G                    & n \\
        \midrule
        \mathrm{I}   & S_n                  & 8, 9, 10 \\
        \mathrm{II}  & S_{n - 1}            & 7, 8, 9 \\
        \mathrm{III} & S_2 \times S_{n - 2} & 7, 8 \\
        \bottomrule
    \end{array}
$$
\end{theorem}

For $n = 8, 9$, the finite morphism
$$ \M_{0,n}/S_{n - 1} \longrightarrow \M_{0,n}/S_n $$
reduces case I to case II. Thus only $\M_{0,10}/S_{10}$ requires a
separate argument in case I. Moon \cite[Cor.~1.2]{Moon} treated
$\M_{0,7}/S_7$. For $3 \leq n \leq 6$ the result follows by descent
from $\M_{0,6}$.

\subsection{Boundary degrees}

Boundary classes span $\Pic(\M_{0,n})_\Q$ \cite{Keel}, so their
orbit sums span its $G$-invariant subspace. By \Cref{cor:formal}
it suffices to prove finite generation of the ring $R$ of all
sections on $\M_{0,n}$ in these degrees. We keep a separate
formal degree for each orbit sum.

In case I let $B_i$ be the sum of the boundary divisors with $i$
markings on one side, counting each split once. We write the degree as
$\sum_{i = 2}^{\lfloor n/2\rfloor} b_i B_i$ and set $b_{n - i} = b_i$.
In case II place the distinguished marking at infinity, and call
the other $r = n - 1$ markings ordinary. Let $B_i$ be the sum of
the boundaries with $i$ ordinary markings on the side away from
infinity. The degree is
$$ \sum_{i = 2}^{r - 1} b_i B_i. $$

In case III place the distinguished pair at $0,\infty$ and call
the other $r = n - 2$ markings ordinary.
Let $B_i$ be the sum over sides consisting of $i$ ordinary markings
and $D_j$ the sum over splits separating $0,\infty$ with $j$ ordinary
markings on one side. Count each split once and set $D_j = D_{r - j}$.
Write $A = B_r = \Delta_{\{0,\infty\}}$. We use degrees
\begin{equation}\label{eq:pairdegree}
    kA + \sum_{i = 2}^{r - 1} b_i B_i
        + \sum_{j = 1}^{\lfloor r/2\rfloor} a_j D_j,
        \qquad a_{r - j} = a_j.
\end{equation}
For ordinary coordinates $x_i$, the divisor of
$$ \prod_{i < j} \frac{(x_i - x_j)^2}{x_i x_j} $$
gives the relation
\begin{equation}\label{eq:pairrelation}
    2 \sum_{i = 2}^r \binom{i}{2} B_i =
    \sum_{j = 1}^{\lfloor r/2\rfloor} j(r - j) D_j.
\end{equation}
Indeed each internal difference has order one on an ordinary
collision, and each crossing pair contributes a simple pole when
the $j$ coordinates on the zero side tend to zero.
Since the coefficient of $A$ on the left is $r(r - 1)$, multiplication
by a homogeneous unit of $R$ shifts $k$ by $r(r - 1)$.

\subsection{The restriction algebra}

Fix a pair $P$ of labels in case I, an ordinary pair in case II and
the distinguished pair in case III. Put
$$ W = \Delta_P \cong \M_{0,n - 1}, \qquad d = \dim W = n - 4. $$
Write $\bb$ for the formal degrees and $p$ for their number.
In case III set $k = 0$ and include the $a_j$ among these degrees.

Let $R_\partial$ be the subalgebra of $R$ spanned by the
\emph{boundary monomials}, the homogeneous sections whose zero divisors
are supported on the boundary. Such a section is determined up to a
scalar by its degree and its boundary multiplicities. The formal degrees
and nonnegative multiplicities giving the same divisor class form a
finitely generated monoid by Gordan's lemma. Hence $R_\partial$ is
finitely generated.

In cases I and II we apply \Cref{lem:restriction} to the reduced
divisor $B_2$ with subalgebra $R_\partial$. By symmetry it suffices to
prove integrality on the one component $W$.

In case III apply the same lemma to $A = W$. It suffices to prove
integrality over the image of $R_\partial$ in degrees with $k = 0$.
Indeed, the unit from \Cref{eq:pairrelation} and its inverse belong
to $R_\partial$. For any homogeneous section $s$, multiply $s^{r(r - 1)}$
by a suitable power of the unit to make $k = 0$. If this new section
restricts to an integral element, so does $s$.

\subsection{Necessary inequalities on the degrees}\label{sec:degreecone}

In cases I and II divide a section by as many canonical sections
of the $B_i$ as possible. If the section was nonzero on $W$, its
quotient is still nonzero there. For each $i$ the quotient is
nonzero on some component of $B_i$.

We describe a cone $\mathcal D$ containing the resulting degrees.
In case I impose $b_i \geq 0$ and
\begin{equation}\label{eq:movable}
    \frac{b_{i - 1}}{\binom{i - 1}{2}} \geq \frac{b_i}{\binom{i}{2}}
        \qquad (3 \leq i \leq n - 2).
\end{equation}
Here $b_{n - i} = b_i$. In case II impose $b_i \geq 0$ and
\begin{align}
    s b_{s - 1} & \geq (s - 2)b_s
    &  & (3 \leq s \leq r - 1),\label{eq:decrease} \\
    b_{s + h} & \geq \frac{m - h}{m} b_s -
        \frac{h(m - h)}{m(m - 1)} b_m
    &  & (m = r - s, \quad 2 \leq s \leq r - 2, \quad 1 \leq h < m).
    \label{eq:averaged}
\end{align}

For \Cref{eq:movable,eq:decrease}, move the attaching point on the
component carrying $i$ markings in case I or $s$ ordinary markings
in case II. These curves cover the boundary divisor under consideration.
For instance, in case II the moving point meets each of the $s$
markings once and its cotangent line has degree $s - 2$. This gives
\Cref{eq:decrease}. The same argument proves
\Cref{eq:movable} in case I \cite[Lem.~4.8]{KM96}.

Next move one marking while fixing all the others, taking the
distinguished marking in case II. In either case the resulting
covering curves have degree $(n - 1)b_{n - 2}$, so $b_{n - 2} \geq 0$.
Now \Cref{eq:movable,eq:decrease} give $b_i \geq 0$ for every $i$
by descending induction. Restoring the factors removed above only
increases these coefficients. This argument for nonnegativity also applies with
one distinguished point and any $r \geq 4$.

For \Cref{eq:averaged}, restrict to a component of $B_s$ on which
the section is nonzero. Fix a general tail carrying $s$ markings
and put the node at zero on the other component. On the latter,
apply \Cref{lem:moment} with $m = r - s$ and $\ell = h$ if $m \geq 3$.
For $m = 2$ take $\M_{0,4}$ itself. After dividing by $(m - 2)!$,
the degrees are one on
the boundary where all $m$ remaining ordinary points come together,
$m(m - 1)/(h(m - h))$ in total on the splits through zero and $h$ of
these points, and $(m - 1)/h$ on $\psi_0$ by \Cref{eq:pair}.
The normal contribution at the node is $-b_s \psi_0$. Nonnegativity
of the resulting degree gives \Cref{eq:averaged}.

In case III we remove no factors and take $\mathcal D$ to be the
nonnegative orthant. Indeed, suppose that $k = 0$ and the restriction
to $A$ is nonzero. The $D_j$ miss $A$, and the $B_i$ for $i < r$
restrict to the boundary sums for the $r$ ordinary markings with
the node distinguished. Hence $b_i \geq 0$ by the preceding argument.
On $\M_{0,n}$ apply \Cref{lem:moment} with $m = r$ and $\ell = j$.
Among the boundary sums in \Cref{eq:pairdegree}, only $A$ and $D_j$
meet the covering curves. Since $k = 0$, the degree of the divisor
on these curves is a positive multiple of $a_j$, proving $a_j \geq 0$.

\subsection{Products of differences}\label{sec:graphconditions}

We now specify one finitely generated algebra of sections on $W$
for each case. Give rational weights $w_{ij}$ to the edges on all
labels in case I and on ordinary labels in cases II and III. Put
$$
    w(I) = \sum_{\{i,j\} \subseteq I} w_{ij},
        \qquad d_I = b_{|I|} + w(I).
$$
In case I use all stable splits for $I$, with either side allowed.
In cases II and III use ordinary subsets of sizes $2, \ldots, r - 1$.
In all cases we require $\bb \in \mathcal D$ and $d_I \geq 0$ for
every $I$ as above. We also impose $d_P = 0$ in cases I and II.
The valency at each vertex must vanish in case I, and the total
weight must vanish in cases II and III.
In case III we also require that for each nonempty proper subset $J$
of the ordinary labels
\begin{equation}\label{eq:widthgraph}
    2a_{|J|} + w(J) + w(J^c) \geq 0.
\end{equation}
Here $J^c$ denotes the complement among the ordinary labels.

Call a solution a graph. After clearing denominators its section
is obtained from the boundary representative by multiplying by a
product of brackets in case I, of differences in case II, and in
case III by
$$ \prod_{i < j} \left(\frac{(x_i - x_j)^2}{x_i x_j} \right)^{w_{ij}/2}. $$
In the last case the order at $A$ is zero and the coefficients on
the separating splits are half the left side of \Cref{eq:widthgraph}.
These facts follow by scaling the coordinates in $J$ to zero. In
all three cases the section restricts nontrivially to $W$ and has
order $d_I$ along the corresponding boundary of $W$ whenever
$\Delta_I$ meets $W$ transversely.

Let $S$ be the algebra spanned by the restrictions of these products,
with integral degrees and integral exponents. It is finitely generated
by Gordan's lemma. Keeping the degrees as formal variables gives
$$
    S \subset K = \C(W)(t_1, \ldots, t_p), \qquad
    [K:\Frac S] < \infty.
$$
To see that the field extension is finite, take
$b_i = \binom{i}{2} \binom{n - i}{2}$ in cases I and II.
In case I give the edge $P$ weight $-b_2$, each edge disjoint from $P$ weight $-1$
and each remaining edge weight $(n - 3)/2$.
In case II put $-b_2$ on $P$ and $b_2/(\binom{r}{2} - 1)$ elsewhere.
In case III take all degree coordinates positive and all weights zero.
These choices satisfy all inequalities strictly except for the prescribed equalities.
For instance, in \Cref{eq:averaged} the difference between the two sides is
$$ \frac{h(m - h)}{4} \bigl((2s + h - 1)(m - h + 1) + 2s\bigr) > 0. $$
Thus the degrees span $p$ dimensions. Small weight perturbations at fixed degree give
powers of the cross ratios on $W$ as ratios of products. In cases I
and II use at most one representative of $P$ in each cross ratio.
In case III the attaching point is at infinity on the ordinary
component. Writing $x_i = 1 + \epsilon y_i$ gives the differences
$y_i - y_j$ in the leading terms, so we obtain the squares of the
corresponding ratios. Since cross ratios generate $\C(W)$ and the
degrees span $p$ dimensions, $\Frac S$ has transcendence degree
$p + d$, as required.

It remains to prove that the restriction to $W$ of every section
of degree in $\mathcal D$ is integral over $S$. In cases I and II
we can then restore the removed boundary factors, since these lie
in the algebra of boundary monomials. In case III the
products defining $S$ already belong to the restriction of $R_\partial$.
This will give precisely the integrality needed for \Cref{lem:restriction}.

\section{A rank test for divisorial valuations}\label{sec:height}

To prove that a restricted section is integral over $S$, we test
its regularity at each height-one prime of the integral closure
of $S$ in $K$. The corresponding valuation has residue field of
transcendence degree $p + d - 1$. We use this dimension to reduce
the test to finitely many inequalities on boundary orders.

\subsection{Active products}

Let $v$ be such a valuation. Since $W$ is proper, the restriction of
$v$ to $\C(W)$ has a center on $W$, namely the generic point if the
restriction is trivial. Let $T_0$ be the collection of boundary
divisors through this center. Put $\ell = |T_0|$ and let $Z$ be
their intersection, with $Z = W$ for the empty collection. This
is a product of spaces $\M_{0,j}$ of total dimension $d - \ell$.
For each $I \in T_0$ let $\lambda_I > 0$ be the value of a local
equation. Use local frames for the $p$ degree line bundles at the
center. Let $\cc$ be the vector of values of these frames with the
formal variables included. A graph product has value
\begin{equation}\label{eq:valuerow}
    \cc \cdot \bb + \sum_{I \in T_0} \lambda_I d_I.
\end{equation}
Indeed its divisor has only boundary components. Call the products
of value zero \emph{active}. If $T_0$ is empty and $\cc = 0$, every
regular section already has nonnegative value.

A trivalent tree on the labels of $W$ specifies $d$ mutually
compatible splits, namely the internal edges. We also use the tree
to denote this set of splits.

\begin{lemma}\label{lem:active}
Unless the row in \Cref{eq:valuerow} is zero, there is a trivalent
tree $T$ refining $T_0$ for which
$$
    \rank_\Q \big\{(\bb,(d_I)_{I \in T}) \mid
        \text{active product}\big\} = p + d - 1.
$$
\end{lemma}

\begin{proof}
The image of the prime divisor of $v$ under the finite map to
$\Spec S$ has dimension $p + d - 1$. Its function field is generated
by the residues of the graph products. Those of positive value have
zero residue, so the residues of the active products alone generate
a field of transcendence degree $p + d - 1$.

On the multiplicative group generated by the active products,
consider the map recording only the degrees and the orders along
the divisors in $T_0$. By \Cref{eq:valuerow} its rank is at most
$p + \ell - 1$. Its kernel consists of degree-zero ratios that are
units at the center. Their residues lie in the function field of
the closure of the center, whose transcendence degree is at most
$\dim Z = d - \ell$. Adjoining the residues of lifts of a basis of
the image increases the transcendence degree by at most the rank.
Since $(p + \ell - 1) + (d - \ell) = p + d - 1$, both bounds are
equalities. In particular the center is the generic point of $Z$.

Choose $d - \ell$ ratios in the kernel whose restrictions to $Z$ are
algebraically independent. The wedge of their logarithmic
differentials is a nonzero top form on $Z$, with logarithmic poles
only along the boundary. If $\dim Z > 0$, some boundary residue is
nonzero. Otherwise the form would be regular, whereas $Z$ is smooth,
projective and rational. This residue is itself a nonzero logarithmic
top form on the boundary component. Since the boundary has simple
normal crossings and each closed stratum is again a product of
spaces $\M_{0,j}$, we can repeat the argument until we reach a
zero-dimensional stratum. This determines a refinement $T$ of $T_0$.

The iterated residue is, up to sign, the determinant of the orders
of the ratios at the new splits. To see this, write each ratio as
a monomial times a unit in the boundary parameters. Its orders on
$T_0$ vanish, so setting those parameters to zero does not change
the other exponents. The additional columns thus contribute
$d - \ell$ to the rank. This also covers the case $\dim Z = 0$.
\end{proof}

\subsection{Which inequalities to test}

For each trivalent tree set
\begin{equation}\label{eq:projected}
    \MC_T = \big\{(\bb,\uu) \mid
    \text{some graph of degree $\bb$ has }d_I \leq u_I
    \text{ for all } I \in T\big\},
\end{equation}
allowing real weights and degrees. This rational polyhedral cone is
full dimensional by the strict examples in \Cref{sec:graphconditions}.
The coefficients of $\uu$ in any supporting inequality are nonnegative.
Call a facet \emph{mixed} if both its degree and its order parts are
nonzero.

The projection of $\MC_T$ onto degrees is $\mathcal D$ in all three cases.
In case III take zero weights. In cases I and II let $M$ be the
set of remaining vertices after removing $P$ from the graph,
and write $m = |M|$. Use the weights
$$
    -b_2, \qquad -\frac{b_m}{\binom{m}{2}}, \qquad
    \frac{b_2 + b_m}{2m}
$$
inside $P$, inside $M$ and across, respectively. The total weight
is zero, and in case I each valency is zero since $b_m = b_2$.
For fixed $|I|$ the coefficient $d_I$ is concave in $|I \cap P|$.
At the endpoints, if $I$ is contained in either block, nonnegativity
follows from \Cref{eq:movable,eq:decrease}. This suffices in case I
by taking complements. In case II the other endpoints contain one
block and $h$ elements of the other. Then $d_I \geq 0$ is exactly
\Cref{eq:averaged}, with $s$ the size of the full block.

For the tree $T$ in \Cref{lem:active}, extend $\lambda$ by zero
on $T \setminus T_0$. The row $(\cc,\lambda)$ is nonnegative on
$\MC_T$ and vanishes on the vectors of the active products. These
vectors span a hyperplane, so the row defines a facet of $\MC_T$.
We obtain the following criterion.

\begin{proposition}\label{prop:ranktest}
To prove integrality of the restricted sections of degrees in
$\mathcal D$, it suffices to check the mixed facets
$$ h(\bb,\uu) = \cc \cdot \bb + \lambda \cdot \uu \geq 0 $$
for which the vectors $(\bb,(d_I)_{I \in T})$ of graphs giving
equality span a hyperplane. For each such facet and every section $s$
of degree $\bb \in \mathcal D$ we must verify
\begin{equation}\label{eq:test}
    \cc \cdot \bb + \ord_\lambda(s|_W) \geq 0.
\end{equation}
Here $\ord_\lambda$ is the minimum weight of a monomial in a local
expansion at the generic point of the intersection of the divisors
with $\lambda_I > 0$, using a local frame.
\end{proposition}

\begin{proof}
Fix a height-one valuation as above. If the row in \Cref{eq:valuerow}
is zero, there is nothing to check. Otherwise take the tree $T$ of
\Cref{lem:active} and extend the row by zeros at the new splits.
It is nonnegative on $\MC_T$ and vanishes on all active vectors.
Since these span a hyperplane, the row defines a facet. Pure degree
inequalities hold by the projection just proved and pure order
inequalities by regularity.

For a mixed facet, a local section of weighted order at least $a$
belongs to the ideal generated by parameter monomials of weight at
least $a$. Indeed this holds in the completion and hence in the local
ring. Every valuation with the given parameter values is at least
$a$ on this ideal. Thus \Cref{eq:test} rules out poles at all
height-one primes, which suffices by normality.
\end{proof}

The distinction between $d_I$ and $u_I$ is essential here. The
normalization gives valuations whose residue fields are generated
up to algebraic extension by residues of actual products. Hence it
is the vectors of their orders $d_I$ that must span the hyperplane.
Arbitrary increases to $u_I$ would make every facet pass the test.

\section{Computing the inequalities}\label{sec:projection}

We apply \Cref{prop:ranktest} to the six cases of \Cref{thm:smallpositive}
that remain after finite descent. The projected cones $\MC_T$ have
dimension at most eleven. Of their $39\,793$ mixed facets, only $59$
pass the rank test. We give the resulting inequalities up to relabeling
and then describe how to reproduce the calculation.

\subsection{The resulting inequalities}\label{sec:output}

We count trees up to the symmetries preserving $P$. The last three
columns give the totals over these trees. We count only rays with
$b_2 > 0$. The last column counts mixed facets passing the rank test
before identifying tests that coincide on different trees.
\begin{center}
    \begin{tabular}{@{}ccrrrrrr@{}}
        \toprule
        Case & $n$ & $p$ & $d$ & Trees & Rays  & Mixed facets & Retained \\
        \midrule
        I    & 10  & 4   & 6   & 23    & 6439  & 9947         & 6 \\
        II   & 7   & 4   & 3   & 9     & 107   & 53           & 1 \\
        II   & 8   & 5   & 4   & 20    & 2495  & 1325         & 4 \\
        II   & 9   & 6   & 5   & 46    & 74520 & 27592        & 11 \\
        III  & 7   & 5   & 3   & 3     & 28    & 79           & 9 \\
        III  & 8   & 7   & 4   & 6     & 185   & 797          & 28 \\
        \bottomrule
    \end{tabular}
\end{center}

In cases I and II every retained inequality has the form
\begin{equation}\label{eq:central}
    u_C + u_D + b_2 + 2b_{k + 1} - b_k - b_{k + 2} \geq 0.
\end{equation}
Here $C$ is disjoint from $P$ and $|C| = k$. In case I take $D$ to
be the complement of $C \cup P$, with $k = 3, 4$. In case II take
$C$ ordinary and $D = C \cup P$, with $3 \leq k \leq r - 3$. In
either case the two splits are those separating the two ends from
the middle of a three-component curve, with the labels of $P$ on
the middle component. For a graph with $P = \{i,j\}$, the left side
evaluated at $u_C = d_C$ and $u_D = d_D$ equals
$d_{C \cup \{i\}} + d_{C \cup \{j\}}$, since $d_P = 0$.

In case III put $P_s = b_s - u_I$ for a cluster $I$ of size $s$.
Within each inequality different terms refer to different clusters,
with primes distinguishing clusters of the same size.
For $r = 5$ ordinary markings, hence $n = 7$, the inequalities are
\begin{equation}\label{eq:fivechecks}
    P_2 \leq 3a_2, \qquad P_4 \leq \min(8a_2,2a_1), \qquad
    P_2 + P_3 \leq 2a_2.
\end{equation}
For $r = 6$, hence $n = 8$, they are
\begin{equation}\label{eq:sixchecks}
    \begin{aligned}
        P_3 & \leq 3a_2, & P_4 & \leq 3a_2 + 6a_3, & P_5 & \leq \min(5a_2,2a_1), \\
        P_2 + P_2' & \leq a_2 + 2a_3, & P_2 + P_4 & \leq 2a_2, & P_3 + P_3' & \leq 2a_3, \\
        3P_2 + P_4 & \leq 8a_3, & 2P_2 + P_5 & \leq 6a_2 + 2a_3, &
        2P_3 + P_5 & \leq 8a_2 + 6a_3.
    \end{aligned}
\end{equation}
The clusters are disjoint except in the last two inequalities
involving $P_5$, where the smaller cluster is contained in the larger.

\subsection{Reproducing the calculation}

We describe the matrices, the projection and the rank test.
The lists can also be checked directly by linear identities and
lifts of rays, independently of the projection algorithm.

\smallskip
\noindent\emph{Trees.}
Root at the attaching point in cases I and III, and at infinity
in case II. Generate unordered binary trees on $n - 2$ leaves. The
leaves are indistinguishable except in case II, where one leaf
represents $P$. Start with the one-leaf trees. To form a larger
tree join all pairs of smaller trees with the required total number
of leaves and distinguished leaves, identifying pairs differing by
interchange. Use each internal cluster except the root as a subset
$I$, replacing the distinguished leaf by its two labels. This gives
the $d$ subsets of $T$. Any labeling of the ordinary leaves suffices.

\smallskip
\noindent\emph{Matrices.}
Use a column $x$ consisting of $\bb$ followed by the edge weights.
Write the conditions of \Cref{sec:graphconditions} as
$E x = 0$, $H x \geq 0$, with one row for each equality and
inequality. For $\mathcal D$ use \Cref{eq:movable} in case I,
\Cref{eq:decrease,eq:averaged} in case II and the nonnegative
orthant in case III. Include $b_i \geq 0$ in cases I and II.
Redundant rows do not matter. Write $Z x = (\bb,d_T)$, so the
last $d$ rows of $Z$ have a one in the appropriate $b_i$ column
and a one on each internal edge of the corresponding cluster.
For example, the valency rows in case I have a one on each edge
incident to the specified vertex and zeros elsewhere.

\smallskip
\noindent\emph{Facets.}
For $h = (\cc,\lambda)$ compute the cone
\begin{equation}\label{eq:dualtree}
    \lambda \geq 0, \qquad h Z = \alpha H + \beta E, \qquad
    \alpha \geq 0
\end{equation}
in the $h$ coordinates, with $\beta$ unrestricted. This is the dual
of $\MC_T$ in \Cref{eq:projected}. Its extreme rays give
the facets of $\MC_T$.

One can find the mixed facets without enumerating rays in the space
of edge weights. Start with $\bb \in \mathcal D$, $\uu \geq 0$. For each
ray $v$ of this cone, ask whether it lifts to a graph with $d_T \leq \uu$.
If it does not, minimize $hv$ subject to \Cref{eq:dualtree} and
$hv_0 = 1$, where $v_0$ is an interior point of $\MC_T$. For $v_0$
increase all the tree orders in the strict example of
\Cref{sec:graphconditions}. The minimum is negative by separation.
The normalized slice in the $h$ coordinates is compact. Successively
minimizing the coordinates on the minimizing face selects a vertex.
Its primitive integral row gives a mixed facet since the current
cone already satisfies all pure inequalities. Intersect with this
half-space and repeat. Each failed lift gives a new facet, so the
process terminates. When all rays lift, the two cones coincide.

\smallskip
\noindent\emph{Rank.}
For each mixed facet $h$, form $B$ from $E$ and the rows of $H$
forced to vanish on $h Z x = 0$ in the graph cone. Retain $h$ if
and only if
\begin{equation}\label{eq:projectrank}
    \rank\begin{pmatrix} B \\ Z \end{pmatrix} - \rank B = p + d - 1.
\end{equation}
Indeed $\ker B$ is the span of the graph face. To find the forced
rows, for each $H_i$ test feasibility of
$$ E x = 0, \qquad H x \geq 0, \qquad h Z x = 0, \qquad H_i x \geq 1. $$
The row $H_i$ is forced if and only if this system is infeasible.
In practice, the rows with $\alpha_i > 0$ in any representation
\Cref{eq:dualtree} are already forced. One may discard the facet
as soon as this subset gives rank less than $p + d - 1$. Conversely,
a single point on the face suffices to certify retention if the
rows vanishing there, together with $E$, give the required rank.
The point is in the relative interior of the face they define.

\smallskip
\noindent\emph{Checks in both directions.}
We verified the inequalities by nonnegative combinations as in
\Cref{eq:dualtree}. For the reverse inclusion we lifted the rays
of the proposed cone to graphs. To do so, start with the
nonnegative orthant in $(\bb,\uu)$ and intersect successively with
the half-spaces defining $\mathcal D$ and those of all the mixed
facets, before applying the rank test. At each step keep the rays on the allowed side.
For every pair $v_+,v_-$ of opposite strict signs on the new row $h$
that span a two-dimensional face, add the primitive ray of
$$ h(v_+)v_- - h(v_-)v_+ . $$
The face condition says that no third ray lies on all the current
rows vanishing at both rays. A proposed row defines a facet of the
resulting cone if and only if the rays on it have rank $p + d - 1$.
For each final ray solve $E x = 0$, $H x \geq 0$ with the prescribed degree and
$d_T \leq \uu$. If $b_2 = 0$, the zero weights suffice. For the other
rays one checks a rational lift after clearing a common denominator.
These steps and \Cref{eq:projectrank} use only integer arithmetic
to verify the table. The supporting identities, lifts, rank data
and verification routines are available from the authors on request.

\section{The geometric inequalities}\label{sec:geometric}

We prove the estimates in \Cref{sec:output} on $\M_{0,n}$ and then
restrict to $W = \Delta_P$. We first explain why the bounds on
vanishing orders are preserved under this restriction.

\subsection{Normal orders}

For a given test, let $Z \subseteq \M_{0,n}$ be the intersection of
the boundary divisors $\Delta_i$ corresponding to the splits of
positive weight on $W$. Each $\Delta_i$ meets $W$ transversely.
Write $z_i$ for their local equations. For a regular section,
a weighted order bound $a$ at the generic point of $Z$ means
membership, in a local frame, in
$$ (z^u \mid \lambda \cdot u \geq a). $$
It holds along the whole stratum. Indeed the quotient by this ideal
has a filtration by total degree with graded pieces direct sums of
the line bundles $\cO_Z(-\sum u_i \Delta_i)$ for the excluded
monomials. A section zero at the generic point is zero in each
successive piece. The equation of $W$ is a further transverse
parameter, so the same bound holds on restriction to $W$.

For equal positive weights we use the first nonzero homogeneous term
of the section in the normal directions. Each nonzero coefficient of
multi-index $u$ gives a section of
$$ \left.\left(L - \sum u_i \Delta_i\right)\right|_Z $$
if the original section is one of $L$. On either component of the
curve at a node the normal bundle contributes the negative of the
cotangent class at the node \cite[p.~17, before Prop.~2.16]{SvZ}.

\subsection{A four-pointed component}

In cases I and II take the two tails of \Cref{eq:central}, leaving
the labels in $P$ separate on the central component. In case II the
second tail contains infinity, and is the complement of $C \cup P$.
Fix two general tails and vary the four-pointed central component.
Of the three boundary points of $\M_{0,4}$, one brings the two
markings of $P$ together and two join one of them to $C$. The
restriction of $L$ therefore has degree
$$ b_2 + 2b_{k + 1} - b_k - b_{k + 2}. $$
The last two terms come from the nodes. Each order of vanishing
in either normal direction increases this degree by one for the
leading coefficient. Its degree must be nonnegative. This proves
\Cref{eq:central} and finishes cases I and II.

\subsection{The meaning of a joint pole order}

We now treat case III, with $r = 5$ or $6$ ordinary markings.
Represent a nonzero section by a rational function $f$ using
\Cref{eq:pairdegree} with $k = 0$.
In \Cref{eq:fivechecks,eq:sixchecks} the expression
$\sum \lambda_i P_{s_i}$ denotes the negative of the weighted
order of $f$ at the specified stratum. Indeed a local representative
of the section is $f \prod z_i^{b_{s_i}}$ up to a unit there.
The minimum must be taken over the whole expansion with the given
weights, since the separate orders may come from different terms.

\subsection{Clusters of equal weight}

Partition the ordinary markings into $m$ blocks of sizes
$s_1, \ldots, s_m$ including singletons, with $m \geq 2$. Take the
clusters of size at least two with weight one and set $P_1 = 0$.
For $1 \leq h < m$ we have
\begin{equation}\label{eq:jointmoment}
    \sum_i P_{s_i} \leq
    \binom{m - 2}{h - 1}^{-1} \sum_{|J| = h} a_{\sum_{i \in J} s_i}.
\end{equation}
Indeed, the central component carries the $m$ blocks and the two
special markings. For $m \geq 3$ apply \Cref{lem:moment} with
$\ell = h$ on $\M_{0,m + 2}$.
The degree of each ordinary cotangent line is $(m - 2)!$, by
\Cref{eq:pair} and the symmetry of the boundary degrees. The boundary
putting the two special points together has coefficient zero.
Each split separating them and having $h$ blocks on the zero side
has degree $(h - 1)!(m - h - 1)!$. Apply the leading coefficient argument
to get \Cref{eq:jointmoment}. For $m = 2$ the same calculation
takes place on $\M_{0,4}$.

With two complementary blocks we obtain $P_{r - 1} \leq 2a_1$ and
the inequalities for complementary pairs of clusters of equal weight.
With one block of size $r - 3$ and three singletons, taking $h = 2$
gives $P_{r - 3} \leq 3a_2$. For $r = 6$ and block sizes $2,2,1,1$,
the same choice gives $P_2 + P_2' \leq a_2 + 2a_3$.

\subsection{Widths of Laurent polynomials}

Write $N = b_2$, $C_i = \binom{i}{2}$ and $D = C_r N$. Put
$$ F = f \prod_{i < j} (x_i - x_j)^N. $$
This is a homogeneous Laurent polynomial of degree $D$. The
multiplication clears all poles in the torus, since on each pair
diagonal the pole order of $f$ is at most $N$. At the full diagonal
$F$ has order at least $D$ because the coefficient of $A$ is zero.
For the exponents $e_i$ of any monomial let
$z_i = e_i - (r - 1)N/2$. The two separating orders for $J$ give
\begin{equation}\label{eq:centered}
    \left|\sum_{i \in J} z_i\right|
    \leq j(r - j)N/2 + a_j, \qquad |J| = j.
\end{equation}
Indeed, on scaling the variables in $J$ to zero their total exponent
is at least $C_j N - a_j$. Apply this also to the complement.
In the following computations the width in a direction means the
largest minus the smallest scalar product of an exponent vector
with that direction. A nonzero one-variable Laurent polynomial
vanishes at one to order at most its width.

\begin{lemma}\label{lem:complement}
Let two complementary blocks have sizes $s \geq 1$ and $m \geq 3$.
For $(m + 1)/2 \leq j < m$ we have
\begin{equation}\label{eq:complement}
    P_s + \frac{2j - m - 1}{m - 1} P_m \leq \frac{2m}{j} a_j.
\end{equation}
\end{lemma}

\begin{proof}
In each block write the variables as the first coordinate times
$1 + \epsilon_i$, with $\epsilon_i = 0$ for the first. Choose any
nonzero Taylor coefficient of total order $l$ in the first block,
taking $l = 0$ for a singleton. Let $g$ be its order of vanishing
along the diagonal of the second block. Decompose this coefficient
by total degree $e$ in the second block. Each homogeneous piece
contributing at order $g$ has order $g$, since scaling that block
preserves its diagonal. By \Cref{eq:centered}, any $j$ of its
exponents sum to at least
$C_j N - a_j$. Apply \Cref{lem:moment} to this piece and to its
inverse-variable polynomial. We get
\begin{align*}
    e & \geq \frac{m(j - 1)}{2} N - \frac{m}{j} a_j + \frac{m - j}{m - 1} g, \\
    e & \leq \frac{m(2r - j - 1)}{2} N + \frac{m}{j} a_j - \frac{m - j}{m - 1} g.
\end{align*}
A nonzero coefficient of orders $l,g$ in the two blocks is now
a homogeneous Laurent polynomial in the two centers. It vanishes
along their diagonal to order at least $D - l - g$. Its width in the
second center is at most the difference of these bounds. Hence
$$
    l + \frac{2j - m - 1}{m - 1} g
    \geq \big(C_r - m(r - j)\big)N - \frac{2m}{j} a_j.
$$
The coefficient of $g$ is nonnegative, so the same holds for
higher orders at this fixed first-block coefficient. Use
$C_r - m(r - j) = C_s + (2j - m - 1)C_m/(m - 1)$ and subtract the
Vandermonde orders to obtain \Cref{eq:complement}.
\end{proof}

For $s = 1$ and $j = m - 1$ this gives $P_4 \leq 8a_2$ for
$r = 5$ and $P_5 \leq 5a_2$ for $r = 6$. For $(s,m,j) = (2,4,3)$
it gives $3P_2 + P_4 \leq 8a_3$. This proves all the inequalities
in \Cref{eq:fivechecks}. We henceforth take $r = 6$.

\subsection{Four of six markings}

Let $l$ be the order of $F$ on a four-point diagonal. Take a
nonzero coefficient of order $l$ and set the cluster center to
one. Let $z_1,z_2$ be the centered exponents of the two outside
variables in a term of this coefficient. We claim that
$$
    |z_1 + z_2| \leq 4N + a_2, \qquad
    |z_1 - z_2| \leq 9N + 2a_3 - 2l/3.
$$
The first inequality is \Cref{eq:centered}. For the second, fix
the two outside exponents in $F$. The resulting homogeneous Laurent
polynomial in the four remaining variables has diagonal
order $l$ and centered degree $-z_1 - z_2$. By \Cref{eq:centered}
the sum of any two centered exponents in it is at least
$-9N/2 - a_3 - z_1$. Thus \Cref{lem:moment} gives
$$ -3(z_1 + z_2) \geq 2l + 6(-9N/2 - a_3 - z_1). $$
The common shift in the exponents cancels in the moment estimate.
Interchanging $z_1,z_2$ proves the claim.

The order of a two-variable Laurent polynomial at $(1,1)$ is
at most half the sum of its widths in the directions $(1,1)$
and $(1,-1)$. In fact divide out the exact power of $y_1 - 1$.
Both widths drop by the order of this factor. On setting $y_1 = 1$
the quotient is nonzero and its exponents are obtained by projection
onto the second coordinate. Since $(0,1)$ is half the difference of
the two directions, its width is at most half the sum of the remaining
widths. Applying this bound to the chosen coefficient gives
$$ 15N - l \leq 13N + a_2 + 2a_3 - 2l/3. $$
Rearranging gives $P_4 \leq 3a_2 + 6a_3$.

\subsection{Two nested clusters}

It remains to bound $2P_s + P_5$ for $s = 2, 3$. Write the variables as
$x_1, \ldots, x_s,y_1, \ldots, y_{5 - s},t$. Set $x_1 = 1$ and expand
in the $x_i - 1$ and $y_j - 1$. A monomial of the respective total
degrees $l,q$ has weight $3l + q$. Indeed one scales the five-point
cluster once and the smaller cluster twice more. In local coordinates
on the ordered moduli space one may write
$$ x_i = 1 + uv X_i, \qquad y_j = 1 + uY_j $$
with weights one on $u$ and two on $v$. Taking general residual
positions makes the lowest weighted coefficient nonzero.
Choose a nonzero coefficient with $3l + q$ minimal. After accounting
for the Vandermonde our goal is
\begin{equation}\label{eq:nestedbound}
    3l + q \geq (2C_s + 10)N -
    \begin{cases}
        6a_2 + 2a_3 & (s = 2), \\
        8a_2 + 6a_3 & (s = 3).
    \end{cases}
\end{equation}

The chosen coefficient is a Laurent polynomial in $t$ vanishing at
one to order at least $15N - l - q$. Some centered exponent has absolute
value at least $(15N - l - q)/2$. We may assume this exponent is
nonnegative and denote it by $z$. Indeed, we can invert all six
variables and multiply by the product of their $5N$th powers.
This reverses the centered exponents. In the initial weighted term
inversion only changes the signs of the normal variables and reverses
the $t$ exponents.

Fix this exponent of $t$. Let $l' \leq l$ be the first diagonal
order of the $x$ variables in the resulting slice. Take a nonzero
$x$ coefficient of order $l'$ with $x_1 = 1$. Its order at
$y = \one$ is at least $q + 3(l - l')$ by minimality. Each centered
$y$ exponent is at most $4N + a_2 - z$, by \Cref{eq:centered} with $t$.
If $s = 2$ their sum is at least $-9N/2 - a_3$. If $s = 3$ let the
sum of the two centered $y$ exponents be $Y$. In the corresponding
$x$ polynomial the centered degree is $-z - Y$ and the diagonal order
is $l'$. By \Cref{lem:moment} with $m = 3$, $\ell = 1$, the minimum
centered $x$ exponent is at most $(-z - Y - l')/3$. Combining it with
the two $y$ exponents in \Cref{eq:centered} gives
$$ Y \geq z/2 - 27N/4 - 3a_3/2 + l'/2. $$

Invert the $y$ variables and multiply by a monomial using the upper
bounds on the original integral exponents, rounded down if necessary.
The degree of the resulting polynomial is at most the sum of the
centered upper bounds minus the centered lower bound for the sum.
Its order at $\one$ is unchanged. Thus
$$
    q + 3(l - l') \leq
    \begin{cases}
        3(4N + a_2 - z) + 9N/2 + a_3 & (s = 2), \\
        2(4N + a_2 - z) - z/2 + 27N/4 + 3a_3/2 - l'/2 & (s = 3).
    \end{cases}
$$
Substitute $2z \geq 15N - l - q$. The two inequalities become
$$
    12N + 3l - 6l' - q \leq 6a_2 + 2a_3, \qquad
    16N + 7l - 10l' - q \leq 8a_2 + 6a_3,
$$
respectively. Since $l' \leq l$, these imply \Cref{eq:nestedbound}.

This verifies all the inequalities of \Cref{sec:output}. By
\Cref{prop:ranktest} and the restriction argument in
\Cref{sec:restricted}, we obtain \Cref{thm:smallpositive}.
In particular, $\M_{0,n}/S_n$ is a Mori dream space for
$3 \leq n \leq 10$, completing the proof of \Cref{thm:unordered}.

\partguide{Obstructions for smaller permutation groups}
\section{Six simple poles and a test on orbits}\label{sec:eight}

For quotients of $\M_{0,10}$ we first give a criterion involving only
the action of the group on subsets of the markings.

\begin{proposition}\label{prop:orbit}
Suppose $G \subseteq S_{10}$ has more orbits on four-element
subsets than on three-element subsets. Then $\M_{0,10}/G$
is not a Mori dream space.
\end{proposition}

In particular, \Cref{prop:orbit} applies to $S_4 \times S_6$, to
$S_5 \times S_5$ and to $S_5 \wr S_2$, where the last group also
interchanges the two blocks. We use the same construction for three
Young subgroups of $S_9$.

For a partition $\lambda = (n_1, \ldots, n_k)$ of $n$, let
$G_\lambda = S_{n_1} \times \cdots \times S_{n_k}$ be the Young subgroup
preserving each block.

\begin{theorem}\label{thm:small}
If $\lambda$ is one of the partitions $(3,3,3)$, $(1,4,4)$ or $(1,3,5)$,
then $\M_{0,9}/G_\lambda$ is not a Mori dream space.
\end{theorem}

Both proofs use a complete curve in $\M_{0,8}$ obtained by fixing
the residues of a differential with two double zeros and six simple poles.
An alternating sum detects a divisor of degree zero and infinite order
on this curve. After adding two markings, we obtain an open subset of
$\M_{0,10}$ whose complement supports an effective divisor of symmetric class.
It then suffices to find a $G$-invariant function on splits of type
$5 + 5$ with a nonzero alternating sum.

\subsection{The eight-point curve}

On $M_{0,8}$ put the markings $f,a$ at $0,\infty$, respectively, and
write $x_1, \ldots, x_6$ for the remaining coordinates, up to common scaling.
Set $O = \{1, \ldots, 6\}$. Let $U$ be the open subset of $\M_{0,8}$
obtained by deleting all boundary divisors except
$$ A = \Delta_{fa}, \qquad H_J = \Delta_{fJ}\quad (J \subset O,\ |J| = 3). $$
The residues of $z^2\,dz/P(z)$, for $P(z) = \prod_i (z - x_i)$, are
$r_i = x_i^2/P'(x_i)$. Put $\lambda_i = r_i/r_6$ and let
$$ T = \big\{\lambda \in (\C^*)^6 \mid \lambda_6 = 1,\ \sum_i \lambda_i = 0\big\}. $$
These ratios extend to units on $U$. At $A$ all six poles coalesce,
and at $H_J$ the two vanishing differences in $P'(x_i)$ cancel the
numerator for $i \in J$. The residue map lifts to the double cover
$$
    T' = \big\{(\lambda,s) \mid s^2 = -\prod_i \lambda_i\big\}
    \longrightarrow T, \qquad
    s = \frac{\prod_i x_i}{r_6^3 \prod_{i < j} (x_i - x_j)}.
$$
The open quadric $\sum z_i^2 = 0$, $z_6 = 1$, $\prod z_i \neq 0$
maps onto $T'$ by $\lambda_i = z_i^2$, $s = \sqrt{-1} \prod z_i$.
This is a finite \'etale map from an integral variety with trivial
Picard group, since a hyperplane generates the Picard group of the
smooth projective quadric of dimension four. Hence $T'$ is integral
and $\Pic(T')_\Q = 0$ by the norm. We denote the lift by
$\rho\colon U \to T'$ and put $K = \C(T')$.

\begin{lemma}\label{lem:curve}
The generic fiber $C$ of $\rho$ is a smooth, geometrically integral,
complete curve. On $C$ one has $\deg A = 12$ and $\deg H_J = 2$.
\end{lemma}

\begin{proof}
The fibers of $M_{0,8} \to T$ are the open subsets of the moment curves
in \Cref{lem:moment} with $m = 6$ and $\ell = 3$ where the coordinates
are distinct and nonzero. The Jacobian calculation there uses only these
conditions and the nonvanishing of the residues. Thus $M_{0,8} \to T$ is
smooth, and so is $M_{0,8} \to T'$ since $T' \to T$ is \'etale.

Call a residue vector nonresonant if no proper nonempty subsum
vanishes. Over the nonresonant locus the map from $A$ to $T$ is
finite \'etale of degree $4! = 24$. Indeed, with the attaching point
at infinity and one pole at zero, the other five poles satisfy
$$
    \sum_{i = 2}^6 \lambda_i y_i^j = 0, \qquad
    1 \leq j \leq 4, \qquad [y_2:\cdots:y_6] \in \PP^4.
$$
The Vandermonde argument in \Cref{lem:moment} applies to every
nonresonant vector. Thus $A \to T'$ is finite \'etale and surjective
over this locus, since $T'$ is integral. The fibers of $U \to T$ meet $A$
transversely there. Hence both points of $T'$ over every nonresonant
vector occur in the image of $M_{0,8}$.

This time the signature $(2,2,-1^6)$ belongs to the second exceptional
family in \cite[Prop.~8.2]{CGPT}. The generic fiber of $M_{0,8} \to T$
has two connected components. As in \Cref{lem:units}, the same holds
over every nonresonant vector \cite[\S4.8]{CGPT}. It follows that the corresponding
fibers over $T'$ are connected and smooth, giving geometric integrality
at the generic point.

The closure of the general moment curve meets only $A$ and the
$H_J$, so it lies in $U$. Its degrees on these divisors are $24$
and $2!2! = 4$, respectively. The two points of $T'$ over the generic
point of $T$ are conjugate, so the degrees are halved over $T'$.
This proves completeness and the degree assertions. Smoothness
along the boundary follows from generic smoothness.
\end{proof}

\begin{lemma}\label{lem:unit}
For every unit $u$ on $C \cap M_{0,8}$ there exist an integer $d > 0$,
a constant $b \in K^*$ and a unit $v$ on $M_{0,8}$ such that $u^d = bv$.
\end{lemma}

\begin{proof}
The divisor of $u$ on $M_{0,8}$ is vertical over $T'$. By smoothness,
each of its components dominates a prime divisor on $T'$ and occurs
with multiplicity one in the pullback of that divisor. Over the
nonresonant locus the inverse image of each such divisor is irreducible
by the connectedness just proved. Up to relabeling and taking complements,
there are two types of resonance. In each case we show that the inverse
image in $M_{0,8}$ of the resonance hyperplane in $T$ is irreducible.
This suffices since $T' \to T$ is finite \'etale. Any prime over a
resonance that meets the image of $M_{0,8}$ pulls back to a union
of components of this same inverse image. We may retain the common
scaling of the $x_i$.

For $r_1 + r_2 = 0$ the equation is
$$ x_1^2 \prod_{j = 3}^6 (x_2 - x_j) - x_2^2 \prod_{j = 3}^6 (x_1 - x_j) = 0. $$
It is linear in $x_6$ and primitive over the configuration ring of the
first five points, since evaluation at $x_6 = x_1$ gives a unit.

For $r_1 + r_2 + r_3 = 0$ write $P = QR$, where $Q,R$ are the monic cubics
with roots the first and last three poles, respectively. First forget the
ordering of the roots of $R$. The three values $s_i = (R - Q)(x_i)$ are
independent coordinates, and our equation becomes
$$ \sum_{i = 1}^3 \frac{x_i^2}{Q'(x_i)s_i} = 0. $$
Clearing denominators gives a smooth conic of directions.
Its three coefficients are units as the first three poles vary. Thus
the conics form a smooth family with geometrically integral fibers
and no vertical component. Write $R = Q + cW$ with $W$ monic quadratic at the
generic direction. The direction $W = z^2$ belongs to the conic since
$\sum_i 1/Q'(x_i) = 0$.

Over the function field of the conic with $c$ adjoined, $Q + cW$ is
irreducible by coprimality and linearity in $c$. Its discriminant is
not a square. At $W = z^2$ it specializes to a cubic in $c$ with
leading coefficient $-4Q(0)$. A square would specialize to a square
since the discriminant is a unit at this point over $\C(x_1,x_2,x_3,c)$.
The Galois group is therefore $S_3$. The sixfold \'etale cover
ordering the roots is integral, as its generic fiber is a field.

It follows that $\divi_{M_{0,8}}(u)$ is the pullback of a divisor on $T'$.
Since $\Pic(T')_\Q = 0$, a positive multiple of this divisor is principal,
say the divisor of $b \in K^*$. Then $u^d/b$ is a unit on $M_{0,8}$,
where $d$ is the chosen multiple.
\end{proof}

Partition $O$ into ordered pairs $(p_i^0,p_i^1)$, $1 \leq i \leq 3$.
Write $J_\epsilon = \{p_i^{\epsilon_i} \mid 1 \leq i \leq 3\}$.
For integers $c_J$ put
$$ D = \sum_J c_J H_J, \qquad e = \sum_J c_J, \qquad E = 6D - eA. $$

\begin{proposition}\label{prop:test}
If for some pairing
\begin{equation}\label{eq:alt}
    \sum_{\epsilon \in \{0,1\}^3}(-1)^{|\epsilon|}c_{J_\epsilon} \neq 0,
\end{equation}
then $E|_C$ has degree zero and infinite order.
\end{proposition}

\begin{proof}
By \Cref{lem:curve}, $\deg(E|_C) = 6 \cdot 2e - 12e = 0$.
A rational function with divisor a positive multiple of $E|_C$ would
be a unit on $C \cap M_{0,8}$. By \Cref{lem:unit}, after raising this
function to a power we could compute its boundary orders using a unit
on $M_{0,8}$. Up to a scalar, each such unit is a monomial in the $x_i$
and $x_i - x_j$ of total degree zero. Indeed, set $x_6 = 1$ and write
$M_{0,8}$ as a hyperplane complement.
As the points of $J$ approach zero, the order of $x_i$ is the indicator
of $i \in J$, and the order of $x_i - x_j$ is the product of the two
indicators. Thus the order along $H_J$ is a polynomial of degree at most
two in these indicators. Every such polynomial has vanishing alternating
sum in \Cref{eq:alt}, a contradiction.
\end{proof}

\section{Lifting the test to more markings}\label{sec:sixlift}

To pass from $M_{0,8}$ to $M_{0,9}$, pair the new marking with
any one of the eight original markings. To pass from $M_{0,8}$ to
$M_{0,10}$, pair the two new markings with $f$ and $a$, respectively.
For each of $A$ and the $H_J$, retain the unique lift of the corresponding
split that keeps each pair together. Delete all other boundary divisors
from $\M_{0,n}$ and write $r\colon \widetilde U \to U$ for the forgetful map
on the resulting open set.
Each retained divisor is the pullback of the corresponding divisor on $U$,
with multiplicity one. For $n = 8$ take $r$ to be the identity on $U$.

\begin{proposition}\label{prop:lift}
Let $8 \leq n \leq 10$ and $G \subseteq S_n$. Suppose that
\Cref{eq:alt} holds and that the following two conditions are satisfied.
\begin{enumerate}
    \item The complement $\M_{0,n} \setminus \widetilde U$ is the support
          of an effective divisor of $G$-invariant class.
    \item The classes of $r^*A$ and $r^*D$ extend to $G$-invariant rational
          divisor classes on $\M_{0,n}$.
\end{enumerate}
Then $\M_{0,n}/G$ is not a Mori dream space.
\end{proposition}

\begin{proof}
Suppose that $\M_{0,n}/G$ is a Mori dream space. Since $E = 6D - eA$,
the second condition gives a $G$-invariant extension of the class of
$r^*E$ as well. After clearing denominators, \Cref{cor:formal}
gives finite generation of the ring
$$
    \bigoplus_{k,m \geq 0}
    H^0(\widetilde U, \cO(dr^*(kA + mE)))
$$
for some $d > 0$.

We claim that finite generation still holds after forgetting the new
markings. If $n = 8$ there is nothing to prove. With one new marking,
put its partner at zero, another old marking at infinity and a third
at one. Write $z$ for the new coordinate and $y_i$ for the
finite nonzero old coordinates. With two new markings put $f,a$ at
zero and infinity, respectively, and use $z$ near zero and the
reciprocal coordinate $w$ near infinity. The collision factors are
$$
    g = \prod_i (1 - z/y_i)
    \quad\text{or}\quad
    g = (1 - zw) \prod_i (1 - z/y_i)(1 - wy_i),
$$
respectively. Along every retained boundary the displayed monomials
have nonnegative order and $g$ has order zero. Indeed, if zero and
infinity separate, the finite nonzero coordinates on the zero side
have order one higher than those on the other side. If they stay
together, all finite nonzero coordinates have the same order.
The new points are free on their respective components. Thus the
leading coefficients of the new coordinates in a smoothing parameter
from the old space are algebraically independent over the old boundary
function field. In particular distinct Laurent monomials cannot cancel
at lowest order.

Write sections as rational functions, keeping their original degrees.
Those expressible on the interior as Laurent polynomials in the new
coordinates over $\cO(M_{0,8})$ form a subalgebra graded by the new
exponents, since each term separately satisfies the boundary order conditions.
Inverting $g$ gives the entire ring above. By \Cref{lem:constant}
this subalgebra is finitely generated. Its part of Laurent degree zero
is the corresponding ring on $U$, since the orders of functions from
$U$ are unchanged on pullback. This proves the claim by Gordan's lemma.

Finally localize over the affine base $T'$ at its generic point.
The resulting $K$-algebra is
$$ \bigoplus_{k,m \geq 0} H^0(C, \cO_C(dkA + dmE)). $$
By \Cref{prop:test} its summands with $k = 0$ and $m > 0$ vanish.
For fixed sufficiently large $k$ every $m \geq 0$ occurs by
Riemann--Roch. A finite set of homogeneous generators would bound
$m/k$, a contradiction.
\end{proof}

\subsection{Choosing the support}

We apply the construction of \Cref{sec:graphsnegative}. It is enough
to give rational edge weights of valency zero such that, in every
$G$-orbit meeting the retained splits, the internal weight $w(I)$
is minimized precisely on the retained splits in that orbit.

For ten points let $P,Q$ be the pairs replacing $f,a$. The retained
splits are $PQ$ and $PJ$ for $|J| = 3$. Use
$$
    \begin{array}{c|rrrr}
        \text{edge}   & PP,\ QQ & PQ & PO,\ QO & OO \\ \hline
        \text{weight} & -70     & 20 & 5       & -4.
    \end{array}
$$
The following table lists the internal weights according to
$(|I \cap P|,|I \cap Q|)$, up to exchange of the pairs.
$$
    \begin{array}{c|rrrrrr}
                & (0,0) & (1,0) & (1,1) & (2,0) & (2,1) & (2,2) \\ \hline
        |I| = 4 & -24   & 3     & 36    & -54   & -15   & -60 \\
        |I| = 5 & -40   & -4    & 38    & -52   & -4    & -40
    \end{array}
$$
In the first row the unique minimum occurs for $PQ$, and in the second
row the minima occur for the splits $PJ$. Thus the divisor supported on
the complement of $\widetilde U$ may be chosen to have $S_{10}$-invariant
class. The sum of all boundary divisors of type $4 + 6$ restricts to $r^*A$.
To extend $r^*D$ we take a $G$-invariant function $F$ on five-element
subsets with $F(I) = F(I^c)$ and give the split $I \mid I^c$ coefficient
$F(I)$. This gives $c_J = F(P \cup J)$.

\begin{proof}[Proof of \Cref{prop:orbit}]
Choose $G$-invariant rational weights $c(T)$ on four-element subsets,
not all zero, such that the sum over all $T$ containing any given triple
is zero. We have one unknown per orbit of four-element subsets and one
equation per orbit of triples, so such weights exist by hypothesis.
Summing the equations shows that the analogous sum vanishes for every
subset of size less than three. Hence by inclusion-exclusion
$$ F(I) = \sum_{T \subset I,\ |T| = 4} c(T) $$
takes equal values on complementary five-sets.

Fix $T$ with $c(T) \neq 0$. Pair its elements with four distinct
elements of $T^c$ chosen uniformly at random. Choose one of the two
unused elements and add it to every transversal of the four pairs.
In the fourth alternating difference of $F$ only the weights of the
four-element transversals survive.
For $R \subseteq T$ with $|R| = r$, inclusion-exclusion gives
$$
    \sum_{J \subset T^c,\ |J| = r} c((T \setminus R) \cup J)
    = (-1)^r c(T).
$$
Thus the mean alternating difference is
$$ c(T) \sum_{r = 0}^4 \frac{\binom{4}{r}}{\binom{6}{r}} \neq 0. $$
Some fourth difference is nonzero, so one of its two third
differences is nonzero. Take the two fixed elements of that
difference as $P$ and the two unused ones as $Q$.
After clearing denominators \Cref{prop:lift} applies.
\end{proof}

\begin{proof}[Proof of \Cref{thm:small}]
Keep $f$ and replace $a$ by a pair $Q$. Thus the retained splits
are $fQ$ and $fJ$ for triples $J$ of the six remaining markings.
The sum of all three-point boundaries restricts to $r^*A$.
Write the remaining markings as $X \sqcup Y$ with $|X| = |Y| = 3$.
We will choose the labels so that the orbit of $fX$ contains no
other retained split. Taking its orbit sum as the extension of
$r^*D$ and pairing $X$ with $Y$ then gives an alternating sum
of one in \Cref{eq:alt}.

For $(3,3,3)$ use the three blocks $fQ,X,Y$ and take
$$
    w_{fQ} = 30, \quad w_{fO} = -10, \quad w_{QQ} = -30, \quad
    w_{QO} = 0, \quad w_{OO} = 2
$$
on individual edges. Among four-sets meeting $fQ$ in one element,
the internal weight is $-24$ if that element is $f$ and $6$ otherwise.
The split $fQ$ is fixed.

For $(1,4,4)$ and $(1,3,5)$ take $f$ to be the fixed marking.
In the first case the other blocks are $X \cup \{p\},Y \cup \{q\}$
with $Q = \{p,q\}$. In the second they are $X \cup Q,Y$.
The two symmetric edge matrices
below give the upper triangular entries, with diagonal entries
referring to two different elements of a block.
$$
    \begin{array}{c|rrrrr}
          & f & p  & q   & X  & Y \\ \hline
        f & - & 27 & 27  & -9 & -9 \\
        p &   & -  & -84 & 0  & 19 \\
        q &   &    & -   & 19 & 0 \\
        X &   &    &     & -5 & 0 \\
        Y &   &    &     &    & -5
    \end{array}
        \qquad
    \begin{array}{c|rrrr}
          & f & Q   & X   & Y \\ \hline
        f & - & 18  & -12 & 0 \\
        Q &   & -69 & 11  & 6 \\
        X &   &     & 1   & -4 \\
        Y &   &     &     & 0
    \end{array}
$$
In both cases $fQ$ uniquely minimizes the internal weight in its
orbit. For a four-set $fJ$, replacing an element of $J$ by a member
of $Q$ in the same block strictly increases the weight, as does
replacing two such elements. This verifies the support condition.
In all three cases the orbit of $fX$ has the required property,
so \Cref{prop:lift} completes the proof.
\end{proof}

\subsection{Fourteen applications of the alternating test}\label{sec:additional}

We now apply \Cref{prop:lift} to fourteen groups acting on eight or
nine markings. These groups appear in the table in \Cref{sec:negativeindex}.
We write $\mathrm{S}n.i$ for the $i$th conjugacy class of subgroups in
the table of marks of $S_n$ \cite{TomLib}. We give explicit generators
in \Cref{sec:negativeindex} so that the proofs are independent of the
numbering. A string of digits lists the corresponding labels.

\begin{proposition}\label{prop:additional}
For $g = 0$ and $n = 8, 9$, suppose that $G$ is contained in one of the
subgroups of $S_n$ in the following table. Then $\M_{0,n}/G$ is not a
Mori dream space.
\begin{center}
    \upshape\small
    \begin{tabular}{@{}ccllccr@{}}
        \toprule
        Group           & Type & First & Second & Pairs                & $R$  & Difference \\
        \midrule
        \textsf{S8.114} & B    & 3     & 7      & $12\quad 45\quad 68$ & 1234 & $1$ \\
        \textsf{S8.207} & B    & 3     & 7      & $12\quad 46\quad 58$ & 1234 & $3$ \\
        \textsf{S8.211} & B    & 2     & 6      & $13\quad 45\quad 78$ & 1235 & $2$ \\
        \textsf{S8.232} & B    & 1     & 2      & $34\quad 56\quad 78$ & 1357 & $1$ \\
        \textsf{S8.257} & B    & 1     & 6      & $23\quad 45\quad 78$ & 1235 & $2$ \\
        \midrule
        \textsf{S9.345} & Z    & 1     & 23     & $45\quad 68\quad 79$ & 1234 & $1$ \\
        \textsf{S9.444} & Z    & 1     & 89     & $23\quad 45\quad 67$ & 1235 & $-3$ \\
        \textsf{S9.448} & Z    & 3     & 59     & $12\quad 46\quad 78$ & 1234 & $1$ \\
        \textsf{S9.466} & Z    & 1     & 29     & $34\quad 56\quad 78$ & 1357 & $4$ \\
        \textsf{S9.503} & Z    & 5     & 79     & $12\quad 34\quad 68$ & 1245 & $-2$ \\
        \midrule
        \textsf{S9.293} & P    & 24    & 18     & $13\quad 56\quad 79$ & 4579 & $-2$ \\
        \textsf{S9.342} & P    & 37    & 19     & $14\quad 26\quad 58$ & 4678 & $1$ \\
        \textsf{S9.393} & P    & 15    & 28     & $23\quad 47\quad 69$ & 5679 & $-2$ \\
        \textsf{S9.396} & P    & 45    & 18     & $12\quad 37\quad 69$ & 3579 & $2$ \\
        \bottomrule
    \end{tabular}
\end{center}
\end{proposition}

\begin{proof}
We specify the retained splits, the extension of $D$, and a
boundary expression for the support. In each row the ordered pairs
in the fifth column give $(p_i^0,p_i^1)$ in \Cref{eq:alt}. For the
extension of $D$ take the sum of the divisors in the orbit of the
split represented by $R$. The final column is the alternating sum
of its indicator on the eight lifted transversals. Thus in taking
the orbit we always identify complementary sides.

\smallskip
\noindent\emph{Type B.}
The first two columns of labels give $f,a$. No point is
added. The retained set consists of $fa$ and all $fJ$, where $J$
ranges over the triples of the other six labels. The pair $fa$
is preserved setwise and so is the collection of retained splits.
Use zero weights for the support test.

\smallskip
\noindent\emph{Type Z.}
The first entry is $f$ and the second is the pair $Q$ replacing
$a$. The retained splits are $fQ$ and $fJ$. For \textsf{S9.444}, \textsf{S9.448} and \textsf{S9.503}
the block $fQ$ is invariant. Use the weights for the three-element
block in the proof of \Cref{thm:small}. For the other two rows use
the weights below.

\smallskip
\noindent\emph{Type P.}
The first entry lists $f,a$ in this order. The second gives the pair
$Q$ replacing a pole, its smaller label being the old one. For the
five remaining poles $O'$ retain $fa$ and the splits $fJ,aJ$ for
triples $J \subset O'$. In computing the difference, lift a triple
containing the old pole by including both members of $Q$ and then
take the complementary side of the split if desired.

In all three types the sum of the boundaries with smaller side of
size two (three for type Z) restricts to the required $A$ or $r^*A$.
For instance, for \textsf{S8.114} only $J = \{1,4,6\}$ contributes.
The split $1346$ is a translate of $1234$ by $(26)$, and all three
choices in $J$ are first entries, giving sign $+1$.
The differences can be computed by successive
application of the displayed generators of \Cref{sec:negativeindex}
to $R$ until its orbit is exhausted.

For the six remaining support calculations the table gives
the internal edge weights in the following convention. List
$w_{ij}$ for $i < j < n$ in row order, starting a new row at
each $i$. The entries $w_{in}$ are determined by zero valency
at $i$. The displayed entries sum to zero, so the last valency
also vanishes. The gap is the least excess above the minimum on
a nonretained split in an orbit meeting the retained set.
\begin{center}
    \footnotesize
    \setlength{\tabcolsep}{3.5pt}
    \begin{tabular}{@{}cllr@{}}
        \toprule
        Group & Rows $1,2,3$ & Remaining rows & Gap \\
        \midrule
        \textsf{S9.293}
            & ${-1, 1, -1, 1, 1, 1, -5} \,;\, {2, -5, 2, 2, 2, -4} \,;\, {2, -2, -2, -2, 3}$
            & ${2, 2, 2, -4} \,;\, {-2, -2, 3} \,;\, {-2, 3} \,;\, {3}$
            & 1 \\
        \textsf{S9.342}
            & ${3, -4, 1, 1, 2, 0, 1} \,;\, {3, -2, -1, -2, -1, -2} \,;\, {3, 3, -1, -4, 3}$
            & ${-2, -2, 3, -1} \,;\, {-2, -1, -2} \,;\, {3, -2} \,;\, {3}$
            & 1 \\
        \textsf{S9.345}
            & ${5, 1, -1, -1, -1, -1, -1} \,;\, {-9, 1, 3, -4, 4, 4} \,;\, {4, 2, 0, 1, 1}$
            & ${1, 1, -8, 1} \,;\, {1, 1, -8} \,;\, {1, 1} \,;\, {1}$
            & 1 \\
        \textsf{S9.393}
            & ${9, -8, 4, -2, 4, -8, 9} \,;\, {1, -1, 7, -9, 1, -9} \,;\, {2, -8, 2, 5, 1}$
            & ${6, -6, 2, -9} \,;\, {6, -8, 7} \,;\, {2, -1} \,;\, {1}$
            & 1 \\
        \textsf{S9.396}
            & ${-1, -1, 22, 22, -1, 0, -22} \,;\, {0, -5, -5, 0, 0, 5} \,;\, {-5, -5, 0, 0, 5}$
            & ${0, -5, -5, 1} \,;\, {-5, -5, 1} \,;\, {0, 5} \,;\, {4}$
            & 1 \\
        \textsf{S9.466}
            & ${5, -1, -1, -1, -1, -1, -1} \,;\, {1, 0, 0, 0, 0, 0} \,;\, {0, 0, 0, 0, 0}$
            & ${0, 0, 0, 0} \,;\, {0, 0, 0} \,;\, {0, 0} \,;\, {0}$
            & 1 \\
        \bottomrule
    \end{tabular}
\end{center}
To check a row, sum the entries for the edges with both ends on
one side of each split. In every orbit meeting the retained splits,
subtract the value at one retained split. All retained values are then
zero, and the smallest remaining value over these orbits is the indicated
gap. This verifies the support condition of \Cref{prop:lift}.
The result follows by that proposition and finite descent.
\end{proof}

\section{An unordered pair and seven or eight other markings}\label{tb:sec:twopair}

By \Cref{thm:smallpositive}, the quotient $\M_{0,n}/(S_2 \times S_{n - 2})$
is a Mori dream space for $n = 7, 8$. We now treat the two remaining
cases of \Cref{cor:cutoff} for the unordered pair.

\begin{theorem}\label{tb:thm:main}
For $r = 7, 8$ and every subgroup $G \subseteq S_2 \times S_r$,
the quotient $\M_{0,r + 2}/G$ is not a Mori dream space.
\end{theorem}

By finite descent it suffices to consider $G = S_2 \times S_r$.
As in \Cref{sec:restricted}, we work with all sections on $\M_{0,r + 2}$
whose degrees are $G$-invariant. We assign weights to three disjoint
collisions of markings and bound the pole order of a section in terms
of its degree. Two of the collisions involve pairs of markings.
Write $\rho$ for the ratio of their weights. Each section satisfies
the bound on some interval $[3,3 + \eta]$ with $\eta > 0$ depending
on the section. Finite generation would give a common interval by
taking the minimum of the $\eta$'s for a finite set of homogeneous
generators.

For both nine and ten markings, expansion along the third collision
reduces the problem to an inequality for Laurent polynomials in five
variables (\Cref{tb:sec:bridge}). In \Cref{tb:sec:lower} we prove the
inequality at $\rho = 3$ by counting zeros on a curve of bidegree
$(2,2)$. The difference of the two rulings has infinite order on the
curve. In the case of equality this forces the inequality to persist
for $\rho$ near $3$.

To rule out a common interval, we construct a counterexample to the
inequality for each $\rho > 3$. We realize the same curve as the
intersection of two rational surfaces in a degeneration and lift
sections with prescribed vanishing
(\Cref{tb:sec:family,tb:sec:orders,tb:sec:lift}).

\section{A common pole inequality}\label{tb:sec:bridge}

We work on $\M_{0,h + 7}$, where $h$ is the number of markings
in the third collision. We need $h = 2, 3$ for \Cref{tb:thm:main}.
For the applications to subgroups of $S_8$ in \Cref{tb:sec:more}
we also allow $h = 1$, in which case there are only two collisions.

\subsection{Sixteen boundary divisors}

Let $N = h + 7$ with $1 \leq h \leq 3$. Put two markings at
$0,\infty$ and call the remaining markings ordinary. Write $y_i$
for their affine coordinates, up to common scaling, and label them by
$$
    O = X \sqcup I \sqcup J \sqcup \{5\}, \qquad
    |X| = h, \quad I = \{1,2\}, \quad J = \{3,4\}.
$$
For $\rho > 0$ put
$$ p = \frac{\rho}{1 + \rho}, \qquad q = \frac{1}{1 + \rho}. $$
At the generic point of $\Delta_X \cap \Delta_I \cap \Delta_J$ take the
monomial valuation $v_\rho$ assigning weights $2,p,q$ to the three
boundary parameters, respectively. Omit $\Delta_X$ when $h = 1$.
For $h = 3$ the cross ratio on the tail carrying $X$ is a variable
in the residue field. We use the sixteen splits
\begin{equation}\label{tb:eq:target}
    X \cup I, \quad X \cup J, \quad
    O \setminus \{i\}\ (1 \leq i \leq 4), \quad
    X \cup \{i,e\}\ (1 \leq i \leq 5,\ e = 0,\infty).
\end{equation}
Denote this set by $\mathcal B$. For a boundary divisor
$\sum b_S \Delta_S$ let $L_\rho(b)$ be the weighted sum of its
coefficients on $\mathcal B$. The first two splits have weights
$p,q$ and the next four have weights $p/2,p/2,q/2,q/2$, respectively.
For $X \cup \{i,e\}$ use the same weight for $e = 0$ and $e = \infty$,
namely $q/2$ for $i \in I$, $p/2$ for $i \in J$ and $1/2$ for $i = 5$.

Let $G \subseteq S_N$ and take $b$ constant on the $G$-orbits of
splits. Write a nonzero section of $\sum b_S \Delta_S$ as a rational
function $f$ with $\divi f + \sum b_S \Delta_S \geq 0$. We study the inequality
\begin{equation}\label{tb:eq:moduli}
    v_\rho(f) + L_\rho(b) \geq 0.
\end{equation}
For $G = S_2 \times S_{h + 5}$, with special pair $0,\infty$,
the notation of \Cref{eq:pairdegree} gives
$$ L_\rho(b) = b_{h + 2} + b_{h + 4} + 3a_{h + 1}. $$
We will prescribe the orders of a product of brackets along these
sixteen boundary divisors. Those orders determine its value under $v_\rho$.

\begin{lemma}\label{tb:lem:arbitrary}
Let $w$ range over the rational edge weights on the $N$ labels with
valency zero at each vertex. The internal sums $w(S)$ for $S \in \mathcal B$
can be prescribed arbitrarily. Moreover,
\begin{equation}\label{tb:eq:linear}
    L_\rho\big((w(S))_S\big) = 2w(X) + p w(I) + q w(J).
\end{equation}
\end{lemma}

\begin{proof}
For the first assertion use only one label $x$ of $X$, assigning
zero to edges incident to the others. On $\{x,1, \ldots, 5\}$ write
$t_i = w_{xi}$, $T = \sum_i t_i$, let $m_i$ be the valency of $i$
within $\{1, \ldots, 5\}$ and let $W$ be the total internal weight on
the six labels. Let $c_i$ be the sum of the two prescribed entries
for $X \cup \{i,0\}$ and $X \cup \{i,\infty\}$. The vertex equations give
$$
    c_i = t_i - T - m_i, \qquad
    W + T = -\tfrac{1}{2} \sum_i c_i, \qquad
    w(O \setminus \{i\}) = W + T + c_i - 2t_i.
$$
Thus the four prescribed values of $w(O \setminus \{i\})$ determine
$t_1, \ldots, t_4$.
Choose $t_5$ arbitrarily and set $m_i = t_i - T - c_i$.
The prescribed sums on $X \cup I$ and $X \cup J$ determine $w_{12}$
and $w_{34}$. The remaining edges on $\{1, \ldots, 5\}$ realize the
required valencies, since deleting these two edges from the complete
graph leaves a connected graph with a triangle. Indeed, a dependence of
the vertex rows would have opposite coefficients at the ends of
every edge.

Finally put $u_i = w_{i0}$ and $u_x = w_{x0}$. The five sums
$u_x + u_i$ are determined by the entries with $e = 0$. Requiring
$u_x + \sum u_i = -W$ determines $u_x$. The vertex equations at
the other labels now give the weights of all edges incident to
$\infty$, and the equation at $\infty$ holds automatically.

For \Cref{tb:eq:linear}, first add the entries for $X \cup \{i,0\}$
and $X \cup \{i,\infty\}$ for each $i$. Their sum is the negative
of the crossing weight of $X \cup \{i\}$ within $O$.
Expanding on ordinary edges, the internal edges of $X,I,J$ have
coefficients $2,p,q$ and every other edge has coefficient zero.
\end{proof}

\subsection{The support condition}\label{tb:sec:condition}

To obtain a section from a rational function we must also control
its poles along the boundary divisors outside $\mathcal B$. We say
that $G$ satisfies the \emph{support condition} if there are rational
edge weights of valency zero such that, in every $G$-orbit meeting
$\mathcal B$, the minimum of $w(S)$ is attained exactly on the splits
of that orbit belonging to $\mathcal B$.

Equivalently, one can choose such weights and a $G$-invariant $b$
so that $b_S + w(S)$ vanishes on $\mathcal B$ and is positive
elsewhere. Indeed, on each orbit meeting $\mathcal B$ take $b_S$
to be the negative of the minimum, and on every other orbit choose
$b_S$ strictly larger than the negative of the minimum.

For the group $S_2 \times S_{h + 5}$ this condition holds when
$h = 2, 3$. Write $R = I \cup J$ for this calculation. Give the edges
within $O$ the following individual weights. The entry $II$ applies
also to $JJ$.
$$
    \begin{array}{c|rrrrrr|rrr}
        \toprule
        h & XX & XR & X5 & II & IJ & R5 &
        X \cup I & O \setminus \{1\} & X \cup \{1,0\} \\
        \midrule
        2 & -13 & 12 & 11 & 2   & 9  & 6 & 37 & 119 & -60 \\
        3 & -16 & 23 & 19 & -30 & 30 & 6 & 60 & 264 & -150 \\
        \bottomrule
    \end{array}
$$
Give each edge from an ordinary label to either special point
minus half its ordinary valency and give the edge between the
special points the total ordinary weight. The last three columns
give the minimum internal sums in the three relevant orbits.
To check the minima, for a subset of $O$ with counts $(x,i,j,o)$
in $X,I,J,\{5\}$ take the scalar product of the first six weights with
$$ \left(\binom{x}{2},\ x(i + j),\ xo,\ \binom{i}{2} + \binom{j}{2},\ ij,\ (i + j)o\right). $$
For a split separating $0$ and $\infty$ the internal sum is minus
half the crossing weight in $O$, obtained by subtracting both
ordinary internal sums from the total. For ordinary splits of sizes
$h + 2,h + 4$ and separating splits of ordinary size $h + 1$, the
least excesses over the minima outside $\mathcal B$ are $1,4,1$
for $h = 2$ and $24,24,12$ for $h = 3$, respectively.

\subsection{The five variables}

Let $P$ be a nonzero Laurent polynomial in
$(t_1, \ldots, t_5) = (u,v,a,b,c)$ and put $x = uvabc$.
Write $d_i$ for the width of $P$ in $t_i$, i.e., the difference
between the largest and smallest exponents of $t_i$. Let $m_i$
be the order of $P$ along the curve $C_i$ parametrized by
$t_i = s^{-3}$ and $t_j = s$ for $j \neq i$. Write $k,\ell$ for
the orders of $P$ along the respective loci
$$ W_1 = \{x = u = v\}, \qquad W_2 = \{x = a = b\}. $$
At the generic point of the joint diagonal $u = v,\ a = b$ let
$w_\rho(P)$ be the least weight of a nonzero term in the expansion
in $u - v,a - b$, with weights $\rho,1$. Put
$$
    \begin{aligned}
        A & = d_u + d_v, & B & = d_a + d_b, & C & = d_c, \\
        m_1^* & = m_u + m_v, & m_2^* & = m_a + m_b, \\
        U & = A + C - m_2^*, & V & = B + C - m_1^* .
    \end{aligned}
$$
The inequality in these variables is
\begin{equation}\label{tb:eq:laurent}
    F_\rho(P) = U + \rho V + 2w_\rho(P) - 2 \rho k - 2 \ell \geq 0.
\end{equation}
All terms are unchanged by multiplication by a Laurent monomial.

\begin{proposition}\label{tb:prop:transfer}
For each nonzero section $f$ of a $G$-invariant boundary divisor
there is a finite list of Laurent polynomials, independent of $\rho$,
such that \Cref{tb:eq:laurent} for all polynomials in the list implies
\Cref{tb:eq:moduli} for $f$.
Conversely, if $G$ satisfies the support condition of \Cref{tb:sec:condition},
each violation of \Cref{tb:eq:laurent} gives a section violating
\Cref{tb:eq:moduli} at the same $\rho$.
\end{proposition}

\begin{proof}
Set $c_i = \binom{i}{2}$. On the torus of ordinary coordinates the only
possible poles of $f$ are along the diagonals. Multiplication by the
$M$th power of the ordinary Vandermonde and then by a monomial gives a
homogeneous polynomial for $M$ sufficiently large. Choose a marking
of $X$ with coordinate $x$ and expand in $y_i/x - 1$ for the other
markings in $X$. In each nonzero coefficient of total Taylor
degree $l$ substitute
$$ y_i = t_i\quad(1 \leq i \leq 5), \qquad x = \prod_{i = 1}^5 t_i. $$
The resulting polynomials $P$ form our list. Indeed, the substitution
maps the five-dimensional torus onto the torus of six coordinates
modulo common scaling. It is a finite \'etale cover with kernel the
diagonal $\mu_4$. Thus each nonzero homogeneous coefficient remains
nonzero.

Write $b_{Xi0}$ and $b_{Xi\infty}$ for the coefficients at the
two splits $X \cup \{i,e\}$. The following bounds use precisely
the coefficients in \Cref{tb:eq:target}.
\begin{equation}\label{tb:eq:widths}
    \begin{aligned}
        d_i & \leq 4(h + 1)M + b_{Xi0} + b_{Xi\infty}, \\
        m_i & \geq c_{h + 4}M - b_{O \setminus \{i\}} - l
        &  & (1 \leq i \leq 4), \\
        k & \geq c_{h + 2}M - b_{X \cup I} - l, \qquad
        \ell \geq c_{h + 2}M - b_{X \cup J} - l.
    \end{aligned}
\end{equation}
Indeed, the exponent of $t_i$ after substitution is the sum of the
original exponents on $X \cup \{i\}$. The orders at the splits through
$0$ and $\infty$ bound its minimum from below and its maximum from
above, respectively. Each crossing edge of the Vandermonde contributes
$M$ to the width, which cannot increase on extracting a coefficient.
For the ordinary collisions, the normal coordinates within $X$ are
part of a system of normal coordinates for each indicated cluster.
Extracting a coefficient lowers the order by at most $l$. Under the
substitution the diagonal of $O \setminus \{i\}$ pulls back to $C_i$,
and the diagonals of $X \cup I$ and $X \cup J$ to $W_1$ and $W_2$.

By \Cref{tb:eq:widths},
$$
    \frac{q}{2} F_\rho(P)
    \leq 2l + q w_\rho(P) - (2c_h + 1)M + L_\rho(b).
$$
The minimum of the right sides over our list is
$v_\rho(f) + L_\rho(b)$. Indeed the Vandermonde has value $2c_h + 1$.
For $h = 3$ the monomials of a given Taylor degree, after division by
a common power of one difference, give distinct powers of the cross
ratio on the tail. Thus their leading coefficients cannot cancel.
For $h = 1$ only $l = 0$ occurs. This proves the first assertion.

Conversely, suppose $F_\rho(P) < 0$. Replace $P$ by the product
of its four translates under $\mu_4$. This multiplies every term
of \Cref{tb:eq:laurent} by four, since the centers and the weighted
order are preserved. Each monomial $t^e$ of the new polynomial has
$\sum e_i = 4j$ for some integer $j$ and descends to
$x^j \prod_i y_i^{e_i - j}$. Let $P_0$ be the descended function,
viewed as independent of the other coordinates in $X$, and put
$$ f_0 = P_0(y)P_0(1/y). $$
Its orders at the first six splits of \Cref{tb:eq:target} are
$2k,2 \ell,2m_1, \ldots, 2m_4$. Indeed forgetting the unused members
of $X$ is surjective on the normal coordinates and inversion preserves
these collisions. Its order at either split $X \cup \{i,e\}$ is
$-d_i$, the negative of the width. Its value under $v_\rho$ is
$2q w_\rho(P)$.

By \Cref{tb:lem:arbitrary} choose weights of valency zero with
$w(S) = -\ord_{\Delta_S}(f_0)$ on $\mathcal B$. Start with $b = 0$
and add to $(b,w)$ a sufficiently large multiple of the pair in
the support condition. Then $\ord_{\Delta_S}(f_0) + b_S + w(S)$
is nonnegative for every split, with equality on $\mathcal B$.
Multiplying $f_0$ by the bracket product of weights $w$ gives a
section after clearing denominators by a common power throughout.
The value of the bracket product is $2w(X) + p w(I) + q w(J)$.
By \Cref{tb:eq:linear} the left side of \Cref{tb:eq:moduli} is therefore
a positive multiple of
$$
    2q w_\rho(P) - \big(2pk + 2q \ell - qU - pV\big) = q F_\rho(P).
$$
This proves the converse.
\end{proof}

\section{The endpoint and its equality case}\label{tb:sec:lower}

\begin{proposition}\label{tb:prop:lower}
For every nonzero Laurent polynomial $P$ in the five variables
$u,v,a,b,c$, there exists $\eta(P) > 0$ such that $F_\rho(P) \geq 0$
for $3 \leq \rho \leq 3 + \eta(P)$.
\end{proposition}

After multiplying $P$ by a monomial we may assume it is a polynomial.
Then $w_\rho(P)$ is the minimum of finitely many affine functions
of $\rho$. It suffices to prove $F_3(P) \geq 0$ and, in case of equality,
to determine the slopes of the terms attaining the minimum. We do both
by restricting a polynomial in two variables to the generic member of
the pencil
\begin{equation}\label{tb:eq:elliptic}
    E = \{s^2t^2 - 1 = \lambda(s - t)^2\} \subset \PP^1 \times \PP^1.
\end{equation}
Here $\lambda$ is an indeterminate. Let $H_s,H_t$ be the restrictions
to $E$ of the two rulings. The discriminant in $t$ is
$4(\lambda s^4 + s^2 - \lambda)$ with four distinct roots, so $E$ is a
smooth curve of genus one. Let $R$ be the four points $(\zeta,\zeta)$
with $\zeta^4 = 1$, and let $\Res$ be the four points with $t = s^{-3}$
and $\lambda(s^4 - 1) + s^2 = 0$. Then
\begin{equation}\label{tb:eq:points}
    \sum_{P \in R} P \sim H_s + H_t, \qquad
    \sum_{P \in \Res} P \sim 2H_s.
\end{equation}
Indeed the diagonal cuts out $R$, while $1 - s^3t$ cuts out
$R \cup \Res$, accounting for all eight zeros of this section of
$3H_s + H_t$.

\begin{lemma}\label{tb:lem:nt}
The class $H_s - H_t$ has infinite order on the geometric generic
fiber of the pencil \Cref{tb:eq:elliptic}.
\end{lemma}

\begin{proof}
The composition of the two deck involutions is translation by
$H_s - H_t$ up to sign. As a rational map of $\PP^1 \times \PP^1$,
one of these involutions fixes $s$ and sends $t$ to
$$ f_{ss}(t) = \frac{2s - (1 + s^4)t}{1 + s^4 - 2s^3t}. $$
The other is given by interchanging $s$ and $t$. Both involutions
are regular at a general point of the diagonal and fix it. Their
derivatives there are
$$
    \begin{pmatrix} 1 & 0 \\ 2 & -1 \end{pmatrix}, \qquad
    \begin{pmatrix} -1 & 2 \\ 0 & 1 \end{pmatrix}.
$$
Their product is a nontrivial unipotent matrix. Thus no positive
iterate of the composition is the identity on $\PP^1 \times \PP^1$,
as it would be if the translation on the generic fiber were torsion.
\end{proof}

\subsection{A change of variables}

To account for the coefficient $3$ of $V$ in $F_3$, we use the
following involution. Choose the monomial factor above so that $P$
has multidegree $(d_i)$. Fix $u,v$ and apply to each of $a,b,c$
the linear fractional transformation
$$
    f_{uv}(T) = \frac{N_T}{D_T}
    = \frac{u + v - (1 + u^2v^2)T}{1 + u^2v^2 - uv(u + v)T}.
$$
For general $u,v$ this is an involution with determinant
$-(1 - uv^3)(1 - u^3v)$. Put $S = B + C$ and
$$
    P' =
    \frac{D_a^{d_a}D_b^{d_b}D_c^C
        P(u,v,f_{uv}(a),f_{uv}(b),f_{uv}(c))}
    {(1 - uv^3)^{m_u}(1 - u^3v)^{m_v}}.
$$
This is a polynomial. For instance,
$$ f_{uv}(T) - v = \frac{(1 - uv^3)(u - T)}{D_T} $$
shows that the generic point of $uv^3 = 1$ maps into $C_u$, giving
the first divisibility. Interchanging $u$ and $v$ gives the second.
The sum of the degree bounds in $u,v$ becomes $A' = A + 4V$ and
the remaining bounds are unchanged. Along $C_u$ each pair $N_T,D_T$
vanishes for $T = a,b,c$, so the numerator has order at least $S$.
The same holds along $C_v$. Thus the orders of $P'$ along $C_u,C_v$
sum to at least $m'_1 = 2S - m_1^*$. The orders along $C_a,C_b$ are
unchanged, since $f_{ss}$ fixes both $s$ and $s^{-3}$ and is
generically invertible there. In particular
\begin{equation}\label{tb:eq:reflection}
    A' + B + 2C - m_2^* - m'_1 = U + 3V.
\end{equation}

Near the generic point of the joint diagonal the involution preserves
both local equations up to units. Hence $w_\rho(P') = w_\rho(P)$ for all $\rho > 0$.
The identity $f_{uv}(T) f_{uv}(1/(uvT)) = 1/(uv)$ shows that it also
preserves $W_2$. On $u = v = s$ the transform of $W_1$ has equation
\begin{equation}\label{tb:eq:G}
    G(s,a,b,c) = \frac{D_aD_bD_c - sN_aN_bN_c}{1 - s^4} = 0,
\end{equation}
where $u = v = s$ in all the factors.

At each of the four points $(s,t,c) = (\zeta,\zeta,\zeta)$ with
$\zeta^4 = 1$, let $L$ denote the order with weight one in the
direction $(1,-1,-1)$ and weight two in the two transverse directions.
Equivalently, substitute an arc with that first derivative and
general second derivatives.

\begin{lemma}\label{tb:lem:G}
The polynomial $G$ is irreducible of multidegree $(9,1,1,1)$.
It has order one along each of $C_a,C_b$ on $u = v$.
Moreover $G(s,t,t,c)$ has multidegree $(9,2,1)$, is relatively prime
to $1 - s^2tc$, and has $L$-order five.
\end{lemma}

\begin{proof}
Over $\C(s)$ the three linear fractional changes of variables
preserve the irreducibility of the multihomogeneous equation
$1 - sabc = 0$. The only possible common factors in $s$ of the
numerator in \Cref{tb:eq:G} occur at $s^4 = 1$. There the three
maps are generically constant of value $s$, so the numerator vanishes.
Its constant term in $a,b,c$ is $(1 + s^4)^3 - 8s^4$, with simple zeros
there. The $abc$ term contains $s^{13}$, giving the degree assertions.
Both $C_a$ and $C_b$ are preserved by the change of variables,
and the original equation has order one along each. When $s^2tc = 1$,
$s f_{ss}(t)^2 f_{ss}(c) = f_{ss}(t)/s$ is nonconstant.

By simultaneous multiplication by a fourth root of unity it suffices
to compute $L$ at $(1,1,1)$. Substitute
$$ s = 1 + h, \qquad t = 1 - h + \alpha h^2, \qquad c = 1 - h + \beta h^2. $$
The quadratic coefficients of $D_t,N_t$ are $6 - 2 \alpha,-2 - 2 \alpha$,
respectively, with no lower terms. The analogous formulas hold for $c$.
The numerator has order six for general $\alpha,\beta$ and the
denominator order one.
\end{proof}

\subsection{The lowest terms on the joint diagonal}

Write $s = v$ and $t = b$. Choose any bidegree $(i,j)$ minimizing
$3i + j$ among the nonzero terms in the expansion of $P'$ in
$u - v,a - b$. Thus $w_3(P) = 3i + j$. Put
$$ r_1 = (k - i)_+, \qquad r_2 = (\ell - j)_+, \qquad D = C - r_1. $$
We will prove $U + 3V \geq 6r_1 + 2r_2$ and determine $V$ in case
of equality. We first keep $a$ and $b$ separate. Taking the
coefficient $P'_i(s,a,b,c)$ of $(u - v)^i$, put
$$
    H(s,a,b,c) = \frac{P'_i(s,a,b,c)}{(a - b)^j G(s,a,b,c)^{r_1}},
        \qquad J(s,t,c) = H(s,t,t,c).
$$
The minimality of $3i + j$ gives the factor $(a - b)^j$. At the
generic point of the transformed $W_1$, extracting the coefficient
of $(u - v)^i$ lowers the order by at most $i$, giving the factor
$G^{r_1}$ by \Cref{tb:lem:G}. Thus $H$ is a polynomial, and
$J \neq 0$ by the choice of $(i,j)$.
Before setting $a = b$ we obtain
\begin{equation}\label{tb:eq:twoorders}
    \ord_{C_a}H \geq m_a - i - r_1, \qquad
    \ord_{C_b}H \geq m_b - i - r_1.
\end{equation}
Indeed both curves lie in $u = v$ and $a - b$ is a unit at their
generic points. We will use the sum of these orders on a surface
containing both curves. On the joint diagonal we need the following
three properties of $J$.
\begin{enumerate}
    \item Its degrees in $s,t,c$ are bounded by
          $$ A' - 2i - 9r_1, \qquad B - 2j - 2r_1, \qquad D. $$
          To see the first bound take the coefficient of $(a - b)^j$ first.
          The result is divisible by $(u - v)^i$. Dividing and restricting to
          $u = v$ gives degree at most $A' - 2i$. The reverse order gives the
          second bound. Now divide by the indicated power of $G(s,t,t,c)$.
    \item The polynomial $J$ is divisible by $(1 - s^2tc)^{r_2}$.
          To see this, use $\sqrt{uv}$ in place of $v$ and keep $u - v$ as
          normal parameter, choosing the branch with $\sqrt{uv} = v$ on the
          diagonal. This is an \'etale change of coordinates near the generic
          point of the diagonal. The equations of $W_2$ are now independent
          of $u - v$. Thus taking the coefficient of $(u - v)^i$ preserves
          the order bound along $W_2$, and taking the coefficient of $(a - b)^j$
          lowers it by at most $j$. The joint coefficient on the diagonal
          is unchanged, since all lower powers of $u - v$ in the coefficient
          of $(a - b)^j$ vanish. Now use relative primality in \Cref{tb:lem:G}.
    \item At the four points $(\zeta,\zeta,\zeta)$ we have
          \begin{equation}\label{tb:eq:L}
        L(J) \geq m'_1 - 2j - 5r_1.
          \end{equation}
          Take the coefficient of $(a - b)^j$ first. This costs at most $j$
          orders on each of $C_u,C_v$. Division by $(u - v)^i$ costs nothing at
          their generic points. Near each root, logarithmic coordinates turn the
          two curves into distinct lines through the origin. Assign weight one to
          their span and weight two to the transverse coordinates. Each Taylor
          monomial has weight at least the sum of the two orders, as is seen by
          using the two lines as coordinate axes. Intersecting their span with
          $u = v$ gives the direction $(1,-1,-1)$ in $(s,t,c)$. Restriction thus
          gives the required bound before division by $G^{r_1}$, and
          \Cref{tb:lem:G} accounts for the last term.
\end{enumerate}

\subsection{Counting on the elliptic curve}

To use the bounds for $H$ and $J$ together, write
$$
    (1 - z)^D H\left(s,a,b, \frac{s - za}{1 - z} \right)
        = \sum_l z^l T_l(s,a,b).
$$
At $z = 0$ we have $c = s$ and at $z = \infty$ we have $c = a$.
Since $J \neq 0$, there is a first $l$ with $T_l(s,t,t) \neq 0$.
Put $T = T_l$. The bidegree of $T(s,t,t)$ is bounded by
\begin{equation}\label{tb:eq:df}
    d = A' - 2i - 9r_1 + D - l, \qquad f = B - 2j - 2r_1 + l.
\end{equation}
Moreover $T(s,t,t)$ is divisible by $(1 - s^3t)^{r_2}$. Indeed, after
restriction and substitution the factor in the second assertion
about $J$ becomes
$$ \big((1 - s^3t) - z(1 - s^2t^2)\big)^{r_2} $$
after clearing denominators. This factor has nonzero constant
term in $z$, which divides the first nonzero coefficient of the
product.

Restrict $T(s,t,t)$ to the generic curve $E$ of \Cref{tb:eq:elliptic}.
This restriction is nonzero since the curves of the pencil cover
$\PP^1 \times \PP^1$ and $T(s,t,t)$ is independent of $\lambda$.
At each of the four points of $R$ the vanishing order of the
restriction is at least the maximum of
\begin{equation}\label{tb:eq:ML}
    M_1 = m'_1 - 2j - 5r_1 - D + l, \qquad
    M_2 = m_2^* - 2i - 2r_1 - l.
\end{equation}
For the bound $M_1$, work at $z = \infty$ and give $1/z$ weight one.
Since $ds = -dt$ on $E$ at the root, the substituted $c$ agrees
with $t$ to order two. Multiply by $z^{-D}$ and take the coefficient
of $(1/z)^{D - l}$. The bound follows from \Cref{tb:eq:L}.

For the bound $M_2$, use the surface
\begin{equation}\label{tb:eq:Q}
    Q = \{s^2ab - 1 = \lambda(s - a)(s - b)\} \subset (\PP^1)^3.
\end{equation}
It is smooth at the four roots, contains $E$ as $a = b$, and contains
the two curves $(s,s^{-3},s)$ and $(s,s,s^{-3})$.
Taking the coefficient of $z^l$ at zero lowers the order on the
first curve by at most $l$ and preserves the lower bound on the
second, since $a = s$ forces $c = s$ for every $z$. By
\Cref{tb:eq:twoorders} the sum of the two orders is at least $M_2$.
Both curves occur with at least these multiplicities in $T|_Q$
and meet $E$ at all four roots. This gives the second bound.

\begin{proof}[Proof of \Cref{tb:prop:lower}]
Since $(1 - s^3t)^{r_2}$ divides $T(s,t,t)$, the four points of
$\Res$ contribute at least $r_2$ each. Comparing with the degree on
$E$ gives
$$
    2(d + f) \geq 4\max\{M_1,M_2\} + 4r_2
        \geq 2(M_1 + M_2) + 4r_2.
$$
Substituting \Cref{tb:eq:df,tb:eq:ML,tb:eq:reflection} gives
$$ U + 3V \geq 6r_1 + 2r_2 \geq 6(k - i) + 2(\ell - j). $$
Since $w_3(P) = 3i + j$, this gives $F_3(P) \geq 0$. If the inequality
is strict, the proposition follows by continuity.

Suppose $F_3(P) = 0$. Then $i \leq k$, $j \leq \ell$ and
$M_1 = M_2 = M$. The lower bounds exhaust the degree, so the divisor
of the restriction to $E$ is
$$ M \sum_{P \in R} P + r_2 \sum_{P \in \Res} P. $$
By \Cref{tb:eq:points} we have
$(d - M - 2r_2)H_s + (f - M)H_t \sim 0$. The two coefficients sum to zero
by degree, hence both vanish by \Cref{tb:lem:nt}. In particular
$$ 0 = f - M_1 = B + C - m'_1 + 2r_1 = 2(k - i) - V. $$
This holds for every minimizing bidegree $(i,j)$ of $P'$.
Since $w_\rho(P') = w_\rho(P)$, we can compute $F_\rho(P)$ as the
minimum of finitely many affine functions using the expansion of $P'$.
Every function attaining the minimum at $\rho = 3$ has slope
$V + 2i - 2k = 0$. The others remain positive near $\rho = 3$.
This proves the proposition.
\end{proof}

\section{A family of surfaces}\label{tb:sec:family}

We now show that the interval in \Cref{tb:prop:lower} cannot be
chosen independently of $P$. Here and in the next two sections $n$
denotes a prescribed order of vanishing, while $N$ remains the
number of markings.

\begin{proposition}\label{tb:prop:sharp}
For every integer $n \geq 1$ there exists a Laurent polynomial $P$ with
$$ P(s,s,t,t,c) \neq 0, \qquad k,\ell \geq n, \qquad U \leq 8n + 2, \qquad V \leq 2. $$
\end{proposition}

Indeed, the condition $P(s,s,t,t,c) \neq 0$ gives $w_\rho(P) = 0$
for every $\rho > 0$. The remaining bounds then give
$F_\rho(P) \leq (6 - 2 \rho)n + 2(1 + \rho)$. For each $\rho > 3$
this is negative for $n$ sufficiently large.

To prove \Cref{tb:prop:sharp} we must impose vanishing to order
at least $n$ along both $W_1$ and $W_2$ while keeping the restriction
to the joint diagonal nonzero. We construct a family of surfaces
whose special fiber has two components, given by $u = v$ and $a = b$,
meeting along $E$. On the first component $W_1$ gives a divisor.
On the second we must prescribe a normal direction to impose
vanishing along $W_2$.

\subsection{The model}

In the five-variable function field put
\begin{equation}\label{tb:eq:parameters}
    \lambda = \frac{uvab - 1}{(u - a)(v - b)}, \qquad
    \mu = \frac{(u - v)(a - b)}{(u - a)(v - b)}, \qquad
    z = \frac{(a - b)(c - u)}{(c - b)(u - a)}.
\end{equation}
On the joint diagonal $u = v = s,\ a = b = t$ the function $\lambda$ is
the parameter of \Cref{tb:eq:elliptic} and $\mu = 0$. The choice of
$z$ is suggested by the expansion in \Cref{tb:sec:lower}. Indeed
$$
    \left.(u - a) \frac{z}{a - b} \right|_{u = v = s,\ a = b = t}
        = \frac{c - s}{c - t},
$$
the parameter of that expansion after setting $a = b = t$.
The three functions in \Cref{tb:eq:parameters} are algebraically
independent. Scaling $u,v,a,b$ together preserves the nonconstant
cross ratio $\mu$ and varies $\lambda$, and $z$ is a linear
fractional coordinate in $c$.

Work over the discrete valuation ring
$$ R_0 = \C(\lambda)[\mu]_{(\mu)}. $$
In $(\PP^1)^4$ over this ring take the family
\begin{equation}\label{tb:eq:family}
    uvab - 1 = \lambda(u - a)(v - b), \qquad
    (u - v)(a - b) = \mu(u - a)(v - b),
\end{equation}
with both equations homogenized to degree one in each coordinate.
The variable $z$ will give an additional affine line.

The special fiber has two components. The first, $Y_0 = \{u = v = s\}$,
is the surface $Q$ of \Cref{tb:eq:Q}. The second is the analogous
surface $Z_0 = \{a = b = t\}$. Their intersection is the elliptic curve
$E$ of \Cref{tb:eq:elliptic}.
Projection to $(s,a)$ identifies $Q$ with the blowup of
$\PP^1 \times \PP^1$ at the four images of $\Res$. Indeed
$$ b = \frac{1 + \lambda s(s - a)}{s^2a + \lambda(s - a)}. $$
These two forms of bidegree $(2,1)$ have no common component.
Their four base points, given by $a = s^{-3}$ and
$\lambda(s^4 - 1) + s^2 = 0$, account for the full intersection number.
Thus the graph is the blowup. In particular, $Q$ is smooth and
so is $Z_0$ by symmetry. The threefold cut out by the first equation
of \Cref{tb:eq:family} is smooth along both surfaces, since its
sections by $u = v$ and $a = b$ are smooth. They meet transversely
since their intersection is smooth of the expected dimension.
The second equation defines a flat family since its reduction is
a nonzero divisor.
The only possible singularities of the total space on the special
fiber occur at the four points of $R$, where $(u - a)(v - b)$ vanishes on $E$.

We resolve the singularities by modifying only $Y_0$ in the
special fiber. Blow up the horizontal divisor $v = a = b$, then
the strict transform of $u = a = b$, and denote the resulting space
by $\cX$. These blowups are isomorphisms on the regular locus.
At each point of $R$ take
$$ x_0 = u - v, \qquad y = a - b, \qquad d = v - a. $$
These are local coordinates on the threefold since the first equation
of \Cref{tb:eq:family} has nonzero derivative along the common
diagonal. The local equation of the family is
$$ x_0 y = \mu(x_0 + d)(y + d). $$
Blow up $(y,d)$. In the chart $y = d q$ the equation is
$$ (x_0 + d)((1 - \mu)q - \mu) = d q. $$
The other chart $d = y p$ is smooth near the special fiber by
$x_0 = \mu(x_0 + yp)(1 + p)$. The second center in the first chart is
$(q,x_0 + d)$. The charts $x_0 + d = q h$ and $q = (x_0 + d)h'$ give
$$
    d = h((1 - \mu)q - \mu), \qquad
    \mu = \frac{h'x_0}{1 + h'(x_0 + d)},
$$
respectively, the latter expression near the exceptional locus.
This proves regularity and gives a reduced fiber $Y \cup Z$ with
normal crossings. The local calculations suffice over $R_0$ by
properness. The total space is integral, since it is regular with
connected special fiber and every component meets that fiber. Its
product with $\A^1_z$ has function field $\C(u,v,a,b,c)$ by
\Cref{tb:eq:parameters}.

Both centers restrict to Cartier divisors on the second component,
so $Z = Z_0$. On $Y_0$ we have blown up each point of $R$ and then
the infinitely near point in the direction of $E$. Indeed, after the
first blowup this direction is given by $q = 0$. We continue to
denote $Y \cap Z$ by $E$.

Write $H_i$ for the pullback of the point at infinity in coordinate
$i$. Put $B_Y = H_a + H_b$ on $Y$ and $B_Z = H_u + H_v$ on $Z$.
Let $F_i,G_i$ be the total transforms of the exceptional curves of
the two successive blowups on $Y$. By adjunction,
\begin{equation}\label{tb:eq:intersections}
    \begin{aligned}
        E & = B_Y - \sum_i (F_i + G_i) = -K_Y, & E^2|_Y & = -4, \\
        E & = B_Z = -K_Z, & E^2|_Z & = 4.
    \end{aligned}
\end{equation}
Here $B_Y^2 = B_Y \cdot E = 4$ and $H_s \cdot E = 2$ on $Y$.
Since $Y + Z$ is principal, $Y|_Y = -E$ and $Z|_Z = -E$.

\subsection{A nef class on the first component}

We will construct the initial section on the blowup $\wh Y$ of
$Y$ at the four points of $\Res \subset E$. Write $K_i$ for the
exceptional curves, $E$ for the total transform and
$\wh E = E - \sum K_i = -K_{\wh Y}$ for the strict transform. To
check nefness we use the involution of \Cref{tb:sec:lower}. Put
$$ B'_Y = 8H_s - B_Y + 2E. $$
\begin{lemma}\label{tb:lem:nef}
Both $B'_Y$ and $B'_Y - \sum K_i$ are nef on $\wh Y$.
\end{lemma}

\begin{proof}
The involution
$$ (s,a,b) \longmapsto (s,f_{ss}(a),f_{ss}(b)) $$
preserves \Cref{tb:eq:Q}, as one sees by substitution. It induces an
automorphism of $Y$. Indeed, in the $(s,a)$ plane it is regular at
the four points of $\Res$ and fixes them. At each of the four
base points $s = a = \zeta$, $\zeta^4 = 1$, put
$$
    h = \frac{1 - s^4}{2s^3}, \qquad
    Q_1 = a - s - h, \qquad Q_2 = f_{ss}(a) - s - h.
$$
The local equation is $Q_1 Q_2 = h^2$, with $h$ a parameter on the base.
Blow up $(h,Q_1)$, then $(h,Q_1/h)$ in the corresponding chart.
These are exactly the two blowups over this root defining $Y$,
as $Q_1 = 0$ has tangent $da = -ds$, the tangent of $E$.
In the chart $Q_1 = h^2q$ we have $Q_2 = 1/q$. In the chart
$Q_1 = hp,\ h = pl$ the map is $(p,l) \mapsto (Q_2,h/Q_2) = (l,p)$.
These formulas and their inverses give an automorphism. It exchanges
the end components of the fiber and acts by inversion on the middle
component in the coordinate $Q_1/h$.

The involution preserves $E$ and fixes each point of $\Res$, so it
lifts to $\wh Y$. The pullback of $H_a$ is
$4H_s + H_a - \sum_i (F_i + G_i)$ by the bidegree and the two simple
base points over each root. The analogous formula for $H_b$ follows
by symmetry. Thus $B_Y$ pulls back to $B'_Y$.

The class $B_Y$ is nef. On the blowup of $Q$ at $\Res$ alone, the
strict transform of $a = b$ is irreducible of square $4 - 4 = 0$,
hence nef. Its pullback to $\wh Y$ has class $B_Y - \sum K_i$.
Pulling both nef classes back by the involution proves the lemma.
\end{proof}

\section{Imposing both orders}\label{tb:sec:orders}

On $\cX \times \A^1_z$ we use the same notation for divisors and
their pullbacks. Here $z$ is an independent coordinate. In the
original variables, however, $z$ is divisible by $y = a - b$ near
the generic point of the joint diagonal, and $z/y$ determines $c$
there. Thus to impose vanishing along $W_2$ we must specify a normal
direction to $Z \times \{0\}$. We first describe the condition for
$W_1$.

\subsection{The first center}

On $Y$ put $w = 1 + z$. Solving for $c$ gives
$$ c = \frac{a(s - b) - w b(s - a)}{(s - b) - w(s - a)}. $$
In $1 - sabc$ clear this denominator and use \Cref{tb:eq:Q}. The result is
$$ (s - a)(s - b)\big((1 - w)sab + \lambda((w - 1)s + b - wa)\big). $$
The expression in parentheses, homogenized to tridegree $(1,1,1)$,
vanishes along $s = \infty$, since $ab = \lambda$ there.
Removing this fiber gives a section $g$ of $B_Y$ on $Y \times \A^1_z$.
Let $\cI$ be the ideal of its zero divisor in $\cX \times \A^1_z$.
Thus locally $\cI = (x_0,\tilde g)$ for an equation $x_0$ of $Y$
and a lift $\tilde g$ of $g$. On the original torus with $u = v = s$,
\begin{equation}\label{tb:eq:g}
    g = \frac{(a - b)(1 - sabc)}{(s - a)(c - b)}
\end{equation}
in the affine trivialization. In particular the general point of
$W_1$ maps into this center, and $g|_{z = 0} = \lambda(b - a)$ on
the affine chart.

\subsection{The second center}

Write $\mathcal J = (\cI_Z,z)$ for the ideal of $Z \times \{0\}$.
To identify the normal direction corresponding to $W_2$ we use
the section
$$ N_Z = \lambda(v - t) + uvt $$
of $B_Z$ on $Z$. As for $g$, homogenize and remove the fiber
$t = \infty$, where $uv = \lambda$. Denote its zero divisor by $P_Z$.
On $E$ we have $N_Z = (s^3t - 1)/(s - t)$ in the affine coordinates.
Its four zeros in $\Res$ account for its full degree.

Since $Y + Z$ is the divisor of $\mu$, the class of $\mu$ in
$\cI_Z/\cI_Z^2 \cong \cO_Z(E)$ vanishes precisely on $E$. This
is also the divisor of $u - v$ as a section of $\cO_Z(B_Z)$.
Consequently
$$ \mu\, \frac{N_Z}{\lambda(u - v)} $$
defines a regular section of the conormal bundle of $Z$ in $\cX$.
Choose a local lift $\beta \in \cI_Z$ on $\cX$ and set $\psi = z - \beta$.
The class of $\psi$ in $\mathcal J/\mathcal J^2$ is independent of the lift.
On the original torus we have
\begin{equation}\label{tb:eq:psi}
    \frac{z}{\mu} = \frac{(c - u)(v - b)}{(c - b)(u - v)}, \qquad
    \left. \frac{z}{\mu} \right|_{a = b = t,\ c = 1/(uvt)}
        = \frac{\lambda(v - t) + uvt}{\lambda(u - v)}.
\end{equation}
At the generic point of $W_2$, $y$ therefore has order one and $\psi$
has order at least two. Indeed $\mu/y$ is a unit there, and the two
ratios in \Cref{tb:eq:psi} coincide modulo the ideal of $W_2$.

\subsection{The two filtrations}

Fix $n \geq 1$. We will allow a pole of order $3n$ along $Z$ and
multiply the resulting function by $(a - b)^n$. The remaining
denominator near the joint diagonal is $y^{2n}$. Thus the local
numerator must be divisible by $y^{2n}$ there and must vanish to order
at least $3n$ along $W_2$. In the original variables $y^a \psi^b$ is
divisible by $y^{a + b}$ near the joint diagonal and has order at
least $a + 2b$ along $W_2$. This leads to the following ideals, with
$m = 2n$ for the desired bounds and smaller $m$ for induction.
Near $Z \times \{0\}$ put
\begin{equation}\label{tb:eq:ideal}
    \cA_m = \big(y^a \psi^b \mid a,b \geq 0, \quad
        a + b \geq m, \quad a + 2b \geq m + n\big),
\end{equation}
where $y$ denotes any local equation of $Z$. Elsewhere take the
unit ideal. Changing the lift adds a multiple of $y^2$ to $\psi$,
so these ideals glue. Let $\cA_m^Y$ be the ideal on $Y \times \A^1$
generated by the same monomials, with center $E \times \{0\}$.

Membership in $\cA_m$ can be tested by the two orders in
\Cref{tb:eq:ideal} at the generic point of $Z \times \{0\}$. Indeed,
we may expand in $\psi$ since $\psi = z - \beta$ and $\beta$ is independent
of $z$. Each coefficient must be divisible by a specified power of $y$,
which can be checked at the generic point of the smooth irreducible
divisor $Z$ on $\cX$. The same argument applies to $\cA_m^Y$ with
$E$ in place of $Z$. Both orders are additive on products.

On $Y \times \A^1$ the section $g$ has order one for both tests.
Indeed, $g$ vanishes along $E \times \{0\}$ and its linear part is
not proportional to that of $\psi$. To see this, use the coordinate
$z/y$, a nondegenerate linear fractional function of $c$ at a general
point of $E$. By \Cref{tb:eq:g,tb:eq:psi}, the linear parts of $g$
and $\psi$ vanish in the distinct directions $1 - st^2c = 0$ and
$1 - s^2tc = 0$, respectively. For the second identity, cancel the
factor $u - v$ in $\mu/(u - v)$ before restricting to $E$.

We now impose the order along $W_1$ as well. Let
\begin{equation}\label{tb:eq:Lbundle}
    \cL = (4n + 1)(H_u + H_v) + H_a + H_b + 3nZ.
\end{equation}
The horizontal terms give the bounds for $U,V$ in \Cref{tb:prop:sharp}.
To impose both vanishing conditions we seek a section of
$\cO(\cL)(\cI^n \cap \cA_{2n})$. Filter these sections by order along
$Y$. For $0 \leq j \leq n$ put
\begin{equation}\label{tb:eq:filtration}
    \begin{aligned}
        \cF_j & = \cO(\cL - jY)\big(\cI^{n - j} \cap \cA_{2n}\big), \\
        D_j & = \cL|_Y + jE - (n - j)B_Y
            = n B'_Y + jB_Y + (n + j)E + H, \qquad H = 2H_s + B_Y.
    \end{aligned}
\end{equation}
The class $H$ is the pullback of an ample class on $Q$.
Restriction to $Y$ followed by division by $g^{n - j}$ gives the
first sequence below. The other two sequences describe the
restrictions at $z = 0$.

\Needspace{10\baselineskip}
\begin{lemma}\label{tb:lem:filtrations}
For $0 \leq j < n$ we have an exact sequence
\begin{equation}\label{tb:eq:firstseq}
    0 \longrightarrow \cF_{j + 1} \longrightarrow \cF_j
    \longrightarrow \cO_{Y \times \A^1}(D_j)\cA_{n + j}^Y \longrightarrow 0.
\end{equation}
For any $m$ set
$$ d = \max\{0,m,\lceil(m + n)/2\rceil\}, \qquad e = \max\{0,m + n - d\}. $$
Then $d \geq e$ and there are exact sequences
\begin{align}
    0 \longrightarrow \cA_{m - 1}\xrightarrow{\ \cdot z\ }\cA_m
    & \longrightarrow \cO_{\cX}(-dZ)\cI_{P_Z}^{\,e} \longrightarrow 0,
    \label{tb:eq:secondseq} \\
    0 \longrightarrow \cA_{m - 1}^Y\xrightarrow{\ \cdot z\ }\cA_m^Y
    & \longrightarrow \cO_Y(-dE)\cI_{\Res}^{\,e} \longrightarrow 0.
    \label{tb:eq:thirdseq}
\end{align}
Here $\cI_{P_Z}$ is the ideal in $\cX$ and $\cI_{\Res}$ the ideal
of the four points in $Y$. We suppress pushforwards from closed subschemes.
\end{lemma}

\begin{proof}
A section of $\cF_j$ restricts to a multiple of $g^{n - j}$ on
$Y \times \A^1$. Since $g$ has order one for both tests, division
by $g^{n - j}$ gives a section of the last sheaf in \Cref{tb:eq:firstseq}.
Conversely, choose a local lift $\tilde g \in \mathcal J$, possible
since $g \in (y,z)$ on $Y \times \A^1$. Lift the monomials of
$\cA_{n + j}^Y$ to the same monomials on the total space and multiply
by $\tilde g^{n - j}$. This gives local surjectivity. For the kernel we have
$$
    (\cI^{n - j}:x_0) = \cI^{n - j - 1}, \qquad
    (\cA_{2n}:x_0) = \cA_{2n}.
$$
The first equality follows from the regular sequence $x_0,\tilde g$,
the second from the generic point test, since $x_0$ is a unit at
the generic point of $Z \times \{0\}$.

Since $N_Z$ is generically nonzero on both $Z$ and $E$, the function
$z$ has order one for both tests on $\cX \times \A^1$ and on $Y \times \A^1$.
Thus the two kernels of restriction to $z = 0$ are the indicated
images of multiplication by $z$. Write $\beta = y h$. Modulo $z$, a monomial
in \Cref{tb:eq:ideal} gives $\pm y^{a + b}h^b$. With $l = a + b$, the
possible exponents satisfy $l \geq d$ and the smallest possible $b$
is $\max(0,m + n - l)$. They generate precisely $y^d(y,h)^e$.
The ideal $(y,h)$ defines $P_Z$ on the total space and $\Res$ on
$Y$, proving \Cref{tb:eq:secondseq,tb:eq:thirdseq}.
\end{proof}

\section{Lifting and sharpness}\label{tb:sec:lift}

To prove \Cref{tb:prop:sharp} we start with a section on $Y$ at
$z = 0$ which vanishes to order exactly $n$ along $E$. We lift it
first to $Y \times \A^1$ and then, after multiplying by $g^n$, to
$\cX \times \A^1$. The first lift uses \Cref{tb:eq:thirdseq}, the
second \Cref{tb:eq:firstseq}. We begin with the required vanishings.

On a smooth projective surface with a smooth anticanonical elliptic
curve $E_*$, a nef and big integral divisor $D$ with $D \cdot E_* > 0$
satisfies
\begin{equation}\label{tb:eq:vanishing}
    H^1(D - E_*) = H^1(D) = 0.
\end{equation}
The first vanishing follows from Kawamata--Viehweg vanishing
and the second by restriction to $E_*$. We may check these vanishings
over the algebraic closure of $\C(\lambda)$.

\begin{lemma}\label{tb:lem:H1Y}
For $0 \leq j \leq n$ and $m \leq n + j$ we have
$$ H^1(Y \times \A^1, \cO(D_j)\cA_m^Y) = 0. $$
\end{lemma}

\begin{proof}
Since $\cA_m^Y = \cO$ for $m \leq -n$, we can induct on $m$ using
\Cref{tb:eq:thirdseq}. It suffices to prove the vanishing of $H^1$
for $D_j$ on $Y$ and for the following classes on $\wh Y$.
\begin{equation}\label{tb:eq:blowup}
    \begin{aligned}
        D_j - dE - e \sum K_i
        & = (n - e)B'_Y + e\big(B'_Y - \sum K_i\big) \\
        & \quad +jB_Y + (n + j - d)E + H.
    \end{aligned}
\end{equation}
Indeed, $\cO(-e \sum K_i)$ pushes forward to the $e$th power of the
point ideal with vanishing higher direct images. By
\Cref{tb:lem:filtrations}, we have $d \leq n + j$ and $e \leq n$.
Every term on the right of \Cref{tb:eq:blowup} except the multiple of
$E$ is nef by \Cref{tb:lem:nef}, and $H$ is big. The total transform
$E$ can have negative intersection only with $\wh E$. The divisor
on the left has intersection
$$ 4(d - e) + H \cdot E > 0 $$
with $\wh E$, so it is nef and big. The same calculation with
$d = e = 0$ works for $D_j$ on $Y$. The vanishings now follow from
\Cref{tb:eq:vanishing}, since taking the product with an affine
line preserves the vanishing needed for the initial step.
\end{proof}

\begin{lemma}\label{tb:lem:H1X}
We have $H^1(\cX \times \A^1,\cF_n) = 0$.
\end{lemma}

\begin{proof}
Put $M = \cL - nY$, so $\cF_n = \cO(M)\cA_{2n}$.
We first prove that $H^1(\cX,M - hZ) = 0$ for $0 \leq h \leq 3n$.
The restrictions to $Z$ and $Y$ are
$$
    \begin{aligned}
        (M - hZ)|_Z & = B_Z + 2H_t + hB_Z, \\
        (M - hZ)|_Y & = 8nH_s + (4n - h)E + H.
    \end{aligned}
$$
The first restriction is ample since $B_Z + 2H_t$ is ample and
$B_Z$ is nef. The second is nef and big since $4n - h \geq 0$ and
its intersection with $E$ is $4h + H \cdot E > 0$. On $Y \cup Z$
restrict first to $Z$. The kernel is the restriction to $Y$ twisted
by $-E$, so \Cref{tb:eq:vanishing} gives the vanishing of $H^1$
on the special fiber. Multiplication by $\mu$ on $H^1(\cX,M - hZ)$
is therefore surjective. This module is finite over $R_0$ by
properness, so it vanishes by Nakayama's lemma.

For $m \leq 2n$ the exponents of \Cref{tb:lem:filtrations} satisfy
$d + e \leq 3n$. We claim that
$$ H^1(\cX, \cO(M - dZ)\cI_{P_Z}^{\,e}) = 0. $$
Indeed $P_Z$ is a Cartier divisor of class $B_Z$ on $Z$. For
$0 \leq i < e$, restrict $\cO(M - (d + i)Z)\cI_{P_Z}^{e - i}$ to $Z$
and take its image in the restricted line bundle. This gives
$$
    \begin{aligned}
        0 \longrightarrow {} &
        \cO(M - (d + i + 1)Z)\cI_{P_Z}^{e - i - 1}
        \longrightarrow \cO(M - (d + i)Z)\cI_{P_Z}^{e - i} \\
        \longrightarrow {} & \cO_Z\big(M|_Z + (d - e + 2i)B_Z\big)
        \longrightarrow 0.
    \end{aligned}
$$
As in \Cref{tb:eq:firstseq}, the kernel follows from a regular
sequence of length two. Since $d \geq e$, $B_Z$ is nef and $M|_Z$
is ample, the last term has vanishing $H^1$ by \Cref{tb:eq:vanishing}.
Descending induction from $i = e$, starting with the vanishing for
$h = d + e$, proves the claim. Now tensor \Cref{tb:eq:secondseq}
with $\cO(M)$ and induct on $m$ up to $2n$, starting with
$\cA_m = \cO$ for $m \leq -n$.
\end{proof}

\subsection{Choosing the initial section}

For $j = 0$ and $m = n$ we have $d = e = n$. The divisor in
\Cref{tb:eq:blowup} becomes
$$ n\big(B'_Y - \sum K_i\big) + H. $$
Its restriction to $\wh E$ has positive degree, and the restriction
map on sections is surjective by \Cref{tb:eq:vanishing}. Choose a
section nonzero at the generic point of $\wh E$ and push it down to
a section $\sigma_0$ of $\cO_Y(D_0 - nE)\cI_{\Res}^n$.
By \Cref{tb:lem:H1Y,tb:eq:thirdseq} it lifts to
$$ \Sigma \in H^0(Y \times \A^1, \cO(D_0)\cA_n^Y). $$
At $z = 0$ the image of $\Sigma$ in $\cO(D_0)$ therefore has order
exactly $n$ along $E$.

By \Cref{tb:lem:H1X} we have $H^1(\cF_n) = 0$. Descending induction
in \Cref{tb:eq:firstseq} using \Cref{tb:lem:H1Y} gives
$H^1(\cF_j) = 0$ for $1 \leq j \leq n$. Applying
\Cref{tb:eq:firstseq} with $j = 0$ now lifts $\Sigma$ to
\begin{equation}\label{tb:eq:sigma}
    \sigma \in H^0\big(\cX \times \A^1, \cO(\cL)
        (\cI^n \cap \cA_{2n})\big),
        \qquad \sigma|_{Y \times \A^1} = g^n\Sigma.
\end{equation}
All these sections may be taken over the indicated base fields, since
the restriction maps are surjective there and a positive-degree
line bundle on a genus-one curve has nonzero sections.

\subsection{Returning to the five variables}

\begin{proof}[Proof of \Cref{tb:prop:sharp}]
View the section $\sigma$ in \Cref{tb:eq:sigma} as a rational function
$f$ using the divisor \Cref{tb:eq:Lbundle}, and put
$$ f_1 = (a - b)^n f. $$
Near the generic point of the joint diagonal take $y = a - b$.
In the original variables both $z$ and $\psi$ are divisible by $y$.
Hence the local expression of $\sigma$ is divisible by $y^{2n}$
by \Cref{tb:eq:ideal}. Up to a unit, $f_1$ is this expression divided
by $y^{2n}$, so $f_1$ is regular there. To see that its restriction
to the joint diagonal is nonzero, set $u = v = s$ and $c = s$,
so $z = 0$. By \Cref{tb:eq:sigma} it suffices to check that $g/y$
and $\Sigma/y^n$ are nonzero at the generic point of $E$. The first
is $-\lambda$ at $z = 0$ and the second is nonzero by our choice
of the initial section.

At the generic point of $W_1$ we have $a \neq b$, and the image
lies in the first center. Thus $\ord_{W_1} f_1 \geq n$. Along $W_2$
the local expression of $\sigma$ has order at least $3n$ by the
second condition of \Cref{tb:eq:ideal} and \Cref{tb:eq:psi}.
Accounting for $y^{-3n}$ and then $y^n$ gives $\ord_{W_2} f_1 \geq n$.
The map to the model is defined at all three generic points used
here. Indeed, $(u - a)(v - b)$ and $c - b$ are units there, $\mu$
vanishes in the residue field, $\lambda$ is nonconstant and the
blowups are isomorphisms there.

For a rational function define $d_i$ as minus the sum of its orders
at $t_i = 0,\infty$. This agrees with the width for Laurent polynomials
and makes $U,V$ additive on products. We claim that
\begin{equation}\label{tb:eq:finalbounds}
    U(f_1) \leq 8n + 2, \qquad V(f_1) \leq 2.
\end{equation}
We need only the ten orders at zero and infinity and the four orders
along $C_u,C_v,C_a,C_b$. For each of these valuations, $\lambda,\mu$
have algebraically independent residues and $z$ is regular.
At a coordinate valuation the residue of $\mu$ is still nonconstant.
Scaling the remaining free coordinates among $u,v,a,b$ preserves
this residue and varies that of $\lambda$. Regularity of $z$
follows from \Cref{tb:eq:parameters}. At $C_u$ the residues of
$\mu,\lambda$ are
$$
    \frac{da - db}{dv - db}, \qquad
    \frac{d(uvab)}{(s^{-3} - s)(dv - db)},
$$
respectively, in the normal directions. The displacement $du$
varies the second residue independently of the first. At each of
the other three curves the first-order differences of the three
equal coordinates again determine the residue of $\mu$, a nonconstant
cross ratio. The displacement of the fourth varies the residue of
$\lambda$ independently. The numerator and denominator of
$1 + z = (c - a)(u - b)/((c - b)(u - a))$ have the same order in
each case.

Thus the fourteen valuation rings contain $R_0[z]$ and have centers
on the generic fiber over $R_0$ by properness over $\Spec R_0[z]$.
The vertical divisor $3nZ$ makes no contribution. The four horizontal
terms in \Cref{tb:eq:Lbundle} bound the pole orders at infinity by
$4n + 1,4n + 1,1,1$ in $u,v,a,b$, respectively. At all other coordinate
valuations and along the four curves $f$ has nonnegative order.
Thus $U(f) \leq 8n + 2$ and $V(f) \leq 2$. The factor $a - b$ contributes
zero to both, proving \Cref{tb:eq:finalbounds}.

Finally we clear all poles in the torus without changing the estimates.
Suppose that $f_1$ has a pole along a prime divisor $D$ other than a
diagonal $t_i = t_j$. Its valuation ring cannot contain $R_0$.
Otherwise it would contain $z$ as well and would have a center on
the model by properness. The coordinates $u,v,a,b$ are finite there
and $a \neq b$, so the center lies off the support of
\Cref{tb:eq:Lbundle}, a contradiction. Since $\lambda,\mu$ are
regular at $D$, there is
therefore a polynomial $h_D \in \C[\lambda,\mu]$ with
$$ h_D(\lambda,0) \neq 0, \qquad \ord_D h_D > 0. $$
Indeed $R_0$ is the localization of $\C[\lambda,\mu]$ at $(\mu)$.
Such a factor is a unit for all fourteen valuations, at the joint
diagonal, and at both $W_1,W_2$. Its only possible poles in the
torus are $u = a$ and $v = b$.

Multiply by sufficiently high powers of these factors. All remaining
poles can be cleared by differences of variables. The differences
$u - v$ and $a - b$ are unnecessary since the function is a unit at the
general joint diagonal. Every other difference is a unit there and
at both centers, and contributes zero to $U,V$. Indeed a difference
$t_i - t_j$ has width one in its two variables and zero in the others,
and has order one on precisely the $C_l$ with $l \notin \{i,j\}$.
The resulting function is regular on the torus, hence a Laurent
polynomial with all the asserted properties.
\end{proof}

\begin{proposition}\label{tb:prop:extra}
Let $N = 8, 9$ or $10$. If $G \subseteq S_N$ satisfies the support
condition of \Cref{tb:sec:condition} for some labeling, then
$\M_{0,N}/G$ is not a Mori dream space.
\end{proposition}

\begin{proof}
By \Cref{tb:prop:lower,tb:prop:transfer}, each section of a
$G$-invariant boundary divisor satisfies \Cref{tb:eq:moduli} on some
interval $[3,3 + \eta]$ with $\eta > 0$. If $\M_{0,N}/G$ were a Mori
dream space, the ring of sections in the boundary orbit degrees on
$\M_{0,N}$ would be finitely generated by \Cref{cor:formal}.
Intersect the intervals for a finite set of homogeneous generators.
The left side of \Cref{tb:eq:moduli} is additive on products, and a
sum in a fixed degree has value at least the minimum of the values
of its terms. Hence every section satisfies the inequality on this
common interval.

Choose $\rho > 3$ in this interval. For
$n > (1 + \rho)/(\rho - 3)$ the polynomial in \Cref{tb:prop:sharp}
satisfies $F_\rho(P) < 0$. By \Cref{tb:prop:transfer} this gives a
section violating \Cref{tb:eq:moduli}, a contradiction.
\end{proof}

\begin{proof}[Proof of \Cref{tb:thm:main}]
For $r = 7, 8$ take $h = r - 5$. The weights in \Cref{tb:sec:condition}
verify the support condition for $S_2 \times S_r$. Apply
\Cref{tb:prop:extra} and finite descent.
\end{proof}

\subsection{Further permutation groups}\label{tb:sec:more}

\begin{corollary}\label{tb:cor:extra}
Let $N = 8, 9$. If $G \subseteq S_N$ is one of the seven groups
listed below or a subgroup of one of them, then $\M_{0,N}/G$ is
not a Mori dream space.
\end{corollary}

\begin{proof}
The generators are given in \Cref{sec:negativeindex}. In the first
table the labels appear in the order $X,1,2,3,4,5,0,\infty$, with
the first $h$ digits specifying $X$. The weights in the second table
refer to the original numbering of the generators.
\begin{center}
    \small
    \begin{tabular}{@{}ccc@{}}
        \toprule
        Group           & Order & Labeling \\
        \midrule
        \textsf{S8.125} & 16    & 61238745 \\
        \textsf{S8.161} & 24    & 21735846 \\
        \textsf{S8.273} & 240   & 51234768 \\
        \textsf{S9.80}  & 9     & 421753896 \\
        \textsf{S9.400} & 80    & 125679348 \\
        \textsf{S9.438} & 128   & 183456927 \\
        \textsf{S9.485} & 240   & 463579812 \\
        \bottomrule
    \end{tabular}
\end{center}
For the weights we use the convention of \Cref{sec:additional},
omitting all edges to the last label. In each orbit meeting
$\mathcal B$ the minimum occurs exactly on the splits in $\mathcal B$.
The last column gives the least excess among the other splits in
these orbits.
\begin{center}
    \footnotesize
    \setlength{\tabcolsep}{3.5pt}
    \begin{tabular}{@{}cllr@{}}
        \toprule
        Group & Rows $1,2,3$ & Remaining rows & Gap \\
        \midrule
        \textsf{S8.125}
            & ${-1, 2, 0, 0, 0, -1} \,;\, {0, 0, 0, 0, -1} \,;\, {0, 0, 0, -1}$
            & ${-2, 0, 2} \,;\, {0, 2} \,;\, {0}$
            & 1 \\
        \textsf{S8.161}
            & ${0, 2, -1, 2, -1, -2} \,;\, {0, 1, 0, 1, 0} \,;\, {-1, -2, -1, 2}$
            & ${-1, 2, -1} \,;\, {-1, 2} \,;\, {-1}$
            & 2 \\
        \textsf{S8.273}
            & ${-3, 2, 1, 1, 0, -1} \,;\, {0, 2, 1, 0, 0} \,;\, {-3, 1, 0, 0}$
            & ${1, 0, -1} \,;\, {-2, 0} \,;\, {1}$
            & 1 \\
        \textsf{S9.80}
            & ${0, 14, 3, 2, -3, -22, 14} \,;\, {-2, -39, 4, -1, 6, 0} \,;\, {5, -9, -8, -9, 4}$
            & ${6, 33, 2, -10} \,;\, {-2, 38, -29} \,;\, {-8, 12} \,;\, {-1}$
            & 1 \\
        \textsf{S9.400}
            & ${-10, 5, -5, 9, 0, 9, -8} \,;\, {9, -3, 7, -5, 7, 0} \,;\, {-3, 3, -7, 3, -3}$
            & ${-7, 9, -7, 7} \,;\, {-8, 9, -7} \,;\, {-6, 9} \,;\, {-7}$
            & 1 \\
        \textsf{S9.438}
            & ${0, 2, 2, 1, 2, 0, -5} \,;\, {0, 0, 0, 0, 0, 0} \,;\, {-3, -2, 1, 0, 1}$
            & ${1, -1, 0, 1} \,;\, {-3, 0, 2} \,;\, {0, 1} \,;\, {0}$
            & 1 \\
        \textsf{S9.485}
            & ${-1, -1, 0, -1, 3, -1, 2} \,;\, {-1, 3, -1, 0, -1, 2} \,;\, {0, -1, 1, 0, 0}$
            & ${1, -3, 0, -2} \,;\, {0, 2, 0} \,;\, {1, -2} \,;\, {0}$
            & 1 \\
        \bottomrule
    \end{tabular}
\end{center}
Taking internal sums over the translates of the sixteen splits in
\Cref{tb:eq:target} gives the indicated gaps. The result follows from
\Cref{tb:prop:extra} and finite descent.
\end{proof}

\partguide{The remaining group actions and the catalogue}
\section{All permutation quotients at ten points}\label{sec:tenfinish}

\begin{proof}[Proof of \Cref{thm:tenpoints}]
The space $\M_{0,10}/S_{10}$ is a Mori dream space by
\Cref{thm:smallpositive}. The same holds for $\M_{0,10}/A_{10}$ by
\Cref{prop:blocks}, since the two groups have the same orbits on
subsets. In the notation of \Cref{sec:additional} their indices are
\textsf{S10.1593} and \textsf{S10.1592}, respectively.

Up to relabeling, every subgroup of $S_{10}$ that does not contain
$A_{10}$ is contained in one of the seven groups below. We include
their orders to identify them in the maximal subgroup tables \cite{Atlas}.
In the last four rows the ordered pair gives the numbers of orbits on
three-element and four-element subsets, respectively.
\begin{center}
    \begin{tabular}{@{}llrl@{}}
        \toprule
        Index             & Group                             & Order  & Proof or orbit counts \\
        \midrule
        \textsf{S10.1591} & $S_9$                             & 362880 & \Cref{prop:young} \\
        \textsf{S10.1589} & $S_2 \times S_8$                  & 80640  & \Cref{tb:thm:main} \\
        \textsf{S10.1585} & $S_3 \times S_7$                  & 30240  & \Cref{prop:young} \\
        \textsf{S10.1582} & $S_4 \times S_6$                  & 17280  & $(4,5)$ \\
        \textsf{S10.1584} & $S_5 \wr S_2$                     & 28800  & $(2,3)$ \\
        \textsf{S10.1561} & $S_2 \wr S_5$                     & 3840   & $(2,3)$ \\
        \textsf{S10.1538} & $\mathrm{P}\Gamma\mathrm{L}_2(9)$ & 1440   & $(1,{>}1)$ \\
        \bottomrule
    \end{tabular}
\end{center}
To see that the list suffices, consider the maximal subgroups of
$S_{10}$ and of $A_{10}$. In the first six rows take the stabilizers
in $S_{10}$ of subsets or of partitions into equal blocks, and their
intersections with $A_{10}$.
The intersections have half the indicated orders. In each table none of
the six groups contains a conjugate of another, by orbit sizes and
divisibility of orders. Their orders exceed that of the last group.
Reading the tables in decreasing order of group size now identifies the first
six maximal classes in $S_{10}$ apart from $A_{10}$, and in $A_{10}$.

The group $\mathrm{P}\Gamma\mathrm{L}_2(9)$ acts triply transitively on
$\PP^1(\FF_9)$. Multiplication by a primitive element is odd, and
the even subgroup contains the doubly transitive $\mathrm{PSL}_2(9)$.
Both groups are primitive, so neither lies in a conjugate of one of the
first six groups. Their orders $1440$ and $720$ therefore identify
the last maximal classes in $S_{10}$ and $A_{10}$, respectively.

For the two wreath products, count orbits by distributing three or
four elements among the blocks. The group $\mathrm{P}\Gamma\mathrm{L}_2(9)$
cannot act transitively on four-element subsets since $\binom{10}{4} = 210$
does not divide $1440$.
Thus \Cref{prop:orbit} applies to the last four rows. Finite descent now
gives the assertion for all subgroups of the seven groups in the table.
\end{proof}

\begin{proof}[Proof of \Cref{cor:cutoff}]
For $7 \leq n \leq 10$, combine \Cref{thm:smallpositive,prop:young}
for the quotient by $S_{n - 1}$ and \Cref{thm:smallpositive,tb:thm:main}
for the quotient by $S_2 \times S_{n - 2}$. For $3 \leq n \leq 6$, both
quotients are Mori dream spaces by descent from $\M_{0,n}$.
For $n \geq 11$, each maps onto $\M_{0,n}/S_n$, so neither is a Mori
dream space by \Cref{thm:unordered}.
\end{proof}

\section{A diagonal action on two triples}\label{sec:diagonal}

Partition six markings into two triples and choose a bijection
between them. Let $S_3$ act diagonally on the two triples.

\begin{proposition}\label{prop:diagonal}
If $S_3$ fixes the seventh marking, then $\M_{0,7}/S_3$ is not a
Mori dream space. The same holds for $\M_{0,8}/(S_3 \times S_2)$,
where $S_2$ interchanges the last two markings.
\end{proposition}

\begin{proof}
We use the K3 surface $S$ in Braun's proof for $\M_{0,7}$.
The two triples determine a node of the Segre cubic. Projection
from this node gives the surface
$$ z^3 = -x(x - 1)y(y - 1) $$
over $\PP^1 \times \PP^1$, whose minimal resolution is $S$.
Braun identifies a cyclic triple cover of $\M_{0,7}$ birationally
with $S^{[2]}$ \cite[\S\S2--4]{Br}. Pullback to the cover,
strict transform after discarding the ramification components,
and restriction to pairs with one point fixed and general give
a linear map
$$ J\Phi\colon N^1(\M_{0,7})_\R \longrightarrow N^1(S)_\R. $$
By \cite[Lem.~5.1 and \S\S6--6.1, pp.~10--11]{Br} this map preserves
pseudoeffectivity and has a right inverse preserving pseudoeffectivity.

We check that the diagonal action permutes the rows and columns
of the branch grid by the same permutation and that $J\Phi$ is
equivariant. Put the seventh point at infinity and write $x_i$ for
the other six coordinates. For a perfect matching $m$, the two
matching coordinates of Braun's line are
$$
    P_m = \prod_{ij \in m} (x_i - x_j), \qquad
    V_m = P_m \sum_{ij \in m} x_i x_j.
$$
The same linear action of a permutation on matching coordinates
relabels both vectors. Indeed $V_m$ is the coefficient of $t$ in
the matching product with brackets
$$
    \det\begin{pmatrix} x_i & 1 - tx_i^2 \\ x_j & 1 - tx_j^2 \end{pmatrix}
    = (x_i - x_j)(1 + t x_i x_j).
$$
A translation adds a multiple of $P$ to $V$, and scaling only
reparametrizes the line $[sP + tV:t \tau]$, where $\tau^3$ is the
Vandermonde. The sign of the permutation is absorbed in the
choice of cube root. Thus relabeling commutes with projection
from the chosen node and with the residual line construction.
Different lifts differ by a deck transformation, which acts
trivially on $N^1(S)_\R$ \cite[\S6.1]{Br}.

In Braun's notation order the two triples as $(0,2,1)$ and
$(5,3,4)$, with respective entries $a_i$ and $b_j$. The matching
coordinates $a,b,c,d$ are given by
$$ 01|23|45, \quad 01|24|35, \quad 02|13|45, \quad 02|14|35. $$
Put the labels of $(\{0,1,2\} \setminus \{a_i\}) \cup \{b_j\}$
at zero and the others at one. Substitution gives
$([b:d],[c:d]) = (c_i,c_j)$, where $(c_1,c_2,c_3) = (1,0,\infty)$
and we use $[a:c]$ or $[a:b]$ when the respective pair vanishes.
These are the directions of the other nine nodes. Hence the
two triples index the two rulings. We may label them so that
the given bijection is the diagonal. Restriction at a general
point commutes with these actions on classes, as claimed.

It follows that $J\Phi$ maps the $S_3$-invariant pseudoeffective cone
of $\M_{0,7}$ onto that of $S$. Indeed, given an invariant pseudoeffective
class on $S$, we can average a pseudoeffective preimage over $S_3$.
By finite pushforward and pullback, the invariant cone on $\M_{0,7}$
is the pullback of the pseudoeffective cone of $\M_{0,7}/S_3$.
If $\M_{0,7}/S_3$ were a Mori dream space, the invariant cone on $S$
would therefore be polyhedral.

Let $A_0,B_0$ be the pullbacks of the two fiber classes, and let
$U_{ij},V_{ij}$ be the exceptional curves over $(c_i,c_j)$ meeting
the strict transforms of the vertical and horizontal branch lines,
respectively. Consider the invariant classes
$$
    \alpha = 2A_0 + B_0 - \sum_i (U_{ii} + 2V_{ii}), \qquad
    \beta = A_0 + 2B_0 - \sum_i (2U_{ii} + V_{ii}).
$$
By \cite[\S6.1, p.~11]{Br} the reflection
$s_\alpha(v) = v + (v \cdot \alpha)\alpha/3$ is induced by an automorphism
of $S$. Interchanging the rulings gives the reflection in $\beta$.
The intersection matrix in \cite[\S6.1]{Br} gives
$\alpha^2 = \beta^2 = -6$ and $\alpha \cdot \beta = 6$. On the span of
$\alpha$ and $\beta$ the product $s_\alpha s_\beta$ has matrix
$$
    \begin{pmatrix}
        3 & -2 \\
        2 & -1
    \end{pmatrix}.
$$
It acts as the identity modulo this span. Thus $s_\alpha s_\beta$
is unipotent and has infinite order on the invariant subspace.

Both reflections commute with the diagonal action on classes.
The invariant pseudoeffective cone spans the invariant subspace
since it contains an invariant ample class in its interior. It
contains no line, since a class in its lineality space would
pair trivially with every ample class. If it were polyhedral,
a positive power of $s_\alpha s_\beta$ would fix each extremal
ray, hence every vector on it by unipotence. This contradicts
the displayed matrix. The assertion at eight points follows
from \Cref{prop:blocks} by treating the new pair as one block.
\end{proof}

\section{The catalogue for pointed rational curves}\label{sec:catalogue}

For $3 \leq n \leq 6$, the space $\M_{0,n}/G$ is a Mori dream space for
every $G \subseteq S_n$. For $n \geq 10$, the only Mori dream spaces
among these quotients are $\M_{0,10}/A_{10}$ and $\M_{0,10}/S_{10}$
by \Cref{thm:unordered,thm:tenpoints}.

For $g = 0$ and $n = 7, 8, 9$, the orbit sizes on markings and the
number of orbits on stable splits suffice to recognize all our positive
cases (\Cref{sec:positiveindex}). The negative cases are the subgroups
of the groups in \Cref{sec:negativeindex}, up to conjugacy. We list
the undecided cases in \Cref{sec:undecided}.

The following table counts conjugacy classes of subgroups of $S_n$.
The last column counts Young subgroups among the undecided classes.

\begin{center}
    \begin{tabular}{@{}crrrrr@{}}
        \toprule
        $n$ & Total & Mori dream & Non-Mori dream & Undecided & Of these, Young \\
        \midrule
        7   & 96    & 9          & 4              & 83        & 11 \\
        8   & 296   & 8          & 104            & 184       & 7 \\
        9   & 554   & 6          & 450            & 98        & 2 \\
        10  & 1593  & 2          & 1591           & 0         & 0 \\
        \midrule
            & 2539  & 25         & 2149           & 365       & 20 \\
        \bottomrule
    \end{tabular}
\end{center}

\subsection{The positive cases}\label{sec:positiveindex}

Let $\lambda$ be the partition of $n$ given by the orbit sizes of $G$
on the markings. The third column counts orbits on stable splits,
identifying the two sides of each split. The last column gives the
indices $i$ in the notation $\mathrm{S}n.i$ of \Cref{sec:additional}.

\begin{center}
    \begin{tabular}{@{}ccll@{}}
        \toprule
        $n$ & $\lambda$ & Orbits on splits & Indices $i$ \\
        \midrule
        7   & $(7)$     & 2                & $95, 96$ \\
            & $(1,6)$   & 4                & $89, 93, 94$ \\
            & $(2,5)$   & 6                & $75, 87, 88, 92$ \\
        \midrule
        8   & $(8)$     & 3                & $295, 296$ \\
            & $(1,7)$   & 5                & $293, 294$ \\
            & $(2,6)$   & 8                & $272, 286, 287, 292$ \\
        \midrule
        9   & $(9)$     & 3                & $518, 540, 553, 554$ \\
            & $(1,8)$   & 6                & $551, 552$ \\
        \bottomrule
    \end{tabular}
\end{center}

If $\lambda$ and the number of orbits on stable splits agree with a
row of this table, then $\M_{0,n}/G$ is a Mori dream space.
Indeed, $G$ is contained in the Young subgroup $G_\lambda$ preserving
each $G$-orbit on the markings. Since the number in the third
column also counts $G_\lambda$-orbits on stable splits, the two
groups have the same orbits on boundary divisors. Averaging the
boundary classes, which span $\Pic(\M_{0,n})_\Q$ \cite{Keel}, gives
the same invariant subspace for both groups. The assertion follows
from \Cref{lem:finite,thm:smallpositive} and \cite[Cor.~1.2]{Moon}.

\subsection{The negative cases}\label{sec:negativeindex}

For $g = 0$ and $n = 7, 8, 9$, we list the maximal groups among the negative
entries. If $G$ is contained in a conjugate of a listed subgroup of
$S_n$, then $\M_{0,n}/G$ is not a Mori dream space by finite descent.
We give generators in cycle notation, with one digit per marking.
The letters in the last column refer to the following arguments.
\begin{center}
    \begin{tabular}{@{}cll@{}}
        \toprule
          & Argument                               & Reference \\
        \midrule
        D & Diagonal action on the K3 surface      & \Cref{prop:diagonal} \\
        R & Six simple poles                       & \Cref{prop:additional} \\
        Y & Young subgroups by the same test       & \Cref{thm:small} \\
        E & The elliptic curve of bidegree $(2,2)$ & \Cref{tb:cor:extra} \\
        P & One unordered pair                     & \Cref{tb:thm:main} \\
        \bottomrule
    \end{tabular}
\end{center}
For \textsf{S8.87} take $\{4,5\}$ as the new pair in \Cref{prop:diagonal}.
The groups \textsf{S8.114} and \textsf{S8.125} have the same order and
orbit sizes, but the proofs use different arguments.

\begin{center}
    \footnotesize
    \setlength{\tabcolsep}{4pt}
    \begin{tabular}{@{}crclc@{}}
        \toprule
        Group           & Order & Orbits      & Generators                                         & Proof \\
        \midrule
        \textsf{S7.22}  & 6     & $1 + 3 + 3$ & $(235)(467),\,(23)(67)$                            & D \\
        \midrule
        \textsf{S8.87}  & 12    & $2 + 3 + 3$ & $(45),\,(12)(68),\,(13)(78)$                       & D \\
        \textsf{S8.114} & 16    & $2 + 2 + 4$ & $(26),\,(16)(25)(37)(48),\,(15)(26)(37)(48)$       & R \\
        \textsf{S8.125} & 16    & $2 + 2 + 4$ & $(45),\,(13)(28),\,(18)(67)$                       & E \\
        \textsf{S8.161} & 24    & $1 + 3 + 4$ & $(175)(264),\,(13)(24)$                            & E \\
        \textsf{S8.207} & 48    & $2 + 6$     & $(14)(26)(37)(58),\,(68),\,(16)(25)(37)(48)$       & R \\
        \textsf{S8.211} & 48    & $2 + 6$     & $(13)(78),\,(15)(26)(37)(48),\,(14)(26)(37)(58)$   & R \\
        \textsf{S8.232} & 72    & $2 + 6$     & $(68),\,(12)(345678)$                              & R \\
        \textsf{S8.257} & 120   & $2 + 6$     & $(16)(25)(37)(48),\,(16)(275384)$                  & R \\
        \textsf{S8.273} & 240   & $1 + 2 + 5$ & $(68),\,(1243),\,(127),\,(12)$                     & E \\
        \midrule
        \textsf{S9.80}  & 9     & $9$         & $(123456789)$                                      & E \\
        \textsf{S9.293} & 36    & $3 + 6$     & $(169537)(248),\,(159736)(248),\,(15)(37)(48)(69)$ & R \\
        \textsf{S9.342} & 48    & $3 + 6$     & $(15)(26)(37)(48),\,(185)(264)(397),\,(25)$        & R \\
        \textsf{S9.345} & 48    & $1 + 8$     & $(24536789),\,(23456978)$                          & R \\
        \textsf{S9.393} & 72    & $3 + 6$     & $(12)(45),\,(15)(26)(379)(48),\,(79)$              & R \\
        \textsf{S9.396} & 80    & $4 + 5$     & $(1627)(4958),\,(26)(37)(48)(59)$                  & R \\
        \textsf{S9.400} & 80    & $4 + 5$     & $(17)(23),\,(1357)(4689),\,(69)$                   & E \\
        \textsf{S9.438} & 128   & $1 + 8$     & $(2879),\,(26)(37)(4859),\,(26)(37)(48)(59)$       & E \\
        \textsf{S9.444} & 144   & $3 + 6$     & $(25),\,(19)(234567),\,(198)$                      & R \\
        \textsf{S9.448} & 144   & $3 + 6$     & $(39),\,(17)(2864)(395),\,(186)(274)(395)$         & R \\
        \textsf{S9.466} & 192   & $1 + 8$     & $(13)(24),\,(1468)(2357),\,(1357)(2468)$           & R \\
        \textsf{S9.470} & 216   & $3 + 3 + 3$ & $(39),\,(186)(274)(395),\,(24),\,(18)$             & Y \\
        \textsf{S9.485} & 240   & $4 + 5$     & $(16428)(3975),\,(79),\,(16)(37)(48)(59)$          & E \\
        \textsf{S9.503} & 360   & $3 + 6$     & $(13)(24),\,(14682)(579),\,(79)$                   & R \\
        \textsf{S9.520} & 576   & $1 + 4 + 4$ & $(39),\,(2468)(3579),\,(3579)(468)$                & Y \\
        \textsf{S9.530} & 720   & $1 + 3 + 5$ & $(23468)(579),\,(23),\,(79)$                       & Y \\
        \textsf{S9.550} & 10080 & $2 + 7$     & $(19)(2345678),\,(23)$                             & P \\
        \bottomrule
    \end{tabular}
\end{center}

\subsection{The undecided cases}\label{sec:undecided}

For $g = 0$ and $n = 7, 8, 9$, the partitions in \Cref{sec:positiveindex}
give the Young subgroups for which we know that $\M_{0,n}/G_\lambda$
is a Mori dream space. The following table lists the undecided cases.
If $\lambda$ occurs in neither table, then $\M_{0,n}/G_\lambda$ is
not a Mori dream space.
\begin{center}
    \small
    \begin{tabular}{@{}cl@{}}
        \toprule
        $n$ & Undecided Young subgroups \\
        \midrule
        7   & $(4,3), \quad (5,1^{2}), \quad (4,2,1), \quad (3^{2},1), \quad (3,2^{2})$ \\
            & $(4,1^{3}), \quad (3,2,1^{2}), \quad (2^{3},1), \quad (3,1^{4}), \quad (2^{2},1^{3})$ \\
            & $(2,1^{5})$ \\
        8   & $(5,3), \quad (4^{2}), \quad (6,1^{2}), \quad (4,3,1), \quad (4,2^{2})$ \\
            & $(3^{2},2), \quad (2^{4})$ \\
        9   & $(6,3), \quad (5,4)$ \\
        \bottomrule
    \end{tabular}
\end{center}

For arbitrary $G \subseteq S_n$ we list the indices $i$ of the
undecided classes in the tables of marks \cite{TomLib}. Ranges are
inclusive. An index that occurs neither here nor in \Cref{sec:positiveindex}
gives a negative entry.
\par\smallskip\noindent
\textit{Seven points (83 classes).} 2, 4--5, 7--21, 23--74, 76--86, 90--91.
\par\smallskip\noindent
\textit{Eight points (184 classes).} 9, 18, 27, 36--37, 39, 42--43, 50, 52--53,
56, 58, 64, 67--68, 75, 77, 81--82, 85--86, 90, 92--113, 115--118, 120--122,
126--127, 129, 131--132, 137, 139--141, 146, 148, 151--158, 160, 162--182, 184,
186--187, 189--194, 196--206, 208--209, 212--217, 220--231, 233--251, 254--255,
258--271, 274--285, 288--291.
\par\smallskip\noindent
\textit{Nine points (98 classes).} 76, 156, 172, 174, 248--249, 281, 292,
349--355, 370--372, 386, 388, 394, 397--398, 401, 403, 406, 418, 420--425,
441--442, 445--447, 455--460, 462, 465, 467--468, 471--478, 480--481, 483,
488--489, 493--494, 496--497, 499, 501--502, 507--513, 515--517, 519, 521--524,
526, 529, 531--538, 541--543, 545--546.

\subsection{How the counts were obtained}\label{sec:counts}

To count the quotients of $\M_{0,n}$ for $n = 7, 8, 9$, we use the natural
permutation action of each representative in the table of marks of $S_n$.
Counting its orbits on the markings and on stable splits gives the positive
entries by \Cref{sec:positiveindex}.

For the negative entries, we take the union, over the groups $H$ in
\Cref{sec:negativeindex} of the given degree, of the conjugacy classes
having a representative in $H$. Equivalently, we use the nonzero marks
of the actions on $S_n/H$, since $G$ fixes a coset $xH$ if and only if
$x^{-1}Gx \subseteq H$. The unions have sizes $4$, $104$ and $450$ for
$n = 7, 8, 9$, respectively. The counts for $\M_{0,10}/G$ follow from
\Cref{thm:tenpoints}.

\end{document}